\documentclass[11pt]{article}
\usepackage{iftex}
\ifPDFTeX
\usepackage[utf8]{inputenc}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{booktabs,array,tabularx}
\usepackage{float}
\usepackage{tikz}
\usepackage{etoolbox}
\usepackage[section]{placeins}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{parskip}
\usepackage{titlesec}
\usepackage[numbers]{natbib}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{breaklinks=true,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdfborder={0 0 0}}
\titlespacing*{\section}{0pt}{1.5\baselineskip}{1\baselineskip}
\titlespacing*{\subsection}{0pt}{1.1\baselineskip}{.5\baselineskip}
\setlist[itemize]{leftmargin=2em,itemsep=.6em}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{example}[theorem]{Example}
\newcommand{\pat}[1]{\ensuremath{(#1)}}
\newcommand{\solvername}{\emph{Open Problem Solver}}
\author{Huanyi Zhou\thanks{Tsinghua University. \href{mailto:zhouhuan24@mails.tsinghua.edu.cn}{\texttt{zhouhuan24@mails.tsinghua.edu.cn}}.}}

\date{}
\makeatletter
\patchcmd{\l@section}{1.0em}{.45em}{}{\PackageError{manuscript}{Contents spacing patch failed}{}}
\makeatother

\title{Sperner Capacity, Graph Orientations,\\and the Mycielski Construction}
\hypersetup{pdftitle={Sperner Capacity, Graph Orientations, and the Mycielski Construction},pdfauthor={Huanyi Zhou}}
\begin{document}
	\maketitle
	\begin{abstract}
		In 2023, Csonka and Simonyi asked whether every alternating odd cycle has Sperner capacity greater than two (Problem 3). We construct ordered codes proving this for all odd lengths. It follows that a digraph has capacity greater than two exactly when it contains an alternating odd cycle. We can find such a cycle or certify its absence in linear time. Yet on graphs of maximum degree five, it is NP-hard to distinguish minimum capacity two from minimum capacity at least $\sqrt{5}$ over all orientations. We also give a homomorphism characterization of graphs admitting an orientation in which every shortest odd cycle is alternating, answering Question 5 of Almási and Simonyi (2025).
		
		Every alternating odd cycle is a Mycielski lift of a single arc. Among digraphs whose shortest alternating odd cycle has length $2k+1$, the cycle itself minimizes both the zero-error broadcast rate and the fractional fitting rank, attaining $2+1/k$ for each. For an arbitrary base digraph, we recover a linear representation of the base from a representation of its $m$-level lift. This gives the exact transformation $t\mapsto t+1/(\sum_{j=0}^{m-1}(t-1)^j)$ for fractional fitting rank over every field, proving Csonka's conjecture on the complementary fractional Haemers bound (2025 preprint, revised 2026). The same formula holds for complex projective rank. Iterating suitable lifts keeps every shortest odd cycle alternating at fixed odd girth $2k+1$ while making the attainable fractional fitting ranks dense in $[2+1/k,\infty)$.
		
		Does the value of a spectral point on a graph always determine its value on the ordinary Mycielski lift? We answer Problem 5 of Csonka and Simonyi (2023) in the negative. We interpolate the complementary Lovász number $h$ and the fractional chromatic number $r$. On vertex-transitive graphs with an edge, the resulting spectral point has value $h^a r^{1-a}$ for $0<a<1$, while the lift increases it by $\Theta_a(1/(r h^a))$. For each fixed $a$ and every $C>1$, we construct two connected graphs with the same initial value such that the increase on one exceeds $C$ times the increase on the other.
	\end{abstract}
	
	\clearpage
	\setcounter{tocdepth}{2}
	\hypersetup{bookmarksdepth=2}
	\tableofcontents
	\clearpage
	
	\section{Introduction}
	
	Take an alphabet with two letters and a single arc between them.
	Two words must be distinguishable in both directions. In one
	coordinate the first word must send an arc to the second, and in
	another the second must send an arc to the first. The binary words
	of weight $\lfloor n/2\rfloor$ meet this requirement and give
	$2^{n-o(n)}$ words of length $n$. Thus a single arc supports one
	bit per coordinate. We use the exponential convention for Sperner
	capacity, so this rate corresponds to capacity two.
	
	What must a larger alphabet contain to beat this rate? Consider
	five letters arranged on a pentagon. Direct the edges so that four
	vertices are sources or sinks and the remaining vertex has one
	incoming and one outgoing edge. This orientation has capacity
	$\sqrt5$. Every orientation of the pentagon outside this isomorphism
	class has capacity two. We prove that on each odd cycle exactly
	one orientation up to isomorphism beats the binary rate. Moreover, every directed
	alphabet that beats this rate contains one of these alternating
	odd cycles.
	
	How much does the shortest such cycle tell us about the cost of
	a code? The alternating pentagon has fractional fitting rank $5/2$,
	the optimal linear broadcast cost per symbol in the convention below. Apply the ordinary
	Mycielski construction once. The shortest alternating odd cycle
	still has length five, but the cost rises to $29/10$. Repeat the
	construction. At every step the original pentagon survives, and no triangle
	appears. The shortest obstruction therefore stays at length five
	while the linear broadcast cost grows without bound.
	
	There is a reason to use this particular operation. Applied to the
	single arc, it produces the alternating pentagon itself. Varying
	the number of levels produces every alternating odd cycle. We
	first use these cycles to find the precise threshold and to study
	how a choice of directions can avoid or enforce it. We then track
	what happens to coding costs when we apply the same construction
	to an arbitrary base. For fractional rank, the old cost and the
	number of levels determine the new cost exactly. The pentagon will
	appear once more when we explain how this prediction can fail for
	other points of the asymptotic spectrum of graphs.
	
	\subsection{Alternating odd cycles and the capacity threshold}
	
	All graphs and digraphs are finite, nonempty and loopless unless
	otherwise specified. Opposite arcs are
	allowed. An orientation of a simple graph gives each edge exactly one
	direction. In the OR power $D^{\vee n}$ there is an arc $x\to y$ if
	$x_i\to y_i$ for some $i\in[n]=\{1,\ldots,n\}$. A \emph{symmetric
		clique} contains both arcs between each pair of distinct vertices.
	Writing $\omega_s$ for its maximum size, we use the exponential
	convention for Sperner capacity~\cite{GKV,KPS},
	\[
	\operatorname{Sp}(D)=\lim_{n\to\infty}\omega_s(D^{\vee n})^{1/n}.
	\]
	Concatenation gives supermultiplicativity and the alphabet gives
	$\omega_s(D^{\vee n})\le |V(D)|^n$, so the limit exists.
	
	Call an orientation of an odd cycle \emph{alternating} if exactly
	one vertex has both an incoming and an outgoing arc. The remaining
	vertices alternate between sources and sinks. This determines
	the orientation up to isomorphism. Write $A_m$ for the resulting
	orientation of $C_{2m+1}$. The first two examples are the transitive
	triangle $A_1$ and the pentagon $A_2$ above, with capacities $3$
	and $\sqrt5$ respectively (Theorem~\ref{thm:min}).
	
	Let $P_m$ be the path on $[2m]$ in which odd
	vertices send arcs to their even neighbors. Adding a vertex $a$
	and the arcs $a\to 1$ and $a\to 2m$ gives $A_m$. For example,
	\[
	A_4:\qquad
	a\ \longrightarrow\ 1\ \longrightarrow\ 2\ \longleftarrow\ 3\
	\longrightarrow\ 4\ \longleftarrow\ 5\ \longrightarrow\ 6\
	\longleftarrow\ 7\ \longrightarrow\ 8\ \longleftarrow\ a .
	\]
	The two occurrences of $a$ denote the same vertex. The exceptional
	vertex is $1$.
	
	K\"orner, Pilotto, and Simonyi~\cite[Theorem~2 and the discussion
	following Corollary~3]{KPS} proved that every other orientation of
	an odd cycle has capacity two. For $A_3$ they ordered the 17 words
	of a construction of Bohman and Holzman~\cite{BH} so that every
	earlier word sends an arc to every later one. The same strategy
	ran into a concrete obstruction at $A_4$. In the particular
	length-eight code, when the exceptional vertex is adjacent to
	the distinguished letter of the construction, six words already
	force a cyclic order of precedence. Csonka and
	Simonyi~\cite[\S4.2 and \S5, Problem~3]{CS} revisited the nine-cycle
	and asked whether $\operatorname{Sp}(A_m)>2$ for every $m\ge4$.
	Our proof constructs the order together with the code.
	
	\begin{theorem}[Alternating odd cycles]\label{thm:alternating}
		Put $d_1=1$, $d_2=2$, $d_3=4$, and
		\[
		d_m=3^{m-2}\qquad(m\ge4).
		\]
		For $d=d_m$, the power $P_m^{\vee d}$ contains an ordered list of
		$2^d$ words in which every earlier word sends an arc to every later
		word and every word uses $1$ or $2m$ in at least one coordinate.
		Prepending $a^d$ yields a transitive tournament on $2^d+1$ vertices
		in $A_m^{\vee d}$. Consequently
		\[
		\operatorname{Sp}(A_m)\ge(2^d+1)^{1/d}>2.
		\]
	\end{theorem}
	
	Throughout, a tournament is a subgraph, so reverse arcs may also be
	present. Passing from an ordered list to a symmetric clique costs only
	a subexponential factor under repetition (Lemma~\ref{lem:order}).
	This resolves Problem~3 of~\cite{CS}. The quantitative
	bound on the excess over two decays rapidly with $m$.
	
	In fact a coordinate of the code can sometimes be left completely
	free. We can then use it recursively, leading to a larger rate.
	Theorem~\ref{thm:stars} gives the following bounds, where the
	last column uses the free positions.
	\begin{center}
		\small
		\begin{tabular}{lrrr}
			\toprule
			Cycle & Length & Ordered words & Capacity lower bound\\
			\midrule
			$A_3$ on seven vertices & 4 & 17 & $2.03592390$\\
			$A_4$ on nine vertices & 9 & 513 & $2.00049943$\\
			\bottomrule
		\end{tabular}
	\end{center}
	The gain is already visible in the nine-cycle code. It uses a
	five-coordinate list on two short paths and three longer ones.
	Only the two short coordinates need replacement. Expanding each
	to three positions gives nine in all. The challenge is to keep
	every comparison valid even when the expanded coordinate is the
	only place witnessing the old arc.
	
	\paragraph{From cycles to arbitrary digraphs.}
	The directed local chromatic number $\psi_d(D)$ is the least possible
	maximum number of colors in a closed out-neighborhood, over all
	proper colorings of the underlying graph. K\"orner, Pilotto, and
	Simonyi~\cite{KPS} proved $\operatorname{Sp}(D)\le\psi_d(D)$.
	Simonyi and Tardos~\cite[Proposition~14]{ST} characterized
	$\psi_d(D)\le2$ by the absence of alternating odd cycles. Theorem~\ref{thm:alternating}
	supplies the missing implication from a coloring obstruction to a
	strict gain in the coding rate.
	
	Split each vertex $v$ into $v_L$ and $v_R$, and add an undirected
	edge $u_Lv_R$ for every arc $u\to v$. Call the resulting bipartite
	graph $B_D$. The subscripts $L$ and $R$ mark the tail and head of an arc, respectively.
	A path linking the two copies of a vertex records a walk
	in which consecutive arcs alternately share a head and a tail.
	
	\begin{theorem}[The threshold at two]\label{thm:threshold}
		For every digraph $D$ the following conditions are equivalent.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $\operatorname{Sp}(D)\le2$.
			\item $D$ contains no alternating odd cycle as a subgraph.
			\item For every $v$, the vertices $v_L,v_R$ belong to different components of $B_D$.
			\item $\psi_d(D)\le2$.
			\item There is a real matrix indexed by $V(D)$ with rank at most two,
			nonzero diagonal and zeros on all arcs of $D$.
		\end{enumerate}
		In $O(|V(D)|+|E(D)|)$ time one can return either a cycle violating
		\textup{(ii)} or a factorization of a matrix in \textup{(v)}.
	\end{theorem}
	
	The search only tests connectivity, so the cycle it returns need
	not be shortest. A path in $B_D$ certifies a gain without requiring
	the algorithm to construct the code, whose word length can be
	exponential in the path length. In the other direction, two
	integer labels per vertex give an upper bound valid at every word
	length. There is no uniform positive gap above two for unrestricted
	digraphs. Among digraphs on $N\ge3$ vertices of capacity greater than
	two, the minimum is attained by the longest alternating odd cycle
	that fits, with an isolated vertex added if necessary
	(Theorem~\ref{thm:min}). Its capacity tends to two.
	
	\paragraph{The length of the obstruction.}
	Write $g_{\mathrm{alt}}(D)$ for the length of a shortest alternating
	odd cycle in $D$, with value $+\infty$ in its absence.
	Lemma~\ref{lem:path} identifies it with the minimum distance between
	the two copies of a vertex in $B_D$. If $g_{\mathrm{alt}}(D)=2k+1$,
	then $\operatorname{Sp}(D)\ge\operatorname{Sp}(A_k)>2$, with
	equality in the first inequality for $D=A_k$. This sharp lower
	bound is useful even when we cannot compute the capacity of $D$.
	For example, forcing $g_{\mathrm{alt}}(D)\le5$ forces capacity at
	least $\sqrt5$.
	
	\subsection{Choosing the directions of the edges}
	
	For an undirected graph $G$ with an edge, let $\mathcal O(G)$ be its set of orientations and put
	\[
	s(G)=\min\bigl(\operatorname{Sp}(D)\mid D\in\mathcal O(G)\bigr).
	\]
	A proper three-coloring gives $s(G)=2$ by orienting edges cyclically
	among the three colors. Indeed, all out-neighbors of a vertex then
	have the same color, and an arc already gives the lower bound two. The converse fails even for arbitrarily high
	chromatic number~\cite{ST,AS}. Alm\'asi and Simonyi~\cite{AS} and
	Tomar~\cite{Tomar} study which Kneser-like graphs admit orientations
	avoiding all alternating odd cycles. We consider the decision problem
	with the graph as input. A reduction from three-coloring must exclude
	many more orientations than the ones it constructs.
	
	\begin{theorem}[Choosing an orientation]\label{thm:hard}
		Even on graphs of maximum degree at most five with an edge it is
		NP-hard to distinguish the following two cases.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $G$ is three-colorable and $s(G)=2$.
			\item Every orientation contains an alternating triangle or an
			alternating pentagon and $s(G)\ge\sqrt5$.
		\end{enumerate}
		In particular, deciding whether $s(G)\le2$ is NP-complete.
	\end{theorem}
	
	Theorem~\ref{thm:five} proves this result even for connected
	$3$-degenerate graphs with a proper four-coloring supplied.
	Corollary~\ref{cor:robust} shows that we can force a linear number of
	vertex-disjoint short obstructions in every orientation in the negative
	case. Thus the hardness persists after deleting a small constant
	fraction of the graph.
	
	How much does knowing one optimal orientation help in counting all of them?
	Our reduction supplies a proper three-coloring and an optimal
	orientation obtained by directing its colors cyclically. The
	orientation is optimal because all its arcs map to a directed
	triangle. Yet the total number of optimal orientations encodes
	the number of accepting inputs of a Boolean circuit.
	
	\begin{theorem}[Counting with a solution supplied]\label{thm:introcount}
		On connected $n$-vertex graphs of maximum degree five or less,
		counting capacity-two orientations is $\#\mathrm P$-complete under
		polynomial-time reductions using a single counting query. For an
		absolute $c>0$ even an estimate within a factor $2^{cn}$ is NP-hard.
		Both statements hold given a proper three-coloring and a capacity-two
		orientation.
	\end{theorem}
	
	In the reduction a cyclic triangle stores one bit. A chain of
	triangles copies it. A pentagon tests a not-all-equal clause. The
	difficulty is that a satisfying choice at every pentagon can still
	leave a longer alternating cycle somewhere else. We arrange for a
	small collection of tautological clauses to enforce the same three
	labels throughout the graph in every global solution. This gives an
	exact counting identity. We also obtain an independent structural
	explanation for the decision gap using categorical powers of $K_3$.
	Avoiding just the alternating triangle and pentagon in such a power
	forces every edge to be oriented by a single signed coordinate
	(Appendix~\ref{sec:projection}).
	
	\paragraph{Forcing every shortest odd cycle to alternate.}
	Avoiding all obstructions means making $g_{\mathrm{alt}}(D)$
	infinite. At the other extreme, the odd girth $g$ of the underlying
	graph is the smallest possible finite value of $g_{\mathrm{alt}}(D)$.
	Orienting a single shortest odd cycle alternately always attains it.
	The simultaneous requirement is more delicate. Can we orient the
	shared edges so that \emph{every} shortest odd cycle beats the
	binary rate? Alm\'asi and
	Simonyi~\cite[\S5, Question~5]{AS} ask for a characterization of
	graphs admitting such an orientation in the spirit of the symmetric
	shift graphs.
	
	\begin{theorem}[Shortest odd cycles]\label{thm:goodintro}
		For each odd $g\ge3$ there is an explicit family of graphs
		$U_{g,p}$ such that a graph $G$ of odd girth $g$ admits this
		orientation if and only if $G\to U_{g,p}$ for some $p\le |V(G)|$.
		Each vertex of the target is specified by $O(p\log g)$ bits.
		For fixed maximum degree and fixed $g$, one finite target suffices.
		
		At $g=3$ all graphs of that odd girth admit such an orientation.
		For every fixed odd $g\ge5$, recognition is NP-complete even on
		graphs of bounded degree and girth $g$.
	\end{theorem}
	
	The targets in Theorem~\ref{thm:tables} answer their question. Theorem~\ref{thm:ring}
	proves the hardness result and treats exact and approximate counting
	even when a solution is supplied.
	The labels have a metric interpretation. We charge a walk one unit
	less each time it goes through a vertex along a directed two-edge
	path. An odd cycle of length $g$ either earns just one such discount
	or earns at least three. Even if one discount is lost on cutting the
	cycle open, four distances per starting color suffice to distinguish
	the two cases.
	
	\subsection{Coding costs under the Mycielski construction}
	
	For a digraph with an arc, the matrix certificate in
	Theorem~\ref{thm:threshold} has rank two. How much extra rank does an alternating odd cycle force?
	To compare different block lengths, we charge rank per symbol. A fitting matrix for
	$D$ over a field $\mathbb F$ has ones on the diagonal and zeros
	on the arcs. Replace these entries by identity and zero blocks of
	size $b$ and let $r_{\mathbb F,b}(D)$ be the minimum rank. Write
	\[
	r^{\mathrm{frac}}_{\mathbb F}(D)=
	\inf\bigl(r_{\mathbb F,b}(D)/b\mid b\ge1\bigr).
	\]
	When every edge of an undirected graph is replaced by both arcs
	this is the complementary fractional Haemers bound. For an arbitrary
	digraph it is the infimum of the normalized linear broadcast lengths when
	receiver $v$ knows all other messages except those of its out-neighbors.
	
	Write $\beta(D)$ for the corresponding zero-error broadcast rate
	over a finite alphabet when the encoder is arbitrary. There is
	also a second way to amortize rank. Use scalar entries on an OR
	power and take $\widetilde r_{\mathbb F}(D)=
	\lim_{j\to\infty}r_{\mathbb F,1}(D^{\vee j})^{1/j}$.
	Blasiak, Kleinberg, and Lubetzky~\cite{BKL} characterized broadcast
	rate two by a coloring condition. Ganz~\cite[Section~8]{Ganz}
	gives the corresponding finite-field block criteria. We connect
	these criteria to the two ways of amortizing rank and to Sperner
	capacity. For every $D$ with an arc and every field $\mathbb F$,
	\[
	\begin{aligned}
		g_{\mathrm{alt}}(D)=+\infty
		&\ \Longleftrightarrow\ \operatorname{Sp}(D)=2
		\ \Longleftrightarrow\ \beta(D)=2\\
		&\ \Longleftrightarrow\ r^{\mathrm{frac}}_{\mathbb F}(D)=2
		\ \Longleftrightarrow\ \widetilde r_{\mathbb F}(D)=2.
	\end{aligned}
	\]
	The one-use rank can still be arbitrarily large over a fixed finite
	field. Section~\ref{sec:rank} computes it on directed line graphs
	using the middle level of a subspace lattice.
	
	For $g_{\mathrm{alt}}(D)=2k+1$, restricting to $A_k$ gives a sharp
	lower bound of $2+1/k$ for all three broadcast and rank parameters.
	On $A_k$ their common value strictly exceeds capacity for $k\ge2$
	(Corollary~\ref{thm:excycle}). How much can rank vary while this
	shortest cycle stays the same?
	
	\paragraph{The effect of a lift.}
	The $m$-level Mycielski construction $M_m(D)$ keeps a copy of $D$ at
	level zero, copies each arc between consecutive levels in both orders
	of the levels, and adds a new apex sending arcs to every vertex of
	the top level. On a single arc this produces $A_m$. For simple graphs
	we use undirected edges throughout, including at the apex.
	In the directed construction, if $D$ has an arc, then
	\[
	g_{\mathrm{alt}}(M_m(D))=\min(g_{\mathrm{alt}}(D),2m+1).
	\]
	Indeed, a cycle avoiding the apex projects to the base, while one
	through the apex must descend to level zero and return to the top
	to have odd length (Section~\ref{sec:lift}). Fractional rank has
	its own transformation law.
	
	Tardif~\cite{Tar} determined how the fractional chromatic number
	changes under this construction. For the complementary fractional
	Haemers bound, Csonka~\cite[Theorems~1--2, Corollary~3]{Cso}
	proved the same expression as an upper bound, with equality when
	a clique witnesses the base value. He conjectured that the formula holds for all graphs,
	including those for which the base value is nonintegral.
	We prove this conjecture in the following stronger form.
	
	\begin{theorem}[Exact lift formula]\label{thm:liftintro}
		For every field $\mathbb F$, nonempty loopless digraph $D$ and
		positive integer $m$,
		\[
		r^{\mathrm{frac}}_{\mathbb F}(M_m(D))=
		f_m(r^{\mathrm{frac}}_{\mathbb F}(D)),\qquad
		f_m(t)=t+\frac{1}{\sum_{j=0}^{m-1}(t-1)^j}.
		\]
		The formula also holds with both directions at the apex. For
		undirected graphs it holds for complex projective rank as well.
	\end{theorem}
	
	We prove the fractional rank formula in Theorem~\ref{thm:csonka}
	and the projective version in Corollary~\ref{cor:projective}.
	The example at the start of the paper now follows from
	$f_2(t)=t+1/t$. The single arc has rank $2$. The first two
	lifts give $5/2$ and $29/10$. The rank after $j$ lifts is asymptotic to $\sqrt{2j}$
	(Corollary~\ref{cor:iterated}).
	
	There is much more freedom if we can choose the number of levels.
	Start at $A_k$ and use $m>k$. Every shortest odd cycle of the lift
	comes from a shortest odd cycle of the base, so all of them remain
	alternating. At the same time the rank increases by at most $1/m$.
	The increments can be made arbitrarily small, yet for each fixed
	$m$ they have divergent sum. Thus the attainable fractional ranks
	are dense in $[2+1/k,\infty)$ even under the orientation requirement
	of Theorem~\ref{thm:goodintro}. On these examples the two normalized ranks of the digraph over every field
	agree with the projective rank and the fractional chromatic number
	of the underlying graph
	(Corollary~\ref{cor:range}).
	
	\paragraph{Recovering a base representation.}
	Given a representation of the lift of normalized cost $R$, we construct
	one for the base of cost at most $R-(f_m(x)-x)$, using any auxiliary
	representation of the base of normalized cost $x$. The auxiliary representation
	fills in the missing constraints within positive levels. At each positive level a change of
	basis shared by all vertices makes the resulting diagonal blocks
	invertible. Only the top level uses the last auxiliary summand,
	and its images lie in the kernel of the apex decoder. The unused
	dimensions in this summand give exactly the saving in the formula.
	Taking the auxiliary cost down to the base optimum proves the lower
	bound without requiring that the optimum be attained.
	
	\paragraph{Nonlinear broadcasts.}
	The upper bound uses only the ability to combine broadcasts
	on the base. In fact, Theorem~\ref{thm:lift} gives
	$\beta(M_m(D))\le f_m(\beta(D))$ whenever $D$ has an arc. If a
	transitive tournament of order $r$ witnesses $\beta(D)=r$, equality
	holds. If, in addition, a scalar code achieves this rate over a fixed finite
	alphabet, the optimal number of output symbols for $b$ symbols per
	message on the lift is exactly
	\[
	rb+\left\lceil b\bigg/\sum_{j=0}^{m-1}(r-1)^j\right\rceil .
	\]
	Section~\ref{sec:lift} proves the converse by tracking conditional
	entropies along nested tails of the tournament.
	
	\subsection{When does one number determine the lift?}
	
	The recovery argument uses the internal structure of a linear
	representation. Could a general principle explain why the value on
	the base suffices? For the ordinary lift $M=M_2$, both the
	complementary Lov\'asz number $h=\overline\vartheta(G)$ and the
	fractional chromatic number $r=\chi_f(G)$ also determine their own
	lifted values~\cite{CS}. They share with the complementary fractional
	Haemers bounds and projective rank the axioms of a spectral
	point~\cite{Vr}. In our convention~\cite{Zui,CS} such a point is normalized on
	$K_1$, monotone under homomorphisms, multiplicative under the OR
	product and additive under complete join. Csonka and
	Simonyi~\cite[\S5, Problem~5]{CS} asked whether for every spectral
	point $\phi$ the value $\phi(G)$ determines $\phi(M(G))$.
	
	Consider interpolating $h$ and $r$ by Vrana's probabilistic
	refinement~\cite{Vr}. For each $0<a<1$ this gives a spectral point
	$\phi_a$. On vertex-transitive graphs with an edge we prove
	\[
	\phi_a(G)=h^a r^{1-a},\qquad
	\Delta_{\phi_a}(G):=\phi_a(M(G))-\phi_a(G)
	=\Theta_a\!\left(\frac{1}{r h^a}\right).
	\]
	To see what the lift reveals, first take the $n$th OR power of
	$G$ and then lift it once. Multiplicativity replaces $h,r$ by
	$h^n,r^n$ in the estimate. Taking inverse $n$th roots eliminates
	the constant factors and gives
	\[
	\lim_{n\to\infty}\Delta_{\phi_a}(G^{\vee n})^{-1/n}=r h^a.
	\]
	Dividing this limit by $\phi_a(G)$ gives $r^a$. Thus the initial
	value and the decay rate of the increments together recover both
	$h$ and $r$.
	
	The pentagon supplies the difference we need. On $C_5$ we have
	$h=\sqrt5$ and $r=5/2$, so the ratio $r/h$ grows exponentially
	on OR powers. On complete graphs the ratio stays one. At $a=1/2$,
	for instance, $K_4\vee C_5^{\vee4}$ and $K_{125}$ both have value
	$125$, where $\vee$ denotes the OR product. Raising both graphs
	to the same OR power preserves equality while the ratio of their
	increments grows exponentially. At power $24$ we certify that the lift of the complete graph
	has the larger value (Theorem~\ref{thm:spectralno}).
	
	\begin{theorem}[Failure of determination]\label{thm:introspectral}
		There is a continuum of spectral points $\phi$ for each of which
		there are connected graphs $G,F$ satisfying
		\[
		\phi(G)=\phi(F),\qquad
		\phi(M(G))<\phi(M(F)).
		\]
		The ratio of the two positive increments can be arbitrarily large.
		For each such point, $M$ can also reverse a strict inequality
		between two connected vertex-transitive graphs.
	\end{theorem}
	
	This disproves the proposed inclusion
	$\mathrm{AS}\subseteq\mathcal C_{\mathrm{Myc}}$ in Problem~5
	of~\cite{CS}. The main step is the
	estimate for the increment (Theorem~\ref{thm:increment}). For the
	lower bound we split two dual weight assignments across the levels
	in identical proportions. This works for every graph with an edge.
	For the upper bound on vertex-transitive graphs we allow the two
	primal representations to pay different costs at the apex. The
	bounds even agree to leading order as $h/r\to0$. A final construction
	turns an approximate match of initial values into exact equality
	for every real interpolation weight, including irrational weights.
	
	\paragraph{Reading the proofs.}
	Sections~\ref{sec:pre}--\ref{sec:threshold} establish the capacity
	threshold. The reductions in Sections~\ref{sec:five} and~\ref{sec:good}
	use the threshold but do not require the quantitative estimate for
	the code size. Readers interested in the lift formula can go from
	the fitting matrices in Section~\ref{sec:rank} to
	Section~\ref{sec:lift}. The recovery argument in
	Section~\ref{sec:csonka} uses the upper construction of
	Theorem~\ref{thm:lift} but has its own lower bound.
	Section~\ref{sec:spectrum} develops the spectral counterexample
	independently of the reductions and rank calculations.
	
	\section{Preliminaries}\label{sec:pre}
	
	An \emph{ordered list} in a digraph is a list of vertices in which
	each earlier vertex sends an arc to every later vertex. All vertices
	are distinct since there are no loops. For digraphs $D_1,\ldots,D_d$
	we write $\bigvee_{i=1}^d D_i$ for the OR product, whose vertices are
	words in $\prod_{i=1}^d V(D_i)$ and whose arcs are witnessed in at least
	one coordinate. An ordered list in such a product is a list of words.
	We record the standard passage from ordered lists to symmetric
	cliques~\cite{KPS}.
	
	\begin{lemma}\label{lem:order}
		If $D^{\vee d}$ has an ordered list of size $M$, then for every
		positive integer $k$,
		\[
		\omega_s(D^{\vee dk})\ge\frac{M^k}{k(M-1)+1}.
		\]
		In particular, $\operatorname{Sp}(D)\ge M^{1/d}$.
	\end{lemma}
	\begin{proof}
		Label the list by $0,\ldots,M-1$. Concatenating $k$ entries gives
		$M^k$ different words. Partition them according to the sum of their
		$k$ labels. Two distinct label sequences having the same sum must
		be in one strict order at some position and in the other strict
		order at another position. The two corresponding blocks yield
		oppositely directed arcs. Each class is therefore a symmetric clique.
		There are at most $k(M-1)+1$ classes. Taking $dk$th roots and
		letting $k$ tend to infinity proves the last assertion.
	\end{proof}
	
	In particular, any digraph with an arc has capacity at least two.
	A homomorphism $D\to D'$ is a map preserving arcs. Applying it in
	every coordinate preserves ordered lists and symmetric cliques.
	The images stay distinct because the target has no loops. Thus
	$\operatorname{Sp}(D)\le\operatorname{Sp}(D')$.
	
	\paragraph{Adding the apex.}
	Lemma~\ref{lem:order} sets a concrete target. An ordered list of
	$2^d+1$ words of length $d$ suffices to beat the binary rate.
	Reserve the first word for the apex $a$ in every coordinate.
	For the other $2^d$ words we can then work entirely on paths.
	Each word needs just one coordinate at a path endpoint to receive
	an arc from the reserved word. Allowing different path lengths
	will let us lengthen one coordinate at a time.
	
	\begin{definition}\label{def:end}
		For positive integers $m_1,\ldots,m_d$, an \emph{endpoint list} is an
		ordered list of size $2^d$ in $\bigvee_{i=1}^d P_{m_i}$ such that
		every word $x$ has $x_i\in\{1,2m_i\}$ for some $i$.
	\end{definition}
	
	This formulation is related to the box construction for undirected
	cycles in Zhu~\cite[\S2]{Zhu}. We require every pair to have a witness
	in the prescribed direction. When $m_i=m$ for all $i$, the endpoint
	condition means exactly that $a^d$ sends an arc to every word.
	In the notation of Csonka and Simonyi~\cite{CS}, the cycle is $M_m(T_2)$,
	where $T_2$ is a single arc. Indeed, after deleting the apex, start at
	the top copy of the tail and visit the levels
	$m-1,m-2,\ldots,0,0,\ldots,m-2,m-1$, alternating between tail and
	head. The two copies at the top level are the path endpoints. Thus
	Definition~\ref{def:end} for equal paths is precisely the extension of
	\cite[Lemma~13]{CS} at $T_2$ asked for in \cite[\S4.2]{CS}.
	
	\section{Ordered Codes with Free Coordinates}\label{sec:path}
	
	Map a word on $d$ paths to its vector of parities in $\{0,1\}^d$.
	At a coordinate witnessing a forward arc, the earlier letter is odd
	and the later one even. Hence the parity map is injective on an
	ordered list. Thus there is room for at most $2^d$ words on $d$ paths.
	To gain even one extra word by prepending the apex we need every
	parity pattern, with an endpoint in each word. A free coordinate
	lets one pattern represent several of these words at once.
	
	\subsection{Ordered patterns and free coordinates}
	
	A \emph{pattern} $P=(p_1,\ldots,p_d)$ on $D_1,\ldots,D_d$
	has $p_i\in V(D_i)\cup\{*\}$. A star denotes a free coordinate.
	Write
	\[
	I(P)=\{i\in[d]\mid p_i\ne *\},\qquad c(P)=|I(P)|.
	\]
	The cost counts the coordinates already occupied. For two
	patterns $P,Q$ a \emph{witness} is an index $i\in I(P)\cap I(Q)$
	with $p_i\to q_i$ in $D_i$. A list is ordered if every earlier
	pattern has a witness to every later one. This witness survives
	\emph{every} filling of the stars on both sides. When all $D_i=D$
	we speak of patterns over $D$.
	
	We adapt the free-coordinate
	recursions of Mergen~\cite{Mergen} and
	Tomar~\cite[Definition~9.11 and Lemma~9.12]{TomarPrices} for
	undirected codes. In the directed setting the order of the patterns
	allows the recursion to keep every witness pointing forward.
	
	\begin{lemma}\label{lem:stars}
		Let $\mathcal P$ be an ordered list of at least two patterns of
		length $d$ over $D$. If $r>1$ satisfies
		$\sum_{P\in\mathcal P}r^{-c(P)}=1$, then $\operatorname{Sp}(D)\ge r$.
	\end{lemma}
	\begin{proof}
		Each pattern participates in a comparison and so has positive
		cost. The left side decreases continuously from $|\mathcal P|$ at
		$r=1$ to zero as $r\to\infty$.
		Write $\tau_n$ for the largest size of an ordered list of ordinary words
		of length $n$, with $\tau_0=1$. For $n\ge d$, use the patterns in order.
		In the block for $P$, fill its stars and then the $n-d$ trailing
		positions with a maximum ordered list on $n-c(P)$ coordinates.
		Comparisons within the block use this list, and those between blocks
		use the fixed witnesses. Thus
		\[
		\tau_n\ge\sum_{P\in\mathcal P}\tau_{n-c(P)} .
		\]
		Dividing by $r^n$ gives
		\[
		\frac{\tau_n}{r^n}\ge\sum_{P\in\mathcal P}r^{-c(P)}
		\frac{\tau_{n-c(P)}}{r^{n-c(P)}}.
		\]
		The coefficients sum to one, and $0\le n-c(P)<n$. Induction gives
		$\tau_n\ge C r^n$ for $C=\min(\tau_j/r^j\mid 0\le j<d)>0$.
		Lemma~\ref{lem:order} now gives
		$\operatorname{Sp}(D)\ge \tau_n^{1/n}\ge C^{1/n}r$ for every $n\ge1$.
	\end{proof}
	
	\subsection{Constructing and evaluating the codes}
	
	For an ordered list $\mathcal P$ write
	$C_{\mathcal P}(z)=\sum_{P\in\mathcal P}z^{c(P)}$.
	At $z=1$ this counts patterns. On paths, filling every star
	independently with $1$ or $2$ gives $2^{d-c(P)}$ words per pattern,
	so $2^d C_{\mathcal P}(1/2)$ counts the resulting words. We aim
	for $C_{\mathcal P}(1/2)=1$ with a fixed endpoint in every pattern.
	
	The polynomial $F_j$ below counts descendants of one fixed letter
	after $j$ rounds of replacement, and $\Pi_m$ counts the entire
	path list before the apex is added. For $z\ge0$ put
	\[
	F_0(z)=z,\qquad F_{j+1}(z)=F_j(z)^2+2F_j(z)^3 .
	\]
	Recall the lengths $d_m$ from Theorem~\ref{thm:alternating}. Define
	\begin{align*}
		\Pi_3(z)&=z^2+z^3+10z^4,\\
		\Pi_m(z)&=F_{m-3}(z)^2
		\big(3F_{m-4}(z)^2+26F_{m-4}(z)^3\big)
		\qquad(m\ge4).
	\end{align*}
	
	\begin{theorem}[Ordered patterns on odd cycles]\label{thm:stars}
		For every $m\ge3$ there is an endpoint list on $d_m$ copies of $P_m$.
		Let $\rho_m>1$ be the unique solution of
		\[
		\rho_m^{-d_m}+\Pi_m(1/\rho_m)=1 .
		\]
		Then
		\[
		\operatorname{Sp}(A_m)\ge\rho_m>(2^{d_m}+1)^{1/d_m}.
		\]
		As $m\to\infty$,
		\[
		\rho_m-2\sim \frac{32}{125}\left(\frac25\right)^{m-4}2^{-d_m}.
		\]
	\end{theorem}
	
	\begin{proof}
		We start with two short lists. A substitution will lengthen
		individual paths while preserving all forward comparisons and
		fixed endpoints. We then evaluate the cost polynomial twice,
		first for binary fillings and then for recursive fillings.
		
		\emph{The two initial lists.}
		In each table read the tuples from left to right, then continue
		on the next line. The left column gives their indices in this
		order. Entry $i$ of a tuple is a vertex of $P_{m_i}$ or a star.
		In particular, the right endpoint in that position is $2m_i$.
		{\small
			\setlength{\tabcolsep}{4.5pt}
			\begin{center}
				\begin{tabular}{@{}rcccc@{}}
					\toprule
					Indices & \multicolumn{4}{c}{Patterns on $P_3,P_3,P_3,P_3$}\\
					\midrule
					1--4 & \pat{3,*,*,1} & \pat{1,5,5,2} & \pat{3,6,5,2} & \pat{2,1,3,5} \\
					5--8 & \pat{2,3,3,6} & \pat{2,2,1,3} & \pat{2,5,2,1} & \pat{5,1,4,2} \\
					9--12 & \pat{5,2,6,2} & \pat{6,5,4,2} & \pat{4,4,1,4} & \pat{4,6,2,*} \\
					\bottomrule
				\end{tabular}
			\end{center}
		}
		
		For example, $\pat{3,*,*,1}$ has cost two and meets the left
		endpoint in position four. It precedes $\pat{1,5,5,2}$ because
		$1\to2$ in that position. The four binary fillings of the first
		pattern are
		\[
		\pat{3,1,1,1},\quad\pat{3,1,2,1},\quad
		\pat{3,2,1,1},\quad\pat{3,2,2,1}.
		\]
		They are ordered by their first differing position. All four retain
		the witness to the second pattern. The last pattern in the table
		has cost three, and the other ten have cost four. This gives $\Pi_3$.
		{\small
			\setlength{\tabcolsep}{4.5pt}
			\begin{center}
				\begin{tabular}{@{}rccccc@{}}
					\toprule
					Indices & \multicolumn{5}{c}{Patterns on $P_3,P_3,P_4,P_4,P_4$}\\
					\midrule
					1--5 & \pat{3,3,3,1,*} & \pat{5,5,1,2,7} & \pat{5,5,2,1,7} & \pat{4,5,3,1,7} & \pat{6,5,4,3,7} \\
					6--10 & \pat{6,5,3,2,7} & \pat{3,3,3,2,8} & \pat{1,3,2,2,7} & \pat{1,4,5,7,7} & \pat{3,4,5,7,8} \\
					11--15 & \pat{3,3,4,*,8} & \pat{2,5,7,3,8} & \pat{3,4,7,8,3} & \pat{1,4,6,5,5} & \pat{3,4,8,6,3} \\
					16--20 & \pat{2,6,*,3,5} & \pat{2,6,3,2,5} & \pat{2,1,2,2,5} & \pat{5,4,7,8,4} & \pat{4,6,7,5,6} \\
					21--25 & \pat{1,4,6,5,4} & \pat{2,1,6,5,6} & \pat{4,3,1,4,6} & \pat{2,2,8,5,6} & \pat{5,4,8,6,4} \\
					26--29 & \pat{6,4,3,6,4} & \pat{4,1,2,4,6} & \pat{4,2,4,4,1} & \pat{6,2,4,4,2} \\
					\bottomrule
				\end{tabular}
			\end{center}
		}
		
		Here a $6$ is a right endpoint only in the first two positions.
		For example, pattern 16 is $\pat{2,6,*,3,5}$ and uses the right
		endpoint in position two. Patterns 1, 11 and 16 have cost four.
		All remaining patterns have cost five.
		
		Both lists were found by finite search. To verify either list,
		check the fixed endpoint condition in each tuple. For each pair
		$x,y$ in the prescribed order, take the least index $i$ at which
		both entries are fixed, $x_i$ is odd and $|x_i-y_i|=1$.
		The counts by this first witness are $(22,13,17,14)$ and
		$(106,118,53,64,65)$, respectively. They sum to $\binom{12}{2}=66$
		and $\binom{29}{2}=406$, so no pair is left over.
		
		\emph{Replacing one coordinate.}
		For each fixed letter $s$ on $P_j$ we now use three patterns on
		three copies of $P_{j+1}$. Add $s$ to the fixed entries of the
		appropriate array, leaving stars unchanged. Rows index the
		three choices in order. Columns index the three new positions.
		The entries here are offsets, so a zero keeps the original letter.
		\[
		U'=\begin{pmatrix}
			*&0&2\\ 2&1&0\\0&2&1
		\end{pmatrix}\quad(s\ \text{odd}),\qquad
		V'=\begin{pmatrix}
			1&2&0\\0&1&2\\2&0&*
		\end{pmatrix}\quad(s\ \text{even}).
		\]
		For example, replacing the letter $3$ gives
		$\pat{*,3,5},\pat{5,4,3},\pat{3,5,4}$.
		The internal pairs $(1,2),(1,3),(2,3)$ have witnesses $(2,3,3)$
		in $U'$ and $(1,1,2)$ in $V'$. For an old arc $s\to s+\delta$,
		the following matrices give the positions witnessing the nine
		forward comparisons from $U'$ to $V'$ after translation.
		\[
		W'_{-1}=\begin{pmatrix}2&3&2\\3&3&1\\2&1&1\end{pmatrix},
		\qquad
		W'_1=\begin{pmatrix}3&3&2\\3&1&1\\2&1&2\end{pmatrix}.
		\]
		More precisely, $k=(W'_\delta)_{i,j}$ means that row $i$ of
		$U'$ and row $j$ of $V'$ are both fixed in column $k$, with
		\[
		U'_{i,k}\ \text{even},\qquad
		|U'_{i,k}-V'_{j,k}-\delta|=1.
		\]
		After translation the first letter is odd and the two letters
		differ by one. For $3\to4$, for instance, $(W'_1)_{1,1}=3$
		selects the last coordinate of $\pat{*,3,5}$ and $\pat{5,6,4}$,
		where $5\to4$.
		
		Every row of $U'$ has a fixed zero and every row of $V'$ a fixed
		two. Thus both endpoint conditions persist. Expand an existing star
		to three stars, with just one choice. Keep the old order between blocks and the displayed order within
		each block. An old comparison in a replaced position persists by
		the witness matrices. Every other old comparison uses an unchanged
		position. For several replacements, carry them out one at a time.
		
		\emph{Counting the descendants.}
		Starting from one fixed letter, $h$ rounds of expansion give length
		$3^h$ and cost polynomial $F_h$. Indeed the first substitution
		creates one row with two fixed entries and two with three. Further
		choices are independent at those entries and their costs add.
		Thus for $h\ge1$ the two fixed entries of the shorter row contribute
		$F_{h-1}(z)^2$, and the other two rows contribute
		$2F_{h-1}(z)^3$ together. A star contributes the factor one,
		regardless of how many times it expands.
		
		For $m\ge4$ expand
		the first two positions of the five-path list $m-3$ times and its
		last three positions $m-4$ times. The resulting length is
		$2\cdot3^{m-3}+3\cdot3^{m-4}=d_m$. All three stars of the seed are
		in the last three positions, one in each of three patterns, giving
		precisely $\Pi_m$. For instance, at $m=4$ only positions one and two
		expand. The new list has $29\cdot 3^2=261$ patterns of length nine,
		with
		\[
		\Pi_4(z)=(z^2+2z^3)^2(3z^2+26z^3)
		=3z^6+38z^7+116z^8+104z^9.
		\]
		The number of binary fillings is therefore
		$3\cdot8+38\cdot4+116\cdot2+104=512$.
		
		\emph{Two ways to fill the stars.}
		Since $F_j(1/2)=1/2$, both constructions have $\Pi_m(1/2)=1$.
		Filling each star independently with the ordered arc $1\to2$ and
		using lexicographic order within each pattern yields
		$2^{d_m}\Pi_m(1/2)=2^{d_m}$ ordinary words. To get the sharper bound,
		keep the stars and prepend the fixed pattern $a^{d_m}$.
		Lemma~\ref{lem:stars} gives $\rho_m$. At
		$x=(2^{d_m}+1)^{1/d_m}$, each pattern of cost $c$ contributes
		$x^{-d_m}x^{d_m-c}$, which strictly exceeds the contribution of
		its $2^{d_m-c}$ binary fillings whenever $c<d_m$.
		Summing and including the apex gives
		$x^{-d_m}+\Pi_m(1/x)>(1+2^{d_m})x^{-d_m}=1$,
		since at least one star survives. The function $u\mapsto u^{-d_m}+\Pi_m(1/u)$
		is strictly decreasing for $u>0$, so $\rho_m>x$.
		
		\emph{The excess over two.}
		For the asymptotic estimate write $d=d_m$ and
		$g(x)=x^{-d}+\Pi_m(1/x)$. A pattern chosen with probability
		$2^{-c(P)}$ from the path list has expected cost
		$L_m=\Pi_m'(1/2)/2$. Each substitution multiplies the expected
		cost of a fixed position by $5/2$, since the three rows have
		probabilities $1/2,1/4,1/4$. The first two positions of the
		five-path seed are always fixed, and the last three have expected
		total cost $3-3/16$, since each of the three patterns with
		one star has probability $2^{-4}$. Hence for $m\ge4$,
		\[
		L_m=\left(2\cdot\frac52+3-\frac3{16}\right)
		\left(\frac52\right)^{m-4}
		=\frac{125}{16}\left(\frac52\right)^{m-4}.
		\]
		We have $g(2)=1+2^{-d}$ and
		$-g'(2)=(L_m+d2^{-d})/2$. All costs lie in $[1,d]$, so
		$g(x)\le (2/x)g(2)$ for $x\ge2$, giving
		$\rho_m\le2+2^{1-d}$. Throughout $[2,\rho_m]$, each summand of
		$-g'(x)$ differs from its value at two by a factor between
		$(1+2^{-d})^{-d-1}$ and one. The lower factor tends to one since $d2^{-d}\to0$.
		For some $\xi\in(2,\rho_m)$ the mean value theorem gives
		\[
		\rho_m-2=\frac{g(2)-g(\rho_m)}{-g'(\xi)}
		\sim\frac{2^{1-d}}{L_m}
		=\frac{32}{125}\left(\frac25\right)^{m-4}2^{-d_m}.
		\]
	\end{proof}
	
	\paragraph{Numerical bounds.}
	For the seven-cycle the equation is $x^4=x^2+x+11$, giving a lower
	bound greater than $2.03592390$. For the nine-cycle it is
	\[
	x^9=1+(3x+26)(x+2)^2 .
	\]
	The ordinary length-nine list, with the apex prepended, has $513$
	words. Keeping its free coordinates gives a lower bound greater
	than $2.00049943$.
	
	These strict numerical bounds can also be checked without finding
	the roots. Substitution of the two rational decimals on the left
	side of $\rho^{-d_m}+\Pi_m(1/\rho)=1$ gives a value strictly greater
	than one in each case.
	
	\begin{proof}[Proof of Theorem~\ref{thm:alternating}]
		For $m=1$ take $1,2$ on $P_1$, and for $m=2$ take
		$\pat{3,1},\pat{4,3},\pat{1,2},\pat{2,4}$ on two copies of $P_2$. In the latter list the six
		pairs in lexicographic order of their indices have witnesses
		$1,2,1,2,2,1$. For $m\ge3$ use the ordinary fillings of
		Theorem~\ref{thm:stars}. The endpoint condition permits prepending
		$a^{d_m}$ in all cases. Apply Lemma~\ref{lem:order}.
	\end{proof}
	
	Appendix~\ref{sec:plain} gives an alternative construction using
	only ordinary words, and a limitation on any replacement that
	operates on one coordinate at a time using at most three new ones.
	
	\section{The Capacity Threshold for Digraphs}\label{sec:threshold}
	
	Section~\ref{sec:path} gives a lower bound whenever we can find
	an alternating odd cycle. To prove the converse we need an upper
	bound when the search fails. Splitting each vertex into its outgoing
	and incoming copies serves both purposes. A path between copies
	finds the cycle, and separated components supply the labels for
	a rank-two matrix.
	
	\subsection{Detecting cycles and certifying the threshold}
	
	A closed walk with the orientation pattern of $A_m$ need not
	immediately exhibit a simple alternating cycle. The shortest such
	walk does (Figure~\ref{fig:liftpath}). The following length bound will also let us use walks
	in Appendices~\ref{sec:projection} and~\ref{sec:hard}.
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=0.84cm,y=0.74cm,>=stealth,
			pt/.style={circle,draw=black!70,fill=white,minimum size=6.0mm,inner sep=1pt,font=\small},
			lab/.style={font=\small,text=black!85}]
			\foreach \i/\x/\y/\name in {0/0/1.5/a,1/1.65/2.43/1,2/3.30/1.5/2,3/2.67/-.32/3,4/.63/-.32/4}{
				\node[pt] (a\i) at (\x,\y) {$\name$};}
			\foreach \u/\v in {0/1,0/4,1/2,3/2,3/4}
			\draw[->,thick,teal!72!black] (a\u)--(a\v);
			\node[lab] at (1.65,-1.15) {$A_2$};
			\draw[->,semithick,gray] (4.1,1.0)--(5.12,1.0);
			\foreach \i/\name in {0/1,1/2,2/3,3/4,4/a,5/1}{
				\pgfmathsetmacro{\yy}{.35+1.35*mod(\i,2)}
				\node[pt] (b\i) at (5.83+1.42*\i,\yy) {$\name$};}
			\foreach \u/\v in {0/1,1/2,2/3,3/4,4/5}
			\draw[thick,teal!72!black] (b\u)--(b\v);
			\draw[thin,orange!80!black] (b0) circle [radius=3.8mm];
			\draw[thin,orange!80!black] (b5) circle [radius=3.8mm];
			\node[lab] at (9.38,2.48) {Right copies};
			\node[lab] at (9.38,-.41) {Left copies};
			\node[lab] at (9.38,-1.15) {A path from $1_L$ to $1_R$ in $B_{A_2}$};
		\end{tikzpicture}
		\caption{The two copies of the exceptional vertex become the ends
			of the path. Each internal vertex uses only one copy. Isolated copies
			are omitted.}
		\label{fig:liftpath}
	\end{figure}
	
	\begin{lemma}\label{lem:path}
		The length $g_{\mathrm{alt}}(D)$ of a shortest alternating odd cycle satisfies
		\[
		g_{\mathrm{alt}}(D)=\min\bigl(\operatorname{dist}_{B_D}(v_L,v_R)\mid v\in V(D)\bigr),
		\]
		with value $+\infty$ if there is no such cycle. In particular, if
		$A_m$ maps homomorphically to $D$, then $D$ contains an alternating
		odd cycle of length at most $2m+1$.
	\end{lemma}
	\begin{proof}
		Start at the exceptional vertex of the cycle, first traversing its
		outgoing edge. Lift each source to the left side and each sink to
		the right side. The result is a walk between the two copies of the
		exceptional vertex. The same lifting works for any homomorphic
		image, proving one inequality.
		
		For the other inequality choose a shortest path between two copies
		of a vertex, minimizing over the vertex as well. The path has odd
		length at least three because the digraph is loopless. Its projection
		to $D$ has no repeated vertex except for the endpoints. A repetition
		on the same side would repeat a vertex of the path. A repetition
		on opposite sides would give a shorter path between two copies of
		another vertex. Thus the projection gives a cycle. Every internal
		left vertex is a source on the cycle and every internal right vertex
		is a sink, as required.
	\end{proof}
	
	Computing the shortest obstruction would require more information
	than we need at the threshold. It suffices to know which copies
	are connected. The same component labels will also tell us how to
	color the vertices when no obstruction exists.
	
	\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
		If $D$ contains an alternating odd cycle, Theorem~\ref{thm:alternating}
		and monotonicity give $\operatorname{Sp}(D)>2$. This proves
		\textup{(i)}$\Rightarrow$\textup{(ii)}. Lemma~\ref{lem:path} gives
		\textup{(ii)}$\Leftrightarrow$\textup{(iii)}. Under \textup{(iii)},
		color $v$ by the component of $v_R$. All out-neighbors of $v$ have
		the color of the component of $v_L$, different from its own color.
		Thus \textup{(iv)} holds.
		
		Given a coloring for \textup{(iv)}, take distinct real labels for
		its colors. Let $a_v$ be the label of $v$ and $b_v$ the common label
		of its out-neighbors. If $v$ is a sink, choose any $b_v\ne a_v$.
		Then
		\[
		M_{u,v}=a_v-b_u
		\]
		has rank at most two, nonzero diagonal, and zeros on the arcs.
		Finally, for any matrix $M$ as in \textup{(v)}, the restriction
		of $M^{\otimes n}$ to a symmetric clique of $D^{\vee n}$ in both
		rows and columns is diagonal and nonsingular. Its size is at most
		$\operatorname{rank}(M)^n\le 2^n$. This proves \textup{(i)}.
		
		Computing the components of $B_D$ and comparing the two labels
		at each vertex takes linear time. Write $\ell(v)$ and $r(v)$ for the component numbers of $v_L$
		and $v_R$. If $\ell(v)\ne r(v)$ for every $v$, return the two
		lists of labels. They encode the factorization
		\[
		M_{u,v}=\begin{pmatrix}1&-\ell(u)\end{pmatrix}
		\begin{pmatrix}r(v)\\1\end{pmatrix}
		\]
		since $u\to v$ implies $\ell(u)=r(v)$. This avoids writing a
		quadratic-size matrix. Otherwise take a simple path in a spanning tree between
		two copies of one vertex. Scan the path, storing the position at which each original vertex
		first appears. Among vertices appearing twice, keep the pair of
		positions at minimum distance. Such a pair exists because the
		endpoints project to the same vertex, and a simple path visits
		at most two copies of any original vertex. The intervening subpath
		projects to an alternating odd cycle by the same argument as in
		Lemma~\ref{lem:path}. This produces either certificate in linear time. The cycle
		returned need not be a shortest one.
	\end{proof}
	
	\paragraph{The field size.}
	There is a small distinction between an unrestricted palette and
	a specified finite palette. Contract each component of $B_D$ to
	a point and put an undirected edge between the points corresponding
	to $v_L$ and $v_R$ for each $v$. Denote the resulting graph by
	$Q_D$, retaining any loops. Thus an edge of $B_D$ imposes
	equality of component labels, whereas the edge of $Q_D$ indexed
	by $v$ requires the two labels at $v$ to differ. A loop precludes a proper coloring.
	
	For a finite field this is the scalar case of the block criterion
	of Ganz~\cite[Section~8.1]{Ganz}. We give the direct proof for all
	fields and identify the two graph conventions in Section~\ref{sec:rank}.
	
	\begin{proposition}\label{prop:field}
		Let $\mathbb F$ be any field. A matrix over $\mathbb F$ of rank
		at most two with nonzero diagonal and zeros on the arcs of $D$
		exists if and only if $Q_D$ admits a proper coloring by the points
		of the projective line over $\mathbb F$. For a field of order $q$
		this is the condition $\chi(Q_D)\le q+1$.
	\end{proposition}
	\begin{proof}
		Write the matrix entries as $M_{u,v}=f_u(z_v)$, where $f_u$ is a
		linear functional on $\mathbb F^2$ and $z_v\in\mathbb F^2$. Such
		a factorization follows from the rank bound. The diagonal condition
		implies that both factors at each vertex are nonzero. Label $u_L$
		by $\ker f_u$ and $v_R$ by the span of $z_v$. On an arc these
		one-dimensional spaces coincide. At the two copies of any vertex
		they differ. This gives the required coloring.
		
		Conversely, assign the color of each component to all its vertices
		in $B_D$. Take any nonzero vector on the line assigned to $v_R$
		and any nonzero functional with kernel the line assigned to $v_L$.
		Their evaluations give the desired matrix. Over a field of order
		$q$ there are $(q^2-1)/(q-1)=q+1$ lines.
	\end{proof}
	
	\begin{example}
		For $p\ge 3$ let $\vec S_p$ have vertices $(i,j)$ with $i,j\in[p]$
		and $i\ne j$, with an arc from $(i,j)$ to $(k,\ell)$ when $j=k$.
		In $B_{\vec S_p}$ the left vertices with second entry $j$ and
		the right vertices with first entry $j$ form a complete bipartite
		component. There are $p$ such components and $Q_{\vec S_p}$ is
		$K_p$ after suppressing parallel edges. Thus the capacity is two
		for every $p$, while the least possible size of a palette for the
		component graph is unbounded.
	\end{example}
	
	\subsection{The smallest capacity above two}\label{sec:extreme}
	
	The cycles in Theorem~\ref{thm:alternating} are extremal for a
	question about general digraphs. Write $\lambda_m=\operatorname{Sp}(A_m)$
	and let $d_m$ be as in that theorem.
	
	\begin{theorem}\label{thm:min}
		For each $N\ge 3$, put $m=\lfloor (N-1)/2\rfloor$. Then
		\[
		\min\bigl(\operatorname{Sp}(D)\mid |V(D)|=N,\
		\operatorname{Sp}(D)>2\bigr)=\lambda_m.
		\]
		The sequence $(\lambda_m)_{m\ge 1}$ is nonincreasing and satisfies
		\[
		2<(2^{d_m}+1)^{1/d_m}\le\lambda_m
		\le 1+\sec\left(\frac{\pi}{2m+1}\right).
		\]
		In particular, $\lambda_1=3$, $\lambda_2=\sqrt{5}$, and
		$\lim_{m\to\infty}\lambda_m=2$.
	\end{theorem}
	\begin{proof}
		For $j>m$ fix the apex and all letters up to $2m$, and send every
		larger letter to $2m-1$ if it is odd and to $2m$ otherwise. This maps
		$A_j$ to $A_m$ since consecutive letters stay consecutive with the
		same parities and both endpoints map to endpoints. This proves monotonicity. By Theorem~\ref{thm:threshold},
		any $D$ in the minimum contains an $A_i$ with $i\le m$. Its
		capacity is at least $\lambda_i\ge\lambda_m$. Conversely, add
		$N-(2m+1)$ isolated vertices to $A_m$. The resulting digraph and
		$A_m$ map to each other, giving equality.
		
		For completeness, we give the orthogonal representation argument
		for the upper bound~\cite{Lov}. Put $n=2m+1$, $c=\cos(\pi/n)$,
		$\theta=\pi-\pi/n$, and number the cycle vertices consecutively
		from $0$ to $n-1$. The unit vectors
		\[
		u_j=\frac{1}{\sqrt{1+c}}
		\big(\cos(j\theta),\sin(j\theta),\sqrt{c}\big)
		\]
		are orthogonal at adjacent vertices, since $\cos\theta=-c$ and
		$n\theta=2m\pi$. For each word $x$ of length $t$ take
		$\bigotimes_{i=1}^t u_{x_i}$. The words of a symmetric clique
		give pairwise orthogonal unit vectors. Each has squared inner
		product $(c/(1+c))^t$ with the $t$-fold tensor power of the last
		coordinate vector. Summing over the clique gives at most one,
		so the capacity is at most $(1+c)/c$. The lower bound follows
		from Theorem~\ref{thm:alternating}. Substitution at $m=1,2$ gives
		the stated equalities.
	\end{proof}
	
	The upper bound also applies to ordered lists, since one arc
	already gives orthogonality. For a fixed $d$ and all sufficiently
	large $m$, its $d$th power is strictly less than $2^d+1$. Thus no
	bounded set of word lengths suffices to detect capacity greater
	than two by ordered lists. Similarly no finite list of forbidden
	homomorphic images can characterize the threshold. Indeed, each
	forbidden digraph would itself have capacity greater than two, and
	a sufficiently long $A_m$ has smaller capacity than every member
	of a given finite list. By monotonicity none can map to $A_m$.
	
	\section{Choosing and Counting Orientations}\label{sec:five}
	
	No fixed list of short cycles detects all digraphs of capacity
	greater than two. Yet for the graphs in our reduction, two lengths
	suffice to force a gap. In the negative case every orientation
	contains $A_1$ or $A_2$. In the positive case a satisfying assignment gives a choice of
	directions that extends to a global certificate excluding alternating
	cycles of \emph{every} length.
	
	For counting we need to control how many such extensions exist.
	We will arrange for a known solution to survive in every instance
	while the remaining solutions encode the accepting inputs of a
	circuit. This gives Theorems~\ref{thm:hard} and~\ref{thm:introcount}.
	
	For a graph $G$ with an edge let $N(G)$ count the orientations of
	capacity two and let $N_5(G)$ count the orientations avoiding $A_1$
	and $A_2$. A factor-$R$ estimate of a positive number $z$ is a number
	in $[z/R,Rz]$.
	
	\begin{theorem}\label{thm:five}
		On connected $3$-degenerate graphs of maximum degree at most five the
		following hold.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item The gap in Theorem~\ref{thm:hard} is NP-hard, even with a proper
			$4$-coloring supplied.
			\item Both $N$ and $N_5$ are $\#\mathrm P$-complete under polynomial-time
			reductions using a single counting query, even with a proper $3$-coloring
			and a capacity-two orientation supplied.
			\item For an absolute $c>0$, obtaining a factor-$2^{cn}$ estimate of
			either count on $n$ vertices is NP-hard with the same supplied solutions.
		\end{enumerate}
	\end{theorem}
	
	We prove the three parts together. The reduction first encodes
	truth values by the two cyclic orientations of a triangle.
	In Section~\ref{sec:fivecounts} we will count extensions twice.
	The local count $N_5$ allows independent choices at distant parts
	of the graph. For $N$ we will show that a common set of three labels
	is forced across those same parts. The distinction first appears on a clause pentagon. Four of its
	edges carry literal signs. The fifth may be free in a local solution,
	but its direction is forced once the colors of its ends are fixed.
	
	\subsection{Encoding variables and clauses}
	On an ordered edge $(u,v)$ write $+1$ for $u\to v$ and $-1$ for
	$v\to u$. With colors in $\mathbb Z_3$, say a coloring realizes
	an orientation if the difference of colors along every arc is $+1$.
	A proper coloring determines exactly one such orientation. Its
	capacity is two if the graph has an edge.
	
	A \emph{strip} is a sequence of vertices with edges between positions
	at distance one or two. It joins its first ordered pair to its last
	ordered pair. We use twelve private vertices between the two pairs.
	In an orientation avoiding $A_1$, every three consecutive vertices
	form a cyclic triangle. Hence all consecutive edges in the order of
	the sequence have the same sign. More explicitly, write the strip as
	$(w_0,\ldots,w_{15})$ with ordered ends $(w_0,w_1)$ and
	$(w_{14},w_{15})$. If the first sign is $s$, cyclicity forces sign
	$s$ on $(w_1,w_2)$ and $-s$ on $(w_0,w_2)$. Inductively all
	distance-one signs are $s$ and all distance-two signs are $-s$. In a realizing coloring $f(w_j)=f(w_0)+js$ in $\mathbb Z_3$.
	In particular $f(w_{15})=f(w_0)$, since the strip has fifteen steps.
	
	For branching, use a triangular prism (Figure~\ref{fig:prisms}) with the three matching edges
	each completed to a triangle. Its two columns $(a_i)_{i\in\mathbb Z_3}$
	and $(b_i)_{i\in\mathbb Z_3}$ are triangles, and each row
	$(a_i,b_i,c_i)$ is a triangle. There are no further edges.
	
	\begin{figure}[H]
		\centering
		\begin{tikzpicture}[x=.97cm,y=.97cm,thick,>=stealth,
			dot/.style={draw,circle,inner sep=1.7pt,fill=white,font=\small}]
			\foreach \i/\x in {0/0,1/2.1,2/4.2}{
				\node[dot] (a\i) at (\x,.95) {$a_{\i}$};
				\node[dot] (b\i) at (\x,-.95) {$b_{\i}$};
				\node[dot,draw=teal!80!black] (c\i) at (\x+.72,0) {$c_{\i}$};
				\draw[->,teal!75!black] (a\i)--(b\i);
				\draw[->,teal!75!black] (b\i)--(c\i);
				\draw[->,teal!75!black] (c\i)--(a\i);
			}
			\foreach \i/\j in {0/1,1/2}{
				\draw[->] (a\i)--(a\j);
				\draw[->] (b\i)--(b\j);
			}
			\draw[->] (a2) to[bend right=26] (a0);
			\draw[->] (b2) to[bend left=26] (b0);
			\foreach \i/\x/\y in {0/7.2/.2,1/8.3/1.2,2/9.7/1.2,3/10.8/.2,4/9/-.95}{
				\node[dot] (x\i) at (\x,\y) {$u_\i$};
			}
			\draw[teal!75!black] (x0)--node[above left,font=\small] {$-x$} (x1)
			--node[above,font=\small] {$y$} (x2)
			--node[above right,font=\small] {$-x$} (x3)
			--node[below right,font=\small] {$z$} (x4);
			\draw[dashed] (x4)--(x0);
		\end{tikzpicture}
		\caption{The prism with the two signs $s=t=+1$ and a clause
			pentagon. In the prism the two triangles called columns are drawn
			horizontally. In the pentagon each solid edge is prescribed by its
			own strip, in order from $u_0$ to $u_4$. The dashed edge closes
			the cycle.}
		\label{fig:prisms}
	\end{figure}
	
	\begin{lemma}\label{lem:prism}
		The orientations of this prism avoiding $A_1,A_2$ are exactly the four
		choices with a common sign $s$ on the edges $(a_i,b_i)$ and a common
		sign $t$ on all edges $(a_i,a_{i+1})$, $(b_i,b_{i+1})$. Each is
		realized by
		\[
		f(a_i)=h+it,\qquad f(b_i)=h+it+s,\qquad f(c_i)=h+it-s
		\qquad(h\in\mathbb Z_3).
		\]
	\end{lemma}
	\begin{proof}
		All five triangles must be cyclic. Suppose the column signs are opposite.
		Index the columns so that $a_i\to a_{i+1}$ and $b_i\to b_{i-1}$.
		At least two matching edges have the same sign. By reversing all arcs
		and reversing the index order if necessary, assume that
		$a_{i-1}\to b_{i-1}$ and $a_i\to b_i$ for some $i$. Then
		\[
		b_i\longrightarrow c_i\longrightarrow a_i
		\longleftarrow a_{i-1}\longrightarrow b_{i-1}\longleftarrow b_i
		\]
		is $A_2$. Thus the two columns agree. If the matching signs differ, choose
		an index $i$ with $b_i\to a_i$ and $a_{i+1}\to b_{i+1}$, taking
		the common column direction as increasing. Then
		\[
		b_i\longrightarrow a_i\longleftarrow a_{i+2}
		\longleftarrow a_{i+1}\longrightarrow b_{i+1}\longleftarrow b_i
		\]
		is again $A_2$. Hence the matching signs agree. The displayed coloring verifies the
		converse.
	\end{proof}
	
	Each row may be used once as an end of a strip. At the starting end
	use $(u_i,c_i)$ and at the finishing end use $(c_i,u_i)$, choosing
	$u_i$ from $a_i,b_i$. These choices permit either $s$ or $-s$
	as the sign along the strip. Indeed the cyclic row has sign $s$ along
	$(a_i,b_i),(b_i,c_i),(c_i,a_i)$. Thus $(b_i,c_i)$ transmits
	$s$ and $(a_i,c_i)$ transmits $-s$ at a start, with the choices
	reversed at a finish. In particular, a strip between prisms
	can impose equality of their matching signs. The attachment adds one
	neighbor at $u_i$ and two at $c_i$, raising their degrees to five and
	four, respectively.
	
	\paragraph{Encoding clauses by pentagons.}
	A not-all-equal clause $\operatorname{NAE}(x,y,z)$ requires that the
	three literal signs in $\{+1,-1\}$ are not all equal. Negation switches
	the sign. Repeated literals are allowed. Write $v$ for the number of
	variables of a formula $\Phi$ using every variable, $m$ for the number
	of clauses and $p=4m$.
	
	Give each clause a private pentagon, with a chosen order around it.
	We require the first four edge signs in that order to be
	\begin{equation}\label{eq:pent-clause}
		-x,\quad y,\quad -x,\quad z .
	\end{equation}
	Each of the $p$ positions uses its own strip, terminating in the two
	vertices of the indicated pentagon edge in order. A pentagon vertex
	starts at degree two. It gains at most two neighbors as the first
	vertex of such a pair and at most one as the second. Its degree is
	therefore at most five.
	
	For each variable with $d$ positions make a chain of $d$ prisms.
	Consecutive prisms are linked by strips from row two to row one,
	copying the same matching sign along the chain. Use row zero of each
	prism for a different position. Between this row and the pentagon
	insert two more prisms, each entered in row zero and left in row one.
	Use strips throughout and copy the matching sign at each step.
	The strip between these two prisms starts at $(b_1,c_1)$ in the
	first and ends at $(c'_0,a'_0)$ in the second, so the strip sign
	is $s$. Add one extra edge $c_2c'_1$. On the last strip choose the
	starting edge to transmit the sign required by~\eqref{eq:pent-clause}.
	Thus the choice of the matching sign on the first prism of a variable
	fixes it on all its prisms. There are $3p$ prisms in all. Denote
	the graph by $G(\Phi)$.
	
	It helps to separate the two choices stored by a prism. The
	matching sign $s$ represents a variable and is copied along strips.
	The column sign $t$ can vary from prism to prism. In each
	intervening prism, changing $t$ shifts the colors at row one while
	keeping row zero and the transmitted literal fixed. The two intervening prisms let us realize all three
	color shifts, and the extra edge removes a duplicate realization.
	
	Every internal strip vertex has degree four. The extra edge increases
	the degrees of $c_2,c'_1$ to three and five, respectively. To see
	$3$-degeneracy, first remove all the vertices $c_2$ incident to
	extra edges. Each has degree three, and each removed vertex was in
	an unused row of its prism. Start at an end of a variable chain
	with an unused row. Delete $c_i$ of that row if present, then
	$a_i,b_i$. Each has degree at most three when deleted. In each
	remaining row first delete the column vertex unused by the strip,
	then the other column vertex and the third vertex if still present.
	Each column vertex has already lost a neighbor in its column.
	This again uses deletion degrees at most three. A strip with one
	end removed can be deleted from that end at degree at most two,
	leaving the opposite pair in place. This frees the next row. After
	removing the extra edges the prisms for each variable form a tree,
	so this procedure leaves only the disjoint clause pentagons.
	Reversing the deletion order gives an explicit proper $4$-coloring.
	Connectivity holds whenever the variable--clause incidence graph
	is connected.
	
	\paragraph{Satisfiability.}
	If $x=y=z$, the four signs in~\eqref{eq:pent-clause} alternate. Either
	direction of the fifth edge produces $A_2$. Consequently, avoiding
	$A_1,A_2$ requires a satisfying assignment. Conversely, if the clause
	is satisfied then
	\[
	-2x+y+z\equiv x+y+z\ne0\pmod3.
	\]
	Starting at any of the three colors, advance by the prescribed signs
	along the first four edges. This gives a proper coloring of the
	pentagon, including the closing edge.
	
	We must match the colors at both ends of each chain going to a
	pentagon. For each variable, choose the initial color of its first
	prism and all the column signs on the main chain. The coloring in
	Lemma~\ref{lem:prism} and propagation through the strips now color
	the main chain uniquely. We claim that there is a \emph{unique} extension to any prescribed compatible
	pentagon colors. This is the purpose of the extra edge.
	
	Consider the two intervening prisms at one position, with respective
	column signs $t_1,t_2$ and color offsets $h,h'$ as in
	Lemma~\ref{lem:prism}. Their input at row zero fixes $h$.
	The strip between them has fifteen steps of sign $s$ from $b_1$
	to $a'_0$. Thus $h'=h+t_1+s$ in $\mathbb Z_3$. The color difference
	from $c_2$ to $c'_1$ is
	\[
	(h'+t_2-s)-(h+2t_1-s)=-t_1+t_2+s.
	\]
	The extra edge excludes precisely $(t_1,t_2)=(-s,s)$. At row one of
	the second prism the colors depend on the two signs only through
	$t_1+t_2$. The three remaining pairs give three distinct residues,
	as shown below.
	\[
	\begin{array}{c|ccc}
		(t_1,t_2)&(s,s)&(-s,-s)&(s,-s)\\ \hline
		t_1+t_2\text{ in }\mathbb Z_3&-s&s&0
	\end{array}
	\]
	Every step on the last strip is fixed, and the two colors of the
	terminal pair already have the prescribed difference. Exactly one
	of the three residues therefore gives the required pair of colors.
	The choices for distinct positions are independent. This proves the
	extension claim and constructs a proper $3$-coloring, hence a
	capacity-two orientation, from any satisfying assignment.
	
	\subsection{Counting local and global solutions}\label{sec:fivecounts}
	
	Replace every original clause by its three cyclic rotations, counting
	all copies separately. Here and below $m$ includes the rotations.
	Write $Z(\Phi)$ for the number of satisfying sign assignments. Then
	\begin{equation}\label{eq:short-count}
		N_5(G(\Phi))=2^{4p}4^{m/3}Z(\Phi).
	\end{equation}
	Here $p=4m$ counts the prescribed positions after rotation.
	To calculate the contribution of a single clause, normalize
	$x=+1$ by reversing all signs if needed. Write $e$ for the sign
	of the closing edge from $u_4$ to $u_0$. A pentagon is alternating
	exactly when just one of the five cyclically consecutive pairs
	of signs agrees. In the table $+$ and $-$ stand for $+1$ and
	$-1$, respectively. Checking this count gives
	\[
	\begin{array}{ccc@{\qquad}c@{\qquad}c}
		x&y&z&(-x,y,-x,z)&\text{allowed }e\\
		\midrule
		+&+&+&(-,+,-,+)&\varnothing\\
		+&+&-&(-,+,-,-)&\{-1\}\\
		+&-&+&(-,-,-,+)&\{-1,+1\}\\
		+&-&-&(-,-,-,-)&\{-1,+1\}
	\end{array}
	\]
	Exactly one rotation of a satisfied triple has $x=y\ne z$.
	Thus the three closing edges together give $1\cdot2\cdot2=4$
	choices, even if a literal occurs twice. The $3p$ column signs
	and the $p$ extra edges contribute $2^{3p}2^p$ further choices,
	provided no additional short cycle constrains them.
	
	To see that these are all the restrictions, observe that crossing from one end pair of a
	strip to the other costs at least $\lceil(14-1)/2\rceil=7$ edges. Upon omitting the
	interiors of the strips the extra edges form a matching between
	distinct pairs of prisms. Thus no short cycle uses an extra edge.
	A cycle of length at most five that meets a prism lies in that
	prism and parts of its
	incident strips. The coloring of the prism extends down all those
	strips. A cycle confined to a strip also has a realizing coloring.
	At a pentagon, each attached strip meets the pentagon only in the two
	ends of its own edge. A cycle visiting more than one such edge must
	go around the pentagon, and any detour into a strip makes it longer
	than five. The remaining cycles lie in one attached strip. This proves
	\eqref{eq:short-count}.
	
	\paragraph{Extending a local solution.}
	Choose a distinguished variable $f$ and include, before taking
	rotations, the tautologies $\operatorname{NAE}(x,f,\neg f)$ for
	every variable $x\ne f$. These clauses ensure connectivity. Their
	second purpose is to turn every capacity-two orientation into one
	realized by a $3$-coloring.
	
	Indeed, by the component construction in the proof of
	Theorem~\ref{thm:threshold}, the vertices of such an orientation
	admit labels $(\alpha_u,\beta_u)$ with
	$\alpha_u\ne\beta_u$ and $\beta_u=\alpha_w$ on every arc
	$u\to w$. Each cyclic triangle uses the three ordered pairs
	\[
	(a,b),\quad (b,c),\quad (c,a)
	\]
	for distinct labels $a,b,c$. Call this set its palette. Two such
	palettes sharing two different pairs coincide, so successive triangles
	of a strip share a palette. In a prism with matching edges
	$a_i\to b_i$, the vertex $b_i$ has the same first label as the
	successor of $a_i$ in its column, since both receive an arc from $a_i$.
	Its second label is the first label of $b_{i+t}$, which equals the
	first label of $a_{i+2t}$. Thus the $b$ column uses precisely the
	pairs of the $a$ column, shifted by one step in the cyclic order.
	The row triangles then use the same palette. The other matching
	direction follows by exchanging the two columns. It follows that
	the full tree of prisms and strips of each variable has one palette.
	
	In the tautology for $x$, the two endpoints of the second pentagon
	edge belong to the palette of $f$. One is also on the first edge and
	the other on the third, hence both belong to the palette of $x$.
	The two pairs differ since their vertices are adjacent. Thus all
	variables have the same palette. This includes every pentagon vertex.
	Identifying its three pairs in cyclic order with $\mathbb Z_3$ gives
	a realizing coloring of the entire graph. This also fixes the extra edges. Among the three
	pairs only $(b,c)$ starts with $b$. Hence an arc from a vertex labeled $(a,b)$ must end at
	a vertex labeled $(b,c)$, even when that edge lies in no triangle. As the graph is connected,
	the coloring is unique up to the three global translations.
	
	For a fixed satisfying assignment, choose the initial color of
	each main chain, its column signs and the initial color of each
	pentagon. The unique extension proved above gives one coloring per
	choice. Distinct choices yield distinct colorings, and every proper
	coloring occurs this way. Dividing by the three translations gives
	\begin{equation}\label{eq:global-count}
		N(G(\Phi))=3^{v+m-1}2^p Z(\Phi).
	\end{equation}
	Here $3^v$ counts the initial colors of the variable chains and
	$3^m$ the initial colors of the pentagons. Only the $p$ main
	prisms supply free column signs. The other $2p$ column signs
	are fixed by the extension calculation, which explains the change
	from $2^{4p}$ in~\eqref{eq:short-count} to $2^p$ here.
	Both counts thus have an explicit multiplicative relation to the
	same formula, even though their sets of orientations can be very
	different.
	
	\subsection{Hardness of choosing and counting orientations}
	For completeness we specify how to obtain the formulas, keeping
	control of the multiplicities and the supplied solutions. Represent
	false by the sign of $f$ and true by the opposite sign. A gate
	$z=\operatorname{NAND}(x,y)$ is enforced exactly by
	\[
	\operatorname{NAE}(x,z,f),\quad
	\operatorname{NAE}(y,z,f),\quad
	\operatorname{NAE}(x,y,z).
	\]
	If either input is false one of the first two clauses forces $z$
	true. If both are true the third forces it false. Require the output
	$o$ to be true by $\operatorname{NAE}(o,f,f)$. Include the tautologies
	and rotations above. Each accepting input gives exactly two assignments,
	one per choice of $f$, since all gate values are determined. This
	proves part~\textup{(i)} by circuit satisfiability. Membership of the
	decision problem in NP follows by guessing an orientation and using
	Theorem~\ref{thm:threshold}. In
	the negative case every orientation contains $A_1$ or $A_2$.
	
	For the two counting parts let $C$ be a Boolean circuit of size $s$,
	counting inputs as well as gates, and let $M$ count its accepting
	inputs. Add a selector bit and $r$ extra input bits. When the selector
	is zero accept precisely the all-zero remaining input. When it is one
	use $C$ on the original input, ignoring all $r$ extra bits. This
	circuit has size $O(s+r)$ in the NAND basis. Its formula satisfies
	\[
	Z(\Phi)=2(1+2^r M).
	\]
	The known zero input supplies the promised coloring and orientation
	by the constructive proof above.
	
	For exact counting use $r=0$. From either
	\eqref{eq:short-count} or \eqref{eq:global-count} a single query
	recovers $Z(\Phi)$ and hence $M$ using integers of polynomial bit
	length. Counting accepting inputs of a Boolean circuit is
	$\#\mathrm P$-complete, as a polynomial-time witness verifier can
	be written as a circuit with the witness bits as inputs. To see membership in $\#\mathrm P$, guess
	one direction per edge and apply Theorem~\ref{thm:threshold}
	for $N$, or enumerate triangles and pentagons for $N_5$. This proves part~\textup{(ii)}.
	
	Finally take $r=s$. The formula and graph have size linear in $s$.
	For $M=0$ the relevant count is twice the known multiplier in
	\eqref{eq:short-count} or \eqref{eq:global-count}. For $M\ge1$ it
	exceeds that threshold by a factor greater than $2^s$. If $n\le Bs$
	for a constant $B$, then for any fixed positive $c<1/(2B)$ the two
	ranges remain disjoint even after a factor-$2^{cn}$ error in either
	direction. This proves part~\textup{(iii)} and
	Theorem~\ref{thm:five}, and hence Theorems~\ref{thm:hard}
	and~\ref{thm:introcount}.\hfill$\square$
	
	\paragraph{Robustness under deletions.}
	The obstruction in a negative instance can occur in many disjoint
	places, regardless of the orientation.
	
	\begin{corollary}\label{cor:robust}
		For an absolute $\delta>0$, it is NP-hard on the graph class of
		Theorem~\ref{thm:five}, even with a proper $4$-coloring supplied, to
		distinguish $3$-colorable graphs from graphs in which every orientation
		contains at least $\delta n$ vertex-disjoint copies of $A_1$ or $A_2$.
		In the latter case deleting any combination of fewer than $\delta n$
		vertices and edges leaves minimum capacity at least $\sqrt5$.
	\end{corollary}
	\begin{proof}
		Use the bounded-occurrence gap theorem for not-all-equal clauses
		of size three, as stated in~\cite[proof of Theorem~A.1]{BK}.
		For constants $D,\eta>0$ it is NP-hard to distinguish satisfiable
		formulas with at most $D$ occurrences per variable from such formulas
		where every assignment violates at least $\eta m$ of the $m$ clauses.
		Join the components of the incidence graph in a path, using one
		tautology $\operatorname{NAE}(x,y,\neg y)$ per link with a variable
		from each of its two components. This adds at most $m$ clauses and
		at most four occurrences per variable. Apply the graph construction
		directly, omitting the rotations and the common variable used for
		counting. Its order is $n=O(m)$.
		
		In any orientation read each variable sign from the first matching
		edge of its first prism. If an original clause is violated, its
		pentagon together with the three variable systems feeding it contains
		$A_1$ or $A_2$. Indeed, in their absence the copying argument forces
		the four alternating signs on the pentagon. Each such subgraph has
		bounded size since a variable has at most $D+4$ occurrences. A vertex
		belongs to only a bounded number of these subgraphs. In particular,
		a pentagon vertex belongs to at most two incident variable systems
		in addition to its own pentagon. Greedily selecting disjoint
		subgraphs from the violated clauses therefore yields $\Omega(m)$
		vertex-disjoint obstructions. Satisfiable inputs give the same
		proper $3$-coloring as before. Finally extend any orientation of
		the remaining graph arbitrarily to the original graph. Each
		deletion can destroy at most one member of the disjoint collection
		in that extension.
	\end{proof}
	
	\paragraph{Shift graphs and approximation.}
	Let $S_p$ be the underlying graph of $\vec S_p$ defined in
	Section~\ref{sec:threshold}. A graph $G$ admits a homomorphism
	to some $S_p$ exactly when it has an orientation of directed local
	chromatic number at most two~\cite[Proposition~3]{AS}. For one
	direction, orient each edge according to an available arc on its
	images. For the other, use the pairs $(a_v,b_v)$ in the proof of
	Theorem~\ref{thm:threshold}, renumbering the labels if necessary.
	
	\begin{corollary}
		For graphs of maximum degree at most five, each of the following
		decision problems is NP-complete.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item The existence of an orientation containing neither $A_1$ nor $A_2$.
			\item The existence of an orientation containing no alternating odd cycle.
			\item The existence of a homomorphism from the graph to $S_p$ for some $p$.
		\end{enumerate}
	\end{corollary}
	\begin{proof}
		In the first case of Theorem~\ref{thm:hard} all three answers are
		positive, and in the second case all three are negative. An orientation
		can be checked for the first condition by enumerating tuples of at most
		five vertices. For the other two use Theorem~\ref{thm:threshold}.
	\end{proof}
	
	Theorem~\ref{thm:fieldfree} and Corollary~\ref{thm:excycle} give another consequence. Replacing capacity by either asymptotic scalar rank or fractional rank over any fixed field in the minimization over orientations yields an NP-hard gap between $2$ and $5/2$. In the positive case take a cyclic orientation of a proper three-coloring. In the negative case restrict a fitting matrix to the alternating triangle or pentagon forced by the reduction. The same gap holds for the broadcast rate by the compatible-coloring criterion and the short-cycle bound of~\cite{BKL}. Restricting the index coding problem to such a cycle can only reduce its optimum, since all outside messages may be fixed and extra unknown messages on the cycle may be revealed.
	
	The same reduction rules out a polynomial-time algorithm returning
	an orientation with capacity at most $\rho\,s(G)$ for any fixed
	$\rho<\sqrt{5}/2$, unless $\mathrm P=\mathrm{NP}$. Indeed, in the
	first case its output would have capacity less than $\sqrt{5}$
	and so would avoid $A_1,A_2$. In the second case the output must
	contain one of them. Checking these two cycles suffices to distinguish
	the cases without computing the capacity of the returned orientation.
	
	\section{Making Every Shortest Odd Cycle Alternating}\label{sec:good}
	
	Section~\ref{sec:five} asks for an orientation that keeps all
	odd cycles at capacity two. We now reverse the objective on the
	shortest odd cycles. Can one orientation make the capacity of
	\emph{each} of them strictly greater than two? For a graph $G$ of finite odd girth $g=2k+1$ let
	$\mathcal C_g(G)$ consist of its cycles of length $g$. Define
	\[
	a(D,G)=\min\bigl(\operatorname{Sp}(D|_C)\mid C\in\mathcal C_g(G)\bigr),
	\qquad a(G)=\max\bigl(a(D,G)\mid D\in\mathcal O(G)\bigr).
	\]
	Here $D|_C$ retains only the vertices and directed edges of $C$.
	The minimum is taken after a single orientation of $G$ has been
	chosen, so two cycles using the same edge must agree on its direction.
	A shortest odd cycle is induced, as a chord creates a shorter odd
	cycle. By Theorem~\ref{thm:threshold}, $a(G)$ is either $2$ or
	$\lambda_k=\operatorname{Sp}(A_k)$. It is $\lambda_k$ precisely
	when $G$ has a \emph{good orientation}, one making all shortest odd
	cycles alternating.
	
	Alm\'asi and Simonyi~\cite[\S5, Question~5]{AS} ask for a
	characterization of such graphs analogous to the shift graph
	characterization for avoiding alternating odd cycles. One sufficient
	condition is a two-coloring with just one monochromatic edge per
	shortest odd cycle. Direct bichromatic edges from the first color to
	the second and the others arbitrarily. Su~\cite{SuW} gives such
	colorings for generalized Mycielskians of odd cycles, answering
	Question~4 of~\cite{AS}. Su~\cite{SuS} also gives examples showing
	that the sufficient condition is not necessary. We give a
	homomorphism characterization and determine the complexity of
	deciding the property.
	
	\subsection{A homomorphism criterion for shortest odd cycles}
	
	Read an edge along a walk with sign $+$ if the walk follows the arc
	and $-$ otherwise. Call an internal vertex a \emph{turn} if the
	two consecutive signs agree, so the edges form a directed path there.
	On a cycle also compare the last and first signs. The number of
	cyclic sign changes is even. An odd cycle therefore has either one
	turn, in which case it is alternating, or at least three.
	
	Fix an odd $g\ge3$. Set $B=g+1$ and $K=gB-1$. Give a nonempty
	walk of length $\ell$ with $t$ internal turns cost $B\ell-t$, without
	counting a turn at the join if the walk closes. The first edge costs
	$B$ and each further edge costs $B$ or $B-1$. An odd walk costs
	strictly less than $K$ precisely in the following two cases.
	\begin{enumerate}[label=\textup{(\roman*)}]
		\item Its length is less than $g$.
		\item Its length is $g$ and it has at least two internal turns.
	\end{enumerate}
	Indeed at length at least $g+2$ its cost is at least
	$(g+2)(B-1)+1>K$. Every closed odd walk contains an odd cycle no
	longer than the walk. In a graph of odd girth at least $g$, a closed
	walk of length $g$ must therefore be a simple cycle. Cutting it at
	any vertex loses at most one turn. Thus the absence of a closed
	odd walk of cost less than $K$ says precisely that the odd girth is
	at least $g$ and all $g$-cycles are alternating.
	
	For example, at $g=5$ the constants are $B=6$ and $K=29$.
	A pentagon with signs $(+,-,+,-,+)$ costs $30$ when cut at its
	only turn and $29$ when cut elsewhere. A pentagon with three turns
	costs at most $28$ wherever it is cut. The strict comparison with
	$K$ keeps both readings of the first pentagon admissible.
	
	For an orientation $D$ define $J_g(D)$ by joining the endpoints of
	every odd walk of cost less than $K$, retaining loops. Reversing a
	walk preserves its cost. A proper coloring ensures that every such
	walk ends at a color different from its starting color. This allows
	us to record distances from colors in place of distances from vertices.
	
	The table at a vertex records how cheaply a walk can reach it.
	Its three indices specify the starting color, the parity of the
	length ($0$ for even) and the sign of the last edge. When we construct the table from distances, an entry $K$
	means that no such walk costs less than $K$. Only local inequalities will
	be imposed on a table. Exact distances are used to construct one
	valid family of tables, but a homomorphism may use others.
	
	\begin{definition}\label{def:target}
		For $p\ge1$ each vertex $X$ of $U_{g,p}$ consists of a color
		$c_X\in[p]$ and a table
		\[
		d_X(a,i,\sigma)\in\{0,\ldots,K\},
		\qquad a\in[p],\quad i\in\{0,1\},\quad\sigma\in\{+,-\}.
		\]
		Require $d_X(c_X,1,+)=d_X(c_X,1,-)=K$. To test a direction
		$X\to Y$, consider both traversals
		$(P,Q,\tau)=(X,Y,+),(Y,X,-)$. For each require
		\begin{align}
			d_Q(c_P,1,\tau)&\le B,\label{eq:startwalk}\\
			d_Q(a,1-i,\tau)&\le d_P(a,i,\sigma)+B-\mathbf1_{\{\sigma=\tau\}}
			\quad\text{for every }a,i,\sigma.\label{eq:stepwalk}
		\end{align}
		Here the indicator is one exactly for a turn. Join two tables
		by an undirected edge if at least one direction passes both traversal
		tests. A loop cannot pass~\eqref{eq:startwalk}, since $K>B$.
	\end{definition}
	
	The target has at most $p(K+1)^{4p}$ vertices. Its adjacency test
	uses only comparisons between two tables. The general theory of
	restricted dualities gives finite targets for many forbidden pattern
	problems on sparse inputs~\cite{Mad}. Here we have an explicit family
	for arbitrary graphs with a precise interpretation of its parameter.
	
	\begin{theorem}[The target parameter]\label{thm:tables}
		For any simple graph $G$, odd $g\ge3$ and integer $p\ge1$,
		\[
		G\longrightarrow U_{g,p}
		\quad\Longleftrightarrow\quad
		\text{some orientation $D$ of $G$ has a $p$-colorable $J_g(D)$.}
		\]
		In particular, when $G$ has odd girth $g$, a good orientation exists
		if and only if $G\to U_{g,p}$ for some $p\le |V(G)|$.
	\end{theorem}
	\begin{proof}
		Given $D$ and a coloring of $J_g(D)$, use each vertex's color as its
		label $c_X$. Record there the minimum cost of a nonempty walk
		starting at a vertex of color $a$, having length of parity $i$ and
		arriving with sign $\sigma$. Truncate each minimum at $K$ and put
		$K$ for an empty set of walks. The coloring guarantees the two
		required entries of value $K$. An edge by itself gives
		\eqref{eq:startwalk}. Extending a walk by that edge gives
		\eqref{eq:stepwalk}. If the previous minimum is truncated, the right
		side is already at least $K$. These labels define a homomorphism.
		
		Conversely orient each edge in any direction passing the target test
		on its images. By induction on length, the entry indexed by the
		starting color, current parity and last sign is at most the actual
		cost of each nonempty walk. Use~\eqref{eq:startwalk} for the first
		edge and~\eqref{eq:stepwalk} thereafter. Explicitly, if a prefix
		ends at $P$ with cost $c$, parity $i$ and sign $\sigma$, then a
		step to $Q$ of sign $\tau$ gives
		\[
		d_Q(a,1-i,\tau)\le d_P(a,i,\sigma)+B-\mathbf1_{\{\sigma=\tau\}}
		\le c+B-\mathbf1_{\{\sigma=\tau\}}.
		\]
		The last expression is exactly the new cost. Thus every recorded entry is a lower bound on the cost of every
		walk with its specified indices, even for tables that do not arise
		from exact distances. An odd walk costing less
		than $K$ cannot end at its starting color. Thus the vertex colors
		properly color $J_g(D)$. Finally in a good orientation of a graph
		of odd girth $g$, $J_g(D)$ has no loop, so distinct colors suffice.
	\end{proof}
	
	For a supplied orientation the condition can be tested in polynomial
	time even for variable $g$. For each start vertex compute shortest
	paths with states recording the current vertex, parity and last
	sign. Start with a separate source having edges of cost $B$ to
	the states reached by a single step from the chosen vertex. The
	other transitions toggle the parity and cost $B$ or $B-1$ according
	to the two signs. With $4|V(G)|$ ordinary states, $O(|E(G)|)$
	transitions and positive costs, Dijkstra's algorithm suffices.
	Check the two odd return distances against $K$. There is no need to list
	all shortest odd cycles.
	
	For fixed maximum degree $\Delta\ge2$, one target suffices at each
	fixed $g$. Every edge of $J_g(D)$ joins vertices at distance at most
	$g$, so in the loopless case greedy coloring permits
	$p=1+\sum_{j=1}^{g}\Delta(\Delta-1)^{j-1}$.
	No one finite loopless target suffices for unrestricted degrees.
	By Erd\H os~\cite{Erd}, graphs of girth greater than $g$ have
	unbounded chromatic number. Take a connected example and join it
	by a bridge to a $g$-cycle. The result has a good orientation and
	can still have arbitrarily large chromatic number.
	
	\subsection{Hardness at fixed odd girth}\label{sec:ring}
	
	For a triangle the desired condition means that the orientation is
	transitive. Orienting every edge from the earlier to the later endpoint
	in a total order handles all triangles at once. The next result covers
	every other odd girth.
	
	\begin{theorem}\label{thm:ring}
		For each fixed odd $g\ge5$, on connected graphs of girth and odd
		girth both $g$, with maximum degree bounded by a constant depending
		only on $g$, the following hold.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item Deciding whether a good orientation exists is NP-complete.
			Equivalently it is NP-hard to distinguish $a(G)=2$ from
			$a(G)=\lambda_{(g-1)/2}$.
			\item Counting good orientations is $\#\mathrm P$-complete under
			polynomial-time reductions using a single counting query, even
			when one such orientation is supplied.
			\item For a constant $c_g>0$, approximating that positive count
			within a factor $2^{c_g n}$ on $n$ vertices is NP-hard, with
			the same supplied orientation.
		\end{enumerate}
	\end{theorem}
	
	There are two parts to the construction. A ring slightly longer than
	$g$ forces a choice among its consecutive pairs of edges. We then
	space out the constraints so no unintended cycle can enter the test.
	All constants in the reduction may depend on $g$.
	
	\paragraph{One constraint.}
	Put $L=g+2$. On $2L$ signed Boolean inputs grouped into pairs use
	the relation
	\begin{equation}\label{eq:somepair}
		\mathcal R((x_i,y_i)_{i=0}^{L-1})
		\quad\Longleftrightarrow\quad
		x_i\ne y_i\ \text{ for at least one }i.
	\end{equation}
	Each variable is represented by one edge with an ordered pair of
	endpoints, called its port. Its orientation encodes a sign. Reversing
	the ordering when using a port negates the literal.
	
	Make a private ring $v_0,\ldots,v_{L-1}$ in cyclic order. For each
	$i$, add two internally disjoint paths from $v_{i-1}$ to $v_{i+1}$,
	each of length $g-2$, with indices taken modulo $L$. All path
	interiors are disjoint. The middle edge of each path is a port,
	one for each input of the pair. Because $g\ge5$, neither endpoint
	of a port is on the ring. All ports in one constraint use distinct
	variables. Before any gluing, the only cycles of length at most $g$
	are the $2L$ cycles consisting of one added path and its two ring
	edges. Two added paths cost at least $2(g-2)>g$ edges and the ring
	alone is too long.
	
	\begin{figure}[htbp]
		\centering
		\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick]
			\coordinate (l) at (-3.25,0);
			\coordinate (m) at (0,0);
			\coordinate (r) at (3.25,0);
			\draw[->,shorten >=3pt] (l)--(m);
			\draw[->,shorten >=3pt] (m)--(r);
			\foreach \yy/\var in {1.12/x_i,-1.12/y_i}{
				\draw[->,shorten >=3pt] (l)--(-1.1,\yy);
				\draw[->,shorten >=3pt] (1.1,\yy)--(r);
				\draw[teal!72!black,very thick,->,shorten >=3pt] (1.1,\yy)--(-1.1,\yy);
				\fill[teal!72!black] (-1.1,\yy) circle(2.3pt);
				\fill[teal!72!black] (1.1,\yy) circle(2.3pt);
				\node at (0,1.25*\yy) {$\var$};
			}
			\foreach \vtx in {l,m,r}{\fill (\vtx) circle(2.3pt);}
			\node[left] at (l) {$v_{i-1}$};
			\node[above] at (m) {$v_i$};
			\node[right] at (r) {$v_{i+1}$};
		\end{tikzpicture}
		\caption{One position of the ring for $g=5$. Both ring edges point
			forward, so both pentagons must have their unique turn at $v_i$.
			Both highlighted edges point left. We read $x_i$ from right to
			left and $y_i$ from left to right, obtaining $(+1,-1)$.}
		\label{fig:ring}
	\end{figure}
	
	If the two consecutive ring edges form a directed path, the turn at
	$v_i$ uses up the unique turn of both $g$-cycles. All remaining
	directions on them are forced. Read the two ports in the orders
	for which a forward directed path requires $(x_i,y_i)=(+1,-1)$.
	A backward directed path requires $(-1,+1)$ by reversal. If the
	two ring edges have opposite traversal signs, either value of each
	port is possible independently. Indeed one can place the unique turn
	at either end of the added path. Alternating around the rest of the
	cycle gives opposite signs on its middle edge in the two choices.
	
	An odd ring must have at least one turn. Conversely we can choose
	any single turn, direct its two edges either way along the ring,
	and alternate the remaining signs. Thus the entire piece admits
	an extension of the port directions exactly under~\eqref{eq:somepair}.
	
	\paragraph{Separating the constraints.}
	Consider an instance with distinct variables in each constraint and
	a bipartite variable--constraint incidence graph of girth greater
	than $2g$. Identify all ports of each variable with its one ordered
	edge, using the prescribed sign of each occurrence. All remaining
	vertices of different pieces are private.
	
	Every cycle of length at most $g$ is contained in one piece. Retain
	the pieces whose private edges it uses and the variables whose port
	endpoints it visits. There are at most $g$ of each, so the relevant
	incidence graph is a forest. Splitting all other port identifications
	leaves the cycle unchanged. In each tree, build the union by adding
	pieces along single port edges. Inductively, each side of such a
	gluing has girth at least $g$. A simple cycle using private edges on
	both sides has to join the two endpoints by an off-edge path on each
	side. Each path has length at least $g-1$, so their union is too
	long. This proves the claim and gives girth exactly $g$ as soon as
	the graph has a piece.
	
	\begin{lemma}[Equality at large distance]\label{lem:eqwire}
		There is a fixed connected instance of~\eqref{eq:somepair} using
		only unnegated inputs, of incidence girth greater than $2g$, with
		two distinct designated variables at incidence distance greater
		than $2g$. It has a solution for each common value of the two
		variables and no solution with unequal values.
	\end{lemma}
	\begin{proof}
		We first produce an unsatisfiable instance of large girth. Choose
		$\lceil An\rceil$ independent ordered tuples, each consisting of
		$2L$ distinct variables sampled uniformly without replacement from
		$n$ variables. For any assignment, the chance that a tuple lies
		entirely in the larger color class is at least $q=3^{-2L}$ for all
		sufficiently large $n$. Each such tuple violates the relation.
		The probability that some assignment violates fewer than
		$qAn/2$ constraints is at most $2^n\exp(-qAn/8)$ by the binomial
		lower tail. Choose the constant $A$ large enough for this to tend
		to zero.
		
		The expected number of incidence cycles of length at most $2g$ is
		bounded independently of $n$. For length $2j$, $2\le j\le g$, there
		are at most $n^j\lceil An\rceil^j$ choices of their alternating
		vertices. Each chosen constraint must contain a prescribed pair,
		with probability $2L(2L-1)/(n(n-1))$, independently across the
		$j$ constraints. Thus with positive probability we can delete one
		constraint per short cycle while keeping the instance unsatisfiable. Indeed, by Markov's
		inequality the probability of at least $qAn/2$ short cycles is
		$O(1/n)$. Outside this event and the lower-tail event above, fewer
		constraints are removed than any assignment violates.
		
		Take an inclusion-minimal unsatisfiable subinstance and delete a
		single constraint. Every solution of the remaining instance must
		violate the deleted constraint. Otherwise this solution would
		also satisfy the original subinstance. Negating~\eqref{eq:somepair}
		forces equality in \emph{every} pair of that constraint. Its first two variables, in the same
		pair, must be equal. There is a solution, and complementation gives
		both common signs. The variables must lie in the same component,
		since otherwise we could complement just one component. Retain
		that component. A shortest path between the two variables, together
		with the deleted constraint, would have formed a cycle longer than
		$2g$. To obtain distance greater than $2g$ itself, concatenate two
		copies at a single designated variable. If the old distance is $d$, then $d+2>2g$, and the new
		distance is $2d>2g$. The shared vertex is a cut vertex, so no new
		cycle is created. The common terminal sign extends separately in
		each copy.
	\end{proof}
	
	\paragraph{Assembling the reduction.}
	We now have two uses for distance. Copies of a variable must
	agree on their signs, yet they must be far enough apart that a
	new short cycle cannot pass through two constraints. The equality
	construction gives both properties at once.
	
	\begin{proof}[Proof of Theorem~\ref{thm:ring}]
		Use the connected not-all-equal formulas of Section~\ref{sec:five}.
		Encode each clause on three literals $x,y,z$ by one relation with
		first pair $(x,y)$ and remaining pairs $(x,z)$. It holds exactly when
		the three signs are not all equal. For example the first three pairs use six different
		ports even when $x=y$. Use a fresh occurrence variable for each
		position. Its stored sign is that of the original variable. Apply
		a literal's negation only by reversing the order of the port in
		its clause. For each original variable
		join all its occurrence variables in a chain, inserting a private
		copy of Lemma~\ref{lem:eqwire} between consecutive occurrences, with
		both designated variables interpreted without negation.
		
		A cycle traversing a copy from terminal to terminal has length
		greater than $2g$. Cycles within a copy also have this property,
		and the remaining original constraints are disjoint stars in the
		incidence graph. Thus the spacing requirement holds. The equality
		pieces are fixed for each $g$ and can be found by finite search.
		Each occurrence belongs to one original constraint and at most two
		equality pieces. This bounds all variable degrees by a constant.
		In the final graph a port endpoint has one incident port edge and
		one further edge per occurrence, and each ring vertex has degree six.
		The construction preserves connectivity and has linear size in the
		formula for fixed $g$. The equivalence above proves the decision
		claim. A satisfying assignment also constructs an orientation in
		polynomial time by extending each piece separately.
		
		For counting, we explain why the numbers of possible extensions
		do not weight different satisfying assignments differently. View the
		three cyclic rotations of each clause as a group and use new
		occurrence variables throughout. A single ring piece with its port
		values fixed has an extension count invariant under reversing all
		signs. Let $E_g(x,y,z)$ count the extensions of the ring with
		pairs $(x,y),(x,z),\ldots,(x,z)$. In a satisfying triple exactly
		one sign differs from the other two. The rotations move this
		exceptional sign through each position once. Reversal then gives
		the same product for every satisfying triple,
		\[
		P_g=E_g(-1,1,1)E_g(1,-1,1)E_g(1,1,-1)>0 .
		\] In an equality
		piece with both terminal values fixed equal, the extension count
		including all internal variables and ring orientations is a fixed
		positive integer $Q_g$, again by reversal. Both constants can be
		computed once for fixed $g$ by enumeration. With $u$ clause groups
		and $w$ equality pieces, the exact number of good orientations is
		\[
		P_g^u Q_g^w Z(\Phi).
		\]
		Here we count an orientation of a shared edge only once, since
		each occurrence sign is fixed by the original assignment. Conversely
		all original signs are recovered from the ports.
		
		Apply the selector circuit of Section~\ref{sec:five} with no extra
		bits to recover the exact count from one query, and with $s$ extra
		bits for a circuit of size $s$ for the approximation claim. In the
		latter case the two ranges differ by a factor at least $1+2^s$ and
		the graph has at most $C_g s$ vertices for a constant $C_g$. Any
		$0<c_g<1/(2C_g)$ suffices, and the known input gives the promised
		orientation. The verification algorithm following
		Theorem~\ref{thm:tables} proves membership in NP and $\#\mathrm P$,
		respectively.
	\end{proof}
	
	\section{Scalar, Block, and Asymptotic Rank}\label{sec:rank}
	
	The last two sections varied the directions while keeping the
	underlying graph fixed. Fix the directions now and consider the
	two outcomes of the search in Theorem~\ref{thm:threshold}. We
	will first ask how efficiently the upper certificate can be
	represented over a prescribed field. Section~\ref{sec:lift} will
	then measure the extra cost forced by a cycle.
	Over the reals, two coordinates per vertex certify capacity at most
	two. Over a fixed finite field, even a graph of capacity two can
	require arbitrarily large scalar rank. We first show how blocks and
	OR powers remove this dependence on the field. We then determine the
	scalar cost exactly on a family of line digraphs.
	
	\subsection{The threshold over an arbitrary field}
	
	For a field $\mathbb F$ let $r_{\mathbb F,b}(D)$ be the least rank of a block matrix over $\mathbb F$ with block rows and columns indexed by $V(D)$, diagonal blocks $I_b$, and zero blocks at the arcs of $D$. Other blocks are arbitrary. We write $r_{\mathbb F}=r_{\mathbb F,1}$, allowing the subscript $b$ to be omitted for scalar matrices. Nonzero diagonal entries in the scalar problem can be normalized to one by row scaling. Our convention specifies zeros on arcs, so that an index-coding convention prescribing zeros on nonarcs would use the loopless directed complement. The block construction is the directed analogue of the fractional Haemers bound, as studied for graphs by Bukh and Cox~\cite{BC}.
	
	Define
	\[
	r^{\mathrm{frac}}_{\mathbb F}(D)
	=\inf\bigl(r_{\mathbb F,b}(D)/b\mid b\ge1\bigr),\qquad
	\widetilde r_{\mathbb F}(D)
	=\lim_{j\to\infty}r_{\mathbb F}(D^{\vee j})^{1/j}.
	\]
	The latter limit exists by submultiplicativity. The Kronecker product of two fitting matrices has zero in every position witnessed by an arc in either factor.
	
	The two normalizations have different inputs. In the block problem
	we keep $D$ fixed and send $b$ symbols per vertex. In the scalar
	problem on $D^{\vee j}$ each length-$j$ word is a separate vertex
	carrying one symbol. The distinction matters when passing to an
	extension field.
	
	\begin{theorem}\label{thm:fieldfree}
		Over every field $\mathbb F$ and for every loopless digraph $D$ with an arc,
		\[
		\operatorname{Sp}(D)=2
		\quad\Longleftrightarrow\quad
		\widetilde r_{\mathbb F}(D)=2
		\quad\Longleftrightarrow\quad
		r^{\mathrm{frac}}_{\mathbb F}(D)=2.
		\]
		When these conditions hold and $\mathbb F$ has order $q$, let $p=\chi(Q_D)$ and let $b$ be any positive integer with $q^b+1\ge p$. Then
		\[
		r_{\mathbb F,b}(D)=2b,\qquad
		2^j\le r_{\mathbb F}(D^{\vee j})\le b\,2^j\quad(j\ge1).
		\]
		An infinite field permits $b=1$.
	\end{theorem}
	\begin{proof}
		Take a fitting block matrix of rank $R$. Its $j$th tensor power, regrouped into blocks of order $b^j$, restricts on a symmetric clique of $D^{\vee j}$ to an identity matrix. Hence
		$\omega_s(D^{\vee j})b^j\le R^j$. Taking $j$th roots, letting $j$ tend to infinity, and then taking
		the infimum over $b$ gives $\operatorname{Sp}(D)\le r^{\mathrm{frac}}_{\mathbb F}(D)$. Applying the scalar restriction directly to any matrix fitting $D^{\vee j}$ gives $\operatorname{Sp}(D)\le\widetilde r_{\mathbb F}(D)$. A single arc is an ordered list of size two, so both bounds are at least two.
		
		Suppose $\operatorname{Sp}(D)=2$. Then $Q_D$ is loopless. In the finite case take the degree-$b$ extension $\mathbb K=\mathbb F_{q^b}$, and in the infinite case take $\mathbb K=\mathbb F$. Proposition~\ref{prop:field} gives a fitting scalar matrix $M$ over $\mathbb K$ of rank two, with diagonal normalized to one. Represent each entry by its $b\times b$ matrix of multiplication on $\mathbb K$ as an $\mathbb F$-vector space. A factorization of inner dimension two becomes a factorization of inner dimension $2b$. Zero and one become the zero and identity matrices, giving the block assertion. Indeed the two endpoints of an arc
		force a block triangular minor of order $2b$ with identity diagonal,
		so the construction attains the lower bound.
		
		For powers we use the same extension only once. First form $M^{\otimes j}$ over $\mathbb K$, where its rank is $2^j$. Then replace its entries by multiplication matrices. In symbols, if
		$\rho:\mathbb K\to\mathbb F^{b\times b}$ denotes multiplication
		in a fixed basis, the block at $(x,y)$ is
		\[
		\rho\left(\prod_{i=1}^j M_{x_i,y_i}\right)
		=\prod_{i=1}^j \rho(M_{x_i,y_i}).
		\]
		The product on the right is ordinary matrix multiplication and
		has order $b$ for all $j$. Applying $\rho$ entrywise to both
		factors of a rank-$2^j$ factorization over $\mathbb K$ therefore
		bounds the rank over $\mathbb F$ by $b\,2^j$. Restricting scalars
		before taking the power would give blocks of order $b^j$ and lose
		this bound.
		
		Select the first row and first column in every block row and block column
		of the matrix obtained by applying $\rho$ to $M^{\otimes j}$. The resulting scalar matrix fits $D^{\vee j}$. For the lower bound the two endpoints of an arc give a triangular scalar submatrix on the $2^j$ binary words in lexicographic order, with ones on the diagonal and zeros above it. This proves the finite estimates and both equalities in the limit.
	\end{proof}
	
	\begin{corollary}\label{cor:powers}
		For $D$ of capacity two write $m_j=r_{\mathbb F}(D^{\vee j})$. Then $m_j/2^j$ is nondecreasing and converges to a finite limit in $[m_1/2,b]$ for the $b$ of Theorem~\ref{thm:fieldfree}.
	\end{corollary}
	\begin{proof}
		Restrict the last coordinate of a matrix fitting $D^{\vee(j+1)}$ to the two endpoints of an arc, in that order. The upper right block vanishes and each diagonal block fits $D^{\vee j}$. Choosing a full-rank minor within each diagonal block gives a nonsingular block triangular minor of order at least $2m_j$. Thus $m_{j+1}\ge2m_j$. The upper bound follows from Theorem~\ref{thm:fieldfree}.
	\end{proof}
	
	\paragraph{The least block size.}
	There is also an exact geometric interpretation of the least possible block size. For any field let $\mathcal K_b(\mathbb F)$ have as vertices the $b$-dimensional subspaces of $\mathbb F^{2b}$, adjacent if they have zero intersection.
	
	Over finite fields the next criterion is equation~(37) of
	Ganz~\cite{Ganz}, including the clique bound used for $\vec S_p$.
	To translate, take the interference set of $u$ to be its out-neighbors.
	Two right copies in $B_D$ share a left neighbor precisely when their
	messages occur in one interference set. Thus the components on the
	right are the alignment components. Each nonsink $u$ contributes an
	edge of $Q_D$ from its own component to the common component of its
	interferers. A loop is an internal conflict. In the absence of loops,
	suppressing parallel edges and deleting the leaf $u_L$ for each sink
	gives the graph $Q$ of~\cite{Ganz}. These leaves do not affect the
	criterion since every $b$-space has a complement.
	
	\begin{proposition}\label{pr:blockgeom}
		For a digraph with an arc, $r_{\mathbb F,b}(D)=2b$ if and only if $Q_D$ maps homomorphically to $\mathcal K_b(\mathbb F)$.
		For the shift digraph $\vec S_p$ over $\mathbb F_q$, the least such $b$ is exactly the least positive integer satisfying $q^b+1\ge p$.
	\end{proposition}
	\begin{proof}
		Factor a fitting matrix of rank $2b$ into maps $F_u:\mathbb F^{2b}\to\mathbb F^b$ and $Z_v:\mathbb F^b\to\mathbb F^{2b}$ with $F_v Z_v=I_b$. The left label $\ker F_u$ and right label $\operatorname{im}Z_v$ both have dimension $b$. They coincide on arcs and are complementary at the two copies of a vertex. This gives the homomorphism. Conversely, use the given labels as kernels and images. Once $Z_v$ is chosen as an isomorphism onto its image, define $F_v$ to be its inverse on that image and zero on the specified complementary kernel. This gives the required factorization. An arc gives a triangular two-by-two block submatrix of rank $2b$.
		
		For $\vec S_p$ the graph $Q_D$ is complete on $p$ vertices. Pairwise complementary spaces have disjoint nonzero vectors, so $p(q^b-1)\le q^{2b}-1$. Theorem~\ref{thm:fieldfree} supplies the converse. Equivalently, the lines in $\mathbb F_{q^b}^2$ give $q^b+1$ such spaces after restriction of scalars.
	\end{proof}
	
	\subsection{Scalar rank on directed line graphs}
	
	Let $G$ be a simple graph with at least one edge. Take both orders of each edge as the vertices of $L(G)$ and put an arc $(u,v)\to(v,w)$ for every available pair, including $u=w$. Thus $L(K_p)=\vec S_p$. With a distinct color for each vertex of $G$, projecting $(u,v)$ to its first entry gives a proper coloring with a single out-neighbor color at each vertex of $L(G)$. Consequently $\operatorname{Sp}(L(G))=2$. Chawin and Haviv~\cite{CH} use subspaces to bound the minrank of the complement of the \emph{underlying undirected graph} of a line digraph. Here the zero conditions retain their direction. This allows just one family of subspaces in the following calculation.
	
	For comparison, Poljak and R\"odl~\cite{PR} showed that the
	underlying graph of $L(G)$ is $r$-colorable precisely when
	$\chi(G)\le\binom{r}{\lfloor r/2\rfloor}$. In the directed matrix
	problem a subspace takes the place of a subset, and the ordinary
	binomial coefficient becomes a Gaussian one.
	
	For $0\le k\le r$ write
	\[
	\genfrac{[}{]}{0pt}{}{r}{k}_q=\prod_{i=0}^{k-1}\frac{q^r-q^i}{q^k-q^i},
	\qquad B_q(r)=\genfrac{[}{]}{0pt}{}{r}{\lfloor r/2\rfloor}_q .
	\]
	The product counts $k$-dimensional subspaces of $\mathbb F_q^r$ by counting ordered bases.
	
	\begin{theorem}\label{thm:line}
		For every finite field $\mathbb F_q$ and integer $r\ge1$,
		\[
		r_{\mathbb F_q}(L(G))\le r
		\quad\Longleftrightarrow\quad \chi(G)\le B_q(r).
		\]
		In particular, among digraphs of capacity two with $\chi(Q_D)\le p$, $p\ge3$, the maximum scalar rank is attained by $\vec S_p$ and is the least $r$ with $B_q(r)\ge p$.
	\end{theorem}
	\begin{proof}
		Write a fitting matrix as $M_{a,b}=f_a(z_b)$ with $z_b\in\mathbb F_q^r$ and $f_a$ linear. Assign to each vertex $u$ of $G$ the space
		\[
		U_u=\operatorname{span}\bigl\{z_{(u,w)}\mid uw\in E(G)\bigr\}.
		\]
		For each edge $uv$ the functional $f_{(u,v)}$ kills $U_v$ but takes value one on $z_{(u,v)}\in U_u$. Hence $U_u$ is not contained in $U_v$. Reversing the edge shows that these subspaces are incomparable. Conversely, if adjacent vertices have incomparable subspaces, choose $z_{(u,v)}\in U_u\setminus U_v$ for each ordered edge and take a functional vanishing on $U_v$ and equal to one on that vector. All arc and diagonal constraints hold.
		
		The largest antichain in the subspace lattice of $\mathbb F_q^r$ has size $B_q(r)$. Indeed a uniformly random complete flag visits each fixed $k$-space with probability $1/\genfrac{[}{]}{0pt}{}{r}{k}_q$ by symmetry, and visits at most one member of an antichain. In detail, a
		complete flag contains one subspace of each dimension, nested by
		inclusion. If $\mathcal A_k$ is the part of an antichain
		$\mathcal A$ at dimension $k$, its expected intersection size
		with the flag gives
		\[
		\sum_{k=0}^r\frac{|\mathcal A_k|}{\genfrac{[}{]}{0pt}{}{r}{k}_q}\le1.
		\]
		The ratio of consecutive level sizes is $(q^{r-k}-1)/(q^{k+1}-1)$, so a middle level has the largest denominator $B_q(r)$.
		The left side is at least $|\mathcal A|/B_q(r)$, and the middle
		level itself is an antichain of size $B_q(r)$. By Dilworth's chain partition theorem~\cite{Dil}, partition the lattice into $B_q(r)$ chains. The chain indices of the $U_u$ give a proper coloring. Conversely, replace the colors of any coloring with at most $B_q(r)$ colors by distinct middle-dimensional subspaces. This proves the equivalence.
		
		Finally a proper coloring of $Q_D$ with $p$ colors sends $v$ to the pair of colors of $v_R,v_L$, in that order. This is a homomorphism to $\vec S_p$, and pulling back rows and columns of a fitting matrix cannot increase its rank. The example $G=K_p$ attains this upper bound.
	\end{proof}
	
	Dau, Skachek and Chee~\cite[Theorems~5.1 and~5.2]{DSC} proved
	NP-completeness for fair coloring and for binary minrank two on
	general digraphs, using the complementary convention for arcs.
	The formula above treats all fixed finite fields and rank thresholds
	on a restricted class.
	
	\begin{corollary}
		For each fixed finite field $\mathbb F_q$ and integer $r\ge2$, deciding $r_{\mathbb F_q}(D)\le r$ is NP-complete even on directed line graphs $L(G)$ of Sperner capacity two.
	\end{corollary}
	\begin{proof}
		A rank factorization is a polynomial certificate. The integer $k=B_q(r)$ is fixed and at least three. To reduce $3$-colorability to $k$-colorability, add a clique of size $k-3$ joined to every old vertex. Take the directed line graph of the result and apply Theorem~\ref{thm:line}. The input to the reduction may be taken to have an edge by~\cite{Dai}.
	\end{proof}
	Thus even on this family, the linear-time test for the asymptotic threshold and the scalar decision problem over a fixed finite field have different complexity classifications.
	
	For example $B_2(3)=7$ and $B_2(4)=35$, so $\vec S_8$ has scalar rank four over $\mathbb F_2$. Its least block size at normalized rank two is three. By Corollary~\ref{cor:powers} its scalar rank at every power $j$ is between $2^{j+1}$ and $3\cdot 2^j$, even though the $j$th roots tend to two. By taking $p$ large the factor above $2^j$ can be made arbitrarily large simultaneously for every $j$.
	
	\section{The Mycielski Construction}\label{sec:lift}
	
	The certificate in Section~\ref{sec:rank} applies as long as
	$g_{\mathrm{alt}}(D)$ is infinite. A single Mycielski lift of any
	digraph with an arc makes it finite. We will track the shortest
	obstruction and the cost of a code through this operation.
	For broadcasts we can exploit more than an arc. A transitive
	tournament on $r$ vertices in the base forces a broadcast cost
	strictly above $r$ in the lift. If the base itself has broadcast
	cost $r$, the bound is exact. The proof also gives the optimal
	integer cost at every message length when the base has an optimal
	scalar code.
	
	For a digraph $D$ let $M_m(D)$ have vertices $(v,i)$ with $v\in V(D)$
	and $0\le i<m$, and one more vertex $a$, the apex. Put a copy of $D$ at
	level zero. For each arc $v\to w$ put arcs $(v,i)\to(w,j)$ whenever
	$|i-j|=1$. Finally put $a\to(v,m-1)$ for every $v$. These are all the arcs.
	This is the directed generalized Mycielski construction of
	Csonka and Simonyi~\cite[Definition~12]{CS}. We write $T_r$ for the
	tournament on $[r]$ with $j\to k$ whenever $j<k$. In particular
	$M_m(T_2)=A_m$.
	
	\paragraph{Tracking the shortest cycle.}
	For every digraph $D$ with an arc we have
	\begin{equation}\label{eq:shortlift}
		g_{\mathrm{alt}}(M_m(D))=\min(g_{\mathrm{alt}}(D),2m+1).
	\end{equation}
	The base survives at level zero and any arc gives a copy of $A_m$.
	Conversely, forgetting the levels maps the lift minus its apex
	homomorphically to $D$. Lemma~\ref{lem:path} therefore accounts for
	every alternating odd cycle avoiding the apex. Deleting the apex
	from any odd cycle through it leaves a path of odd length between
	two vertices at level $m-1$. Since each step between consecutive
	levels changes parity, the path uses at least one edge within a
	level. Such an edge exists only at level zero. Reaching it and
	returning takes at least $2(m-1)+1$ edges, and the two apex edges
	complete the bound.
	
	We will also need the simultaneous orientation condition from
	Section~\ref{sec:good}. Suppose $D$ is a good orientation of a
	graph of odd girth $g=2k+1$ and $m>k$. Every odd cycle of length
	at most $g$ in the lift avoids the apex by the preceding argument.
	Its projection is an odd closed walk of length at most $g$ in the
	base. Such a walk must be a simple $g$-cycle, since splitting at a
	repeated vertex would give a shorter odd closed walk and hence a
	shorter odd cycle. The projection preserves all directions. Thus
	the lift still has odd girth $g$ and every shortest odd cycle is
	alternating. The strict inequality $m>k$ keeps even the
	shortest cycles through the apex out of consideration.
	
	\subsection{Broadcast rates from transitive tournaments}
	
	In the index coding convention used here, receiver $v$ wants message
	$X_v$ and knows every other message except those of its out-neighbors
	in $D$. Fix a finite alphabet $\mathcal A$ of size at least two.
	Let $c_{\mathcal A,b}(D)$ be the least number of symbols of
	$\mathcal A$ in a fixed-length zero-error broadcast when each
	message consists of $b$ symbols. The encoder can be nonlinear. Write
	$\beta(D)=\inf(c_{\mathcal A,b}(D)/b\mid b\ge1)$. This infimum is
	independent of the alphabet. Indeed, to simulate $k$ independent
	uses of a code of message length $b$ and output length $n$ over
	an alphabet of size $q$, inject each message of
	$\lfloor kb\log_p q\rfloor$ symbols of a new alphabet of size $p$
	into the $kb$ old symbols. Encode the combined output in
	$\lceil kn\log_p q\rceil$ new symbols. Let $k$ tend to infinity and
	exchange the alphabets.
	
	For a linear code over $\mathbb F$, write the fitting matrix as
	$(F_v U_w)_{v,w\in V(D)}$, with $U_w:\mathbb F^b\to\mathbb F^n$
	and $F_v:\mathbb F^n\to\mathbb F^b$. Broadcast
	$Y=\sum_{w\in V(D)}U_wX_w$. Since $F_vU_v=I_b$ and $F_vU_w=0$
	on arcs, receiver $v$ computes
	\[
	X_v=F_vY-
	\sum_{w\in V(D)\setminus(\{v\}\cup N^+(v))} F_vU_w X_w,
	\qquad N^+(v)=\{w\in V(D)\mid v\to w\}.
	\]
	Conversely, in any linear decoding equation the coefficient of
	$X_v$ in $F_vY$ must be the identity and each unknown interfering
	coefficient must vanish. This gives the fitting factorization.
	Even if only the encoder is assumed linear, the demand map vanishes
	on the kernel of the combined map giving the broadcast and the
	known messages, by zero-error decoding. It therefore factors
	linearly through that map.
	We will use the same construction for linear codes over any field
	and for arbitrary codes over finite alphabets.
	
	Blasiak, Kleinberg, and Lubetzky~\cite[Theorem~3.9]{BKL} proved
	that, in the presence of an arc, rate two is equivalent to a proper
	coloring with a common color on each nonempty set of out-neighbors.
	Thus Theorem~\ref{thm:threshold} identifies $\beta(D)=2$ with
	$\operatorname{Sp}(D)=2$. For all base values we use the following functions, with the term at $j=0$ equal to one even when $t=1$.
	\[
	\Sigma_m(t)=\sum_{j=0}^{m-1}(t-1)^j,\qquad
	f_m(t)=t+\frac{1}{\Sigma_m(t)}\qquad(t\ge1).
	\]
	For the undirected Mycielski construction, Csonka~\cite[Theorems~1--2, Corollary~3]{Cso} proved the upper bound $f_m$ for the complementary
	fractional Haemers bound, with equality when the base value is
	witnessed by a clique. Our lower bound uses just the forward arcs
	of such a clique and only the outgoing arcs of the apex. It applies
	to arbitrary zero-error broadcasts as well.
	
	\begin{theorem}[Cost of a directed Mycielski lift]\label{thm:lift}
		Let $m\ge1$ and let $D$ contain a copy of $T_r$, $r\ge2$, as a
		subgraph. For either $\gamma=\beta$ or
		$\gamma=r^{\mathrm{frac}}_{\mathbb F}$ over any field $\mathbb F$,
		\[
		f_m(r)\ \le\ \gamma(M_m(D))\ \le\ f_m(\gamma(D)).
		\]
		In particular $\gamma(D)=r$ implies $\gamma(M_m(D))=f_m(r)$.
		
		Let $L_b$ denote either $c_{\mathcal A,b}$ or $r_{\mathbb F,b}$.
		If $L_1(D)=r$, then for every $b\ge1$,
		\[
		L_b(M_m(D))=rb+\left\lceil\frac{b}{\Sigma_m(r)}\right\rceil.
		\]
	\end{theorem}
	
	For example, $M_2(T_3)$ has optimal broadcast length
	$3b+\lceil b/3\rceil$ over every finite alphabet. In fact one
	can give each receiver of $T_3$ its message directly, and the
	three forward arcs force all three messages to be transmitted.
	The same proof works for $T_r$. At the threshold of this paper,
	Theorems~\ref{thm:alternating} and~\ref{thm:fieldfree} give
	\[
	\operatorname{Sp}(D)=2\ \Longrightarrow\
	2<\operatorname{Sp}(M_m(D))\le
	r^{\mathrm{frac}}_{\mathbb F}(M_m(D))
	=\beta(M_m(D))=2+1/m .
	\]
	Here the strict inequality uses a copy of $A_m$ supplied by any
	arc of $D$. The finite-length rank formula for such a base applies whenever $Q_D$
	is colorable by points of the projective line over $\mathbb F$,
	by Proposition~\ref{prop:field}.
	
	\paragraph{A lower bound from successive levels.}
	The half-rate path argument of~\cite[proof of Theorem~3.9]{BKL}
	and~\cite[proof of Theorem~8.1]{Ganz} gives the obstruction for
	$r=2$. In that case write $A_m$ as $y_i\to x_{i-1},x_i$ for
	$1\le i\le m$, together with $x_0\to x_m$. In our path
	labeling this means $x_0=1$, $y_1=a$, $x_i=2(m-i+1)$ for
	$1\le i\le m$, and $y_i=2(m-i)+3$ for $2\le i\le m$.
	The path of pairs
	$x_{i-1},x_i$ is replaced, for general $r$, by a sequence of
	nested sets at each level.
	
	\begin{lemma}\label{lem:chainbound}
		For either choice of $L_b$ in Theorem~\ref{thm:lift},
		\[
		L_b(M_m(T_r))\ \ge\ rb+\left\lceil b/\Sigma_m(r)\right\rceil.
		\]
	\end{lemma}
	\begin{proof}
		\emph{A common measure of cost.}
		Write $R=L_b(M_m(T_r))/b$. In both settings we have an increasing
		submodular function $h$ on the vertex set $V$ of the lift, with
		$h(\varnothing)=0$, $h(V)\le R$, and
		\begin{equation}\label{eq:chain}
			h(X\mid S)=1\quad\text{if $X$ is a vertex and $S\subseteq N^+(X)$.}
		\end{equation}
		Here $h(A\mid B)=h(A\cup B)-h(B)$, and a vertex in a set
		argument stands for its singleton. In particular $h(X)=1$.
		Submodularity means that conditioning on more vertices cannot
		increase the marginal cost.
		We first explain why both coding models have this property.
		In the rank setting use a fitting factorization of inner dimension
		$bR$. Let $h(S)$ be the dimension of the sum of the block column
		images in $S$, divided by $b$. The row map at $X$ kills all images
		in $S$ and is injective on the $b$-dimensional image at $X$.
		
		For a broadcast $Y$ take independent uniform messages $Z_v$ and
		measure entropy in alphabet symbols. Put
		\[
		h(S)=H(Y\mid Z_{V\setminus S})/b,\qquad Z_B=(Z_v)_{v\in B}.
		\]
		Submodularity follows by writing the conditional entropy as joint
		entropy on the complement minus the modular entropy of the
		conditioned messages. The encoder is deterministic, and the length
		bounds the entropy of $Y$. For~\eqref{eq:chain}, the gain is
		$I(Y;Z_X\mid Z_{V\setminus(S\cup\{X\})})/b$. The conditioning
		includes all side information of $X$. Independence and decoding
		give the desired equality.
		
		\emph{Comparing two consecutive levels.}
		We will use the following consequence of submodularity. For sets
		$S,T$ and a vertex $X$,
		\begin{equation}\label{eq:costloss}
			h(X\mid T)\ge h(X\mid S\cup T)
			=h(\{X\}\cup T\mid S)-h(T\mid S)
			\ge h(X\mid S)-h(T\mid S).
		\end{equation}
		
		When $S\subseteq N^+(X)$, equation~\eqref{eq:chain} gives
		$h(X\mid S)=1$. Replacing the conditioning set $S$ by $T$
		therefore loses at most $h(T\mid S)$. This is how we use constraints across levels
		to control vertices on the same level.
		
		Write $X^\ell_j=(j,\ell)$ and let $U^\ell_i$ be the tail
		$\{X^\ell_j\mid i<j\le r\}$ for $0\le i\le r$. The superscript is the level, and the subscript $i$ counts how
		many vertices are omitted from the beginning of the tournament.
		For instance, $U^\ell_0$ is the whole level and $U^\ell_r$ is
		empty. Set $U^{-1}_i=U^0_i$, since level zero itself carries all
		forward tournament arcs. Adding the vertices of level zero in decreasing order
		gives $h(U^0_0)=r$ by~\eqref{eq:chain}. Write $\delta=R-r\ge0$.
		The quantity to control at each step is the largest extra cost of
		a proper tail when the preceding level's tail is given,
		\[
		e_\ell=\max\bigl(h(U^\ell_i\mid U^{\ell-1}_i)\bigm|
		1\le i<r\bigr),\qquad e_0=0.
		\]
		We claim that
		\begin{equation}\label{eq:tailbound}
			h(U^\ell_i)\ge r-i-(r-i-1)e_\ell\qquad(0\le i<r).
		\end{equation}
		Indeed, add the vertices of the tail from $r$ down to $i+1$.
		The first contributes one. For every $i<j<r$ use
		\eqref{eq:costloss} with $S=U^{\ell-1}_j$ and $T=U^\ell_j$.
		All of $S$ consists of out-neighbors of $X^\ell_j$, so
		\[
		h(X^\ell_j\mid U^\ell_j)\ge
		h(X^\ell_j\mid U^{\ell-1}_j)-h(U^\ell_j\mid U^{\ell-1}_j)
		\ge 1-e_\ell .
		\]
		There are $r-i-1$ such terms. Adding the first term proves
		\eqref{eq:tailbound}.
		
		\emph{Passing the bound to the next level.}
		Now suppose $0\le\ell<m-1$. For $1\le i<r$ put
		$Z=U^{\ell-1}_i\cup U^{\ell+1}_i$. Starting from $Z$, add
		$X^\ell_i,X^\ell_{i-1},\ldots,X^\ell_1$ in this order.
		The first gain is one. For $j<i$ let
		$T_j=\{X^\ell_{j+1},\ldots,X^\ell_i\}$ be the vertices already
		added and put $S_j=Z\cup U^{\ell-1}_j$. The vertices of $S_j$
		are out-neighbors of $X^\ell_j$. Since $T_j\subseteq U^\ell_j$
		and $S_j\supseteq U^{\ell-1}_j$,
		\[
		h(Z\cup T_j\mid S_j)=h(T_j\mid S_j)
		\le h(U^\ell_j\mid U^{\ell-1}_j)\le e_\ell.
		\]
		Now~\eqref{eq:costloss} with $S=S_j$, $T=Z\cup T_j$ gives
		a gain of at least $1-e_\ell$. The total cost is at most $R$,
		so $h(Z)+1+(i-1)(1-e_\ell)\le R$.
		
		To relate this estimate to $e_{\ell+1}$, adjoin the middle tail
		$U^\ell_i$ to $Z$. Its marginal cost is at most $e_\ell$ because
		$Z$ already contains $U^{\ell-1}_i$. Thus
		\begin{align*}
			h(U^{\ell+1}_i\mid U^\ell_i)
			&\le h(Z\cup U^\ell_i)-h(U^\ell_i)\\
			&\le h(Z)+e_\ell-h(U^\ell_i)\\
			&\le R-i+(i-1)e_\ell+e_\ell
			-\bigl(r-i-(r-i-1)e_\ell\bigr)\\
			&=\delta+(r-1)e_\ell .
		\end{align*}
		The third line uses~\eqref{eq:tailbound}. The cancellation of $i$
		lets us take the maximum over all proper nonempty tails.
		Consequently $e_{\ell+1}\le\delta+(r-1)e_\ell$. Finally the apex
		decodes over the entire top level. By~\eqref{eq:tailbound},
		\[
		R-1\ge h(U^{m-1}_0)\ge r-(r-1)e_{m-1}.
		\]
		Starting from $e_0=0$, induction gives
		$e_\ell\le\delta\sum_{j=0}^{\ell-1}(r-1)^j$, with an empty sum
		for $\ell=0$. Substitution gives
		\[
		1\le\delta+(r-1)e_{m-1}\le\delta\Sigma_m(r).
		\]
		Since $b\delta=L_b(M_m(T_r))-rb$ is an integer, rounding the
		lower bound $b/\Sigma_m(r)$ up proves the lemma.
	\end{proof}
	
	\paragraph{Lifting a broadcast code.}
	We explain how the same output coordinates can serve a whole code
	on some levels and uncoded symbols on other levels. Consider a
	base code taking $b_0$ symbols per message to $n_0$ symbols, and
	write $t=n_0/b_0\ge2$. For a nonlinear code give the alphabet any
	cyclic group structure. For a linear code use the additive group
	of the field.
	
	Choose nonnegative integer weights $w_1,\ldots,w_m$, all multiples
	of $b_0$, and an integer $d\ge0$ such that
	\[
	w_1\le d,\qquad w_{j+1}\le(t-1)w_j\quad(1\le j<m),\qquad
	B=\sum_{j=1}^m w_j>0.
	\]
	We will serve messages of $B$ symbols each using $tB+d$ output coordinates.
	Partition these coordinates into $E$ of size $d$ and $\mathcal B_j$ of size
	$t w_j$ for $1\le j\le m$. Choose sets of coordinates $C_i$ by
	\[
	C_0=\varnothing,\qquad C_1\subseteq E,\qquad
	C_{i+1}\subseteq C_{i-1}\cup \mathcal B_i\quad(1\le i<m),\qquad
	|C_i|=\sum_{j=1}^i w_j\quad(0\le i\le m).
	\]
	The choice is possible because $w_i+w_{i+1}\le t w_i$ and $C_{i-1}$
	uses only $E$ and $\mathcal B_j$ with $j<i-1$. Each coordinate of $\mathcal B_j$ can thus
	belong only to $C_i$ with $i>j$ and $i-j$ odd. The coordinates of
	$E$ can belong only to sets $C_i$ with $i$ odd.
	
	For example, take $m=2$, $t=3$, $b_0=d=1$ and
	$(w_1,w_2)=(1,2)$. Then $B=3$, and we can take $C_1=E$ and
	$C_2=\mathcal B_1$. The ten transmitted symbols are used as follows.
	\[
	\begin{array}{@{}lccc@{}}
		&E\ (1)&\mathcal B_1\ (3)&\mathcal B_2\ (6)\\
		\midrule
		\text{level }0&\text{---}&\text{base code}&\text{aggregate}\\
		\text{level }1&\text{individual}&\text{---}&\text{aggregate}\\
		\text{apex}&\text{---}&\text{individual}&\text{---}
	\end{array}
	\]
	The numbers in parentheses are output lengths. The two entries in
	$\mathcal B_2$ refer to one encoding of the sums of corresponding strings.
	In $\mathcal B_1$, the apex can compute the entire level-zero codeword,
	and every level-zero receiver knows the apex message. Thus these
	three positions can carry both contributions by addition.
	
	At vertex $(v,i)$ split the message into one symbol per coordinate
	of $C_i$ and a string of $w_j$ symbols for each $j>i$. At the apex
	use only $C_m$, treating the apex as level $m$. This accounts for
	exactly $B$ symbols at every vertex. Encode in two steps.
	\begin{enumerate}
		\item For each $1\le j\le m$ and each $v$, sum the strings of
		length $w_j$ at $(v,i)$ over all $0\le i<j$. Apply $w_j/b_0$ parallel copies of the base encoder to
		these aggregate messages, writing the $t w_j$ output symbols
		in $\mathcal B_j$.
		\item In each output coordinate add every individual symbol assigned
		to it by a set $C_i$. For a coordinate of $E$ use just the sum of
		the assigned symbols.
	\end{enumerate}
	
	For a coordinate in $\mathcal B_j$, the levels contributing individual
	symbols are pairwise nonconsecutive, strictly above level $j$,
	and separated from all levels below $j$ by the unused level $j$.
	Consequently every receiver of an individual symbol knows every
	other contribution to that coordinate, including all inputs to the
	base encoder. The same reasoning applies to $E$ since only odd
	levels use it and there are no arcs within any positive level.
	
	A receiver $(v,i)$ with $i<j$ knows the individual symbols added
	to $\mathcal B_j$ and subtracts them. For every $w\ne v$ with $v\not\to w$
	in $D$ it knows the entire aggregate at $w$. Thus the base decoder
	recovers the aggregate at $v$. All other copies of $v$ are known
	because $D$ is loopless. Subtracting their contributions recovers
	the receiver's own string. This also proves that when the base
	encoding and decoding are linear, all the new maps are linear.
	
	\begin{proof}[Proof of Theorem~\ref{thm:lift}]
		Restricting to $M_m(T_r)$ gives the lower bounds of
		Lemma~\ref{lem:chainbound}. For a broadcast, fix the other messages
		and allow the receivers to ignore any additional side information.
		
		For the asymptotic upper bound choose $w_j=d(t-1)^{j-1}$ with $d$
		a sufficiently divisible positive integer. For instance $d=b_0^m$
		gives $w_j=b_0^{m-j+1}(n_0-b_0)^{j-1}$, a multiple of $b_0$. The construction has $B=d\Sigma_m(t)$ and normalized
		cost $f_m(t)$. Take a sequence of base codes with $t$ tending to
		$\gamma(D)$ and use continuity.
		
		Finally suppose an optimal scalar code is available, so $b_0=1$
		and $t=r$. For the desired message length $b$ take
		$d=\lceil b/\Sigma_m(r)\rceil$ and choose
		\[
		w_j=\min\Bigl(d(r-1)^{j-1},\
		b-\sum_{k=1}^{j-1}w_k\Bigr)
		\qquad(1\le j\le m).
		\]
		The weights follow the geometric progression until they exhaust
		the total $b$, and then vanish. Thus $B=b$ and the required
		inequalities on consecutive weights hold. The integer cost
		$rb+d$ matches the lower bound.
	\end{proof}
	
	\subsection{The exact transformation of fractional fitting rank}
	\label{sec:csonka}
	
	A transitive tournament gives a sharp lower bound in
	Theorem~\ref{thm:lift} when its order equals the base value.
	The next argument also applies when the base value exceeds every
	such order or is nonintegral. For the undirected
	construction Csonka~\cite[conjecture following Corollary~4]{Cso}
	predicted that the same formula holds for every graph. We prove
	this conjecture. Even the one-way constraints at the apex of the
	directed construction suffice.
	
	\begin{theorem}[The fractional rank of a lift]\label{thm:csonka}
		Let $D$ be a nonempty loopless digraph, let $m\ge1$, and let
		$\mathbb F$ be any field. Put $h=r^{\mathrm{frac}}_{\mathbb F}(D)$.
		Then
		\[
		r^{\mathrm{frac}}_{\mathbb F}(M_m(D))
		=h+\frac{1}{\sum_{j=0}^{m-1}(h-1)^j}.
		\]
		The identity also holds if we add all reverse arcs at the apex.
		In particular, for every nonempty simple graph $G$, the
		complementary fractional Haemers bound of its undirected generalized
		Mycielski graph is given by the same formula with
		$h=\overline{\mathcal H}_f(G;\mathbb F)$.
	\end{theorem}
	
	For example, the undirected pentagon has complementary fractional
	Haemers bound $5/2$. Indeed, its bidirected version contains $A_2$
	and is the bidirected lift of a single undirected edge with both
	directions at the apex. The theorem gives $29/10$ for its ordinary
	Mycielski graph. More generally the formula can be iterated, since
	it places no restriction on the value obtained at the preceding
	step.
	
	\paragraph{Recovering a base representation.}
	The construction of Theorem~\ref{thm:lift} starts from a code on
	the base. For the reverse inequality, start from a code on the lift
	and use a second, auxiliary code on the base. The goal is to turn
	the lift code back into a base code at a strictly smaller normalized
	cost. The saving comes from the top level, whose images avoid the
	space reserved for the apex.
	
	The difficulty is to combine all levels without losing the zero
	conditions of the base. We use one auxiliary coordinate space for
	each level. Level zero uses just its own space. Each later level
	uses its space and the preceding one. Thus distant levels cannot
	interact, neighboring levels already have all required zeros in
	the lift, and the auxiliary code supplies the missing zeros within
	each positive level.
	
	\begin{proof}[Proof of Theorem~\ref{thm:csonka}]
		If $D$ has no arcs, then $h=1$ and both lifts consist of a star
		with possible isolated vertices, with all arcs of the star directed
		out of the apex or in both directions. The two-coloring and a single
		arc give the matching bounds of two, as required. In the remaining
		case $h\ge2$. The upper bound follows from Theorem~\ref{thm:lift}.
		Its encoding also works with the reverse apex arcs. At the top level
		the only aggregate comes from $\mathcal B_m$, which the apex never uses.
		The individual coordinates at the top level and the apex are
		disjoint because $C_{m-1}\cap C_m=\varnothing$. Thus no top-level
		receiver needs the apex message. It remains to prove the lower bound
		for the lift with one-way apex arcs.
		
		Fix a fitting factorization for $M_m(D)$ of block size $b$ through
		a space $X$ of dimension $n$. Write the column and row maps at
		$(v,i)$ as
		\[
		U_{v,i}:\mathbb F^b\longrightarrow X,\qquad
		F_{v,i}:X\longrightarrow\mathbb F^b .
		\]
		Thus $F_{v,i}U_{v,i}=I_b$. For each arc $v\to w$ of $D$ we have
		$F_{v,i}U_{w,j}=0$ if $|i-j|=1$ or $i=j=0$. The row map at the
		apex is surjective and annihilates the entire space
		\[
		W=\sum_{v\in V(D)}\operatorname{im}U_{v,m-1},
		\qquad \dim W\le n-b.
		\]
		Independently, take any fitting factorization for $D$ with block
		size $a$ through a space of dimension $t$. Write $x=t/a$. We will
		show that
		\begin{equation}\label{eq:recoverlift}
			h\le \frac{n}{b}-\frac{1}{\Sigma_m(x)}.
		\end{equation}
		
		\emph{Choosing the auxiliary dimensions.}
		We will assign $\kappa_i$ columns of the auxiliary representation
		to level $i$ and a space $Q_i$ of dimension $\kappa_i$. For
		$i\ge1$ the auxiliary representation must fit in
		$Q_{i-1}\oplus Q_i$. Using $\kappa_i/a$ copies consumes
		$t\kappa_i/a$ dimensions. To use all available dimensions we need
		\[
		\kappa_{i-1}+\kappa_i=(t/a)\kappa_i,
		\qquad\text{or equivalently}\qquad
		\kappa_{i-1}=(x-1)\kappa_i .
		\]
		This explains the geometric progression. Starting at the top with
		$\kappa_{m-1}=a^{m-1}$ clears every denominator. Set
		\[
		\kappa_i=(t-a)^{m-1-i}a^i\quad(0\le i<m),\qquad
		L=\sum_{i=0}^{m-1}\kappa_i,\qquad
		Y=\bigoplus_{i=0}^{m-1}Q_i,\qquad \dim Q_i=\kappa_i .
		\]
		For $1\le i<m$, the number $\kappa_i/a$ is an integer and
		\[
		\dim(Q_{i-1}\oplus Q_i)=\kappa_{i-1}+\kappa_i
		=t\kappa_i/a .
		\]
		On $Q_{i-1}\oplus Q_i$ take $\kappa_i/a$ copies of the
		auxiliary factorization in direct sum. Apply a common invertible
		change of coordinates $T_i$ to its column maps and the inverse
		change on the right of its row maps. Extend the column maps into
		$Y$ by inclusion and the row maps to $Y$ by zero on the other
		summands. This gives
		\[
		A_{v,i}:\mathbb F^{\kappa_i}\longrightarrow Y,\qquad
		B_{v,i}:Y\longrightarrow\mathbb F^{\kappa_i},
		\qquad B_{v,i}A_{v,i}=I_{\kappa_i}.
		\]
		For $i=0$ take $A_{v,0}$ to be the inclusion of $Q_0$ and $B_{v,0}$
		the projection onto $Q_0$, using a fixed basis. The changes $T_i$
		will be chosen below.
		
		For example, take $m=4$, $t=5$ and $a=2$. Each dot shows a summand
		on which the indicated maps may be supported.
		\[
		\begin{array}{c@{\quad}cccc@{\qquad}r}
			& Q_0 & Q_1 & Q_2 & Q_3 & \text{copies of the base code}\\
			\dim Q_i &27&18&12&8&\\
			\midrule
			A_{v,0},B_{v,0} & \bullet &&&& 0\\
			A_{v,1},B_{v,1} & \bullet &\bullet &&& 9\\
			A_{v,2},B_{v,2} &&\bullet &\bullet && 6\\
			A_{v,3},B_{v,3} &&&\bullet &\bullet & 4
		\end{array}
		\]
		Only the last level uses $Q_3$. We can therefore apply the apex
		constraint on $8$ of the $65$ auxiliary dimensions, saving $8/65$
		in normalized cost.
		
		\emph{Combining the levels.}
		The new message space at each base vertex is
		$Z=\bigoplus_{j=0}^{m-1}(\mathbb F^b\otimes\mathbb F^{\kappa_j})$,
		of dimension $bL$. For $z=(z_0,\ldots,z_{m-1})\in Z$ and
		$y\in X\otimes Y$ define the column and row maps by
		\[
		\widehat U_w z=\sum_{j=0}^{m-1}(U_{w,j}\otimes A_{w,j})z_j,
		\qquad
		(\widehat F_v y)_i=(F_{v,i}\otimes B_{v,i})y .
		\]
		In particular, there is one column map per base vertex. Its
		different input summands share the same ambient space. The matrix
		$H_{v,w}=\widehat F_v\widehat U_w$ has size $bL$ by $bL$, with
		$(i,j)$ block of size $b\kappa_i$ by $b\kappa_j$,
		\[
		H_{v,w}
		=\bigl((F_{v,i}U_{w,j})\otimes(B_{v,i}A_{w,j})\bigr)_{0\le i,j<m}.
		\]
		If $v\to w$, every entry block vanishes. When $|i-j|>1$ the two
		auxiliary supports are disjoint. When $|i-j|=1$ or $i=j=0$ the
		lift factorization gives zero. Finally, when $i=j\ge1$ the auxiliary
		factorization gives zero. These facts hold for every choice of the
		changes of coordinates.
		
		\emph{Making every diagonal block invertible.}
		For $v=w$ the blocks with $i=j$ are identities, but the two
		neighboring block diagonals can be nonzero. Hence the diagonal
		entries alone do not imply invertibility.
		Fix one vertex $v$ temporarily. For each $i\ge1$ we can choose $T_i$
		to send the column image at $v$ onto $Q_i$, since both spaces have
		dimension $\kappa_i$ inside $Q_{i-1}\oplus Q_i$. Now
		$B_{v,i}A_{v,j}=0$ whenever $j>i$. Thus $H_{v,v}$ is block lower
		triangular with identity diagonal. In particular its determinant is
		one for this choice.
		
		The preceding choice proves nonvanishing for one vertex.
		Using a different $T_i$ at each vertex could destroy the auxiliary
		zeros on arcs, since the two changes would no longer cancel in
		$B_{v,i}A_{w,i}$. To obtain common choices, regard
		the entries of all $T_i$ as indeterminates. Each $\det H_{v,v}$ is
		a nonzero rational function by the preceding specialization. Its
		denominators involve only powers of the $\det T_i$. Write each determinant as $p_v/q_v$ after clearing these
		denominators. The polynomial
		\[
		\left(\prod_{i=1}^{m-1}\det T_i\right)
		\left(\prod_{v\in V(D)}p_v\right)
		\]
		is nonzero because a polynomial ring over a field has no zero
		divisors. It suffices to make this single polynomial nonzero. Over
		an infinite field we can choose entries at which this product is
		nonzero. Over a finite field we may do this in its algebraic closure,
		where the finitely many chosen entries lie in a common finite
		extension. Restriction of scalars multiplies both block size and
		the dimension of the factorization by the extension degree, so it
		preserves their ratio. We can therefore do the remaining dimension
		count over the extension field and restrict scalars at the end.
		
		\emph{The saving.}
		Replace $\widehat F_v$ by $H_{v,v}^{-1}\widehat F_v$. The new
		diagonal block is $I_{bL}$, and all arc blocks stay zero. We can
		restrict the ambient space to any subspace containing the images
		of all $\widehat U_w$, restricting the row maps to that subspace. All column
		images lie in
		\[
		\left(X\otimes\bigoplus_{i=0}^{m-2} Q_i\right)
		\ \oplus\ (W\otimes Q_{m-1}).
		\]
		Indeed only the last level uses $Q_{m-1}$. The displayed space
		has dimension at most
		\[
		n(L-\kappa_{m-1})+(n-b)\kappa_{m-1}=nL-b\kappa_{m-1}.
		\]
		The first term charges the full space $X$ on every earlier summand.
		The second saves $b$ dimensions per copy of the last summand since
		the apex row map annihilates $W$. As
		$\kappa_i/\kappa_{m-1}=(x-1)^{m-1-i}$, we have
		$L/\kappa_{m-1}=\Sigma_m(x)$. Dividing by $bL$ gives
		\[
		h\le \frac{n}{b}-\frac{\kappa_{m-1}}{L}
		=\frac{n}{b}-\frac{1}{\Sigma_m(t/a)},
		\]
		as claimed in~\eqref{eq:recoverlift}. For $m=1$ the first
		direct sum is empty, $L=\kappa_0=1$, and the saving is one. For the fixed lift code take
		a sequence of auxiliary codes with $t/a\to h$, then take the
		infimum over lift codes. This proves the lower bound. Replacing
		each edge of a simple graph by both arcs and adding the reverse
		arcs at the apex gives precisely the undirected construction.
	\end{proof}
	
	\subsection{Projective rank and iterated lifts}\label{sec:projective}
	
	The two constructions also apply when the row maps must be adjoints
	of the column maps. For a simple graph $G$, its projective rank
	$\xi_f(G)$ is the infimum of $t/a$ over assignments of
	$a$-dimensional subspaces of $\mathbb C^t$ to vertices such that
	adjacent vertices receive orthogonal subspaces~\cite{HPRS}.
	Here $M_m(G)$ denotes the undirected construction.
	
	\begin{corollary}\label{cor:projective}
		For every nonempty simple graph $G$ and every $m\ge1$,
		\[
		\xi_f(M_m(G))=\xi_f(G)+
		\frac{1}{\sum_{j=0}^{m-1}(\xi_f(G)-1)^j}.
		\]
	\end{corollary}
	\begin{proof}
		For an edgeless graph the result follows from a two-coloring and
		one edge in the lift. Otherwise start with an assignment of
		$a$-spaces in $\mathbb C^t$ and use the coordinate sets of
		Theorem~\ref{thm:lift} with $b_0=a$, base ratio $t/a$, and weights
		$w_j=d(t/a-1)^{j-1}$ for sufficiently divisible $d$. At $(v,i)$
		use the coordinate space on $C_i$ together with $w_j/a$ copies of
		the space at $v$ in $\mathcal B_j$ for every $j>i$. At the apex use the
		space on $C_m$. The separation of levels in the construction
		ensures that adjacent vertices can share a coordinate block only
		where both use original subspaces, which are orthogonal. This
		proves the upper bound by taking the infimum along a sequence of
		base ratios tending to $\xi_f(G)$.
		
		For the lower bound take a representation of the lift by $b$-spaces
		in $\mathbb C^n$. Use its isometric column maps and the same auxiliary
		spaces $Q_i$ as in Theorem~\ref{thm:csonka}. In each
		$Q_{i-1}\oplus Q_i$ for $i\ge1$, choose one unitary change of
		coordinates so that every auxiliary image projects isomorphically
		onto $Q_i$. To do this, choose a common complement to the finitely
		many $\kappa_i$-dimensional auxiliary images. Such a complement is
		the kernel of a generic linear map to $Q_i$, since invertibility
		on each image is a nonzero determinant condition. A unitary map
		sending that complement to $Q_{i-1}$ has the required property.
		
		The combined columns at each vertex are linearly independent.
		In any dependence, project to $X\otimes Q_j$ for the largest
		participating index $j$. Only level $j$ contributes there, and
		its projection is injective. Images of adjacent vertices are
		orthogonal by the same three cases used to prove $H_{v,w}=0$.
		Their ambient space still has dimension at most
		$nL-b\kappa_{m-1}$ because the top level is orthogonal to the
		apex. We obtain~\eqref{eq:recoverlift} with $h=\xi_f(G)$, and the
		same two limits give the assertion. In this case the
		unitary choice preserves inner products, so the images themselves
		are a projective representation. No independent row normalization
		is needed.
	\end{proof}
	
	\paragraph{Field separations under iteration.}
	Two graphs can have different fractional ranks over the same field,
	and one graph can have different fractional ranks over two fields.
	The exact formula shows that the direction of either strict inequality
	is preserved under any common sequence of lifts.
	
	\begin{corollary}\label{cor:iterated}
		For $2\le x<y$ we have $f_m(x)<f_m(y)$ for every $m\ge1$.
		In particular, if a digraph has strictly smaller fractional fitting
		rank over one field than over another, every finite sequence of
		Mycielski lifts preserves the strict separation. For a fixed level
		count $m$, after $j$ successive lifts of a fixed nonempty graph the
		fractional rank satisfies
		\[
		h_j\sim(mj)^{1/m}\qquad(j\to\infty).
		\]
		The same asymptotic holds for complex projective rank under undirected
		lifts.
	\end{corollary}
	\begin{proof}
		The derivative of $f_m$ is $1-\Sigma'_m/\Sigma_m^2$. In powers of $t-1$
		the coefficients of $\Sigma'_m(t)$ agree with those of $\Sigma_m(t)^2$
		through degree $m-2$. Every remaining coefficient of $\Sigma_m^2$ up
		to degree $2m-2$ is positive. Thus $f_m$ is strictly increasing
		on $[2,\infty)$. A strict field separation requires an arc, so
		the two values start in this interval and stay in it.
		
		For iteration the recurrence $h_{j+1}=f_m(h_j)$ gives an increasing
		sequence, unbounded since there is no finite fixed point. As
		$\Sigma_m(t)\sim t^{m-1}$ for fixed $m$ and $t\to\infty$, we have
		$h_{j+1}/h_j\to1$. Factoring the difference of powers now gives
		\[
		h_{j+1}^m-h_j^m=
		\frac{h_j^{m-1}}{\Sigma_m(h_j)}
		\sum_{i=0}^{m-1}\left(\frac{h_{j+1}}{h_j}\right)^i
		\longrightarrow m .
		\]
		The average of the first $j$ differences is $(h_j^m-h_0^m)/j$,
		so $h_j^m/j\to m$.
	\end{proof}
	
	\subsection{Sharp bounds and the range of ranks at fixed odd girth}
	
	For scalar rank under OR powers, we give both directions separately.
	Compressing blocks gives the lower bound. For the matching upper bound
	we use the rotations of an independent set of the cycle.
	
	\begin{lemma}\label{lem:fprod}
		For two digraphs $D,H$ and any field,
		\[
		r^{\mathrm{frac}}_{\mathbb F}(D\vee H)
		=r^{\mathrm{frac}}_{\mathbb F}(D)\,r^{\mathrm{frac}}_{\mathbb F}(H).
		\]
		Consequently $r^{\mathrm{frac}}_{\mathbb F}(D)\le\widetilde r_{\mathbb F}(D)$.
	\end{lemma}
	\begin{proof}
		The upper bound uses the tensor product of two fitting block matrices. For the reverse direction use the block compression argument of Bukh and Cox~\cite{BC}. In a fitting matrix of block size $b$ for $D\vee H$, group the vertices by their $D$ coordinate. Each large diagonal block fits $H$ at block size $b$, so has rank at least $t=r_{\mathbb F,b}(H)$. For every such block independently choose left and right linear maps reducing it to $I_t$. To construct these maps, select an invertible minor of size $t$ and multiply it by its inverse on one side. Apply the maps block diagonally to the full matrix. An arc of $D$ gave an entirely zero large block and that block stays zero. The resulting matrix fits $D$ at block size $t$, and its rank is at most the initial rank. The initial rank is therefore at least
		\[
		t\,r^{\mathrm{frac}}_{\mathbb F}(D)
		\ \ge\ b\,r^{\mathrm{frac}}_{\mathbb F}(H)\,r^{\mathrm{frac}}_{\mathbb F}(D).
		\]
		Take the infimum after dividing by $b$. Applying multiplicativity to powers and using the scalar choice of block size one gives the consequence.
	\end{proof}
	
	For clarity, the broadcast value for the single-arc base already
	follows from Jafar~\cite[Corollary~4.14]{Jafar}. In the path notation preceding
	Lemma~\ref{lem:chainbound} the alignment graph is the path
	$x_0,\ldots,x_m$ together with isolated vertices $y_i$. Its minimum
	internal conflict distance is $m$. For $m\ge2$ the largest acyclic
	set in the side-information digraph has size two. An adjacent pair
	works, and every triple contains a nonadjacent pair of the cycle,
	giving both directions of side information. For $m=1$ the size is
	three. Thus the reciprocal of the symmetric capacity in that
	corollary is $2+1/m$. For general bases the apex can create an
	alignment clique of size at least four, outside the hypotheses of
	that corollary. The next statement also evaluates every block length
	and the scalar limit on OR powers.
	
	\begin{corollary}\label{thm:excycle}
		For all $m,b\ge1$, finite alphabets $\mathcal A$ of size at least two and fields $\mathbb F$,
		\[
		c_{\mathcal A,b}(A_m)=r_{\mathbb F,b}(A_m)=2b+\left\lceil b/m\right\rceil,\qquad
		\beta(A_m)=r^{\mathrm{frac}}_{\mathbb F}(A_m)
		=\widetilde r_{\mathbb F}(A_m)=2+\frac1m .
		\]
		For $m\ge2$ all three normalized values strictly exceed $\operatorname{Sp}(A_m)$.
	\end{corollary}
	\begin{proof}
		Apply Theorem~\ref{thm:lift} to the single arc $T_2$, which has a two-symbol scalar broadcast over every alphabet. Two lines suffice
		to color $Q_{T_2}$, so there is no field-size restriction, even for
		a prescribed block length. Lemma~\ref{lem:fprod} gives the lower bound
		for $\widetilde r_{\mathbb F}$.
		
		For the upper bound, rotate a fixed independent $m$-set around the
		underlying cycle by a uniform random offset. Each vertex belongs to
		the resulting set with probability $m/(2m+1)$. The Cartesian product
		of $j$ independently chosen such sets is independent in $A_m^{\vee j}$
		and covers each fixed word with probability $(m/(2m+1))^j$. With
		\[
		\left\lceil (j\ln(2m+1)+1)\left(2+1/m\right)^j\right\rceil
		\]
		independent trials the expected number of uncovered words is at most
		$e^{-1}$. Indeed, writing $N$ for the displayed number of trials and
		$p=(m/(2m+1))^j$ for the probability of coverage in one trial,
		the expectation is $(2m+1)^j(1-p)^N\le(2m+1)^j e^{-Np}$.
		Since the count is integer-valued, some outcome covers every word. Choose a covering and assign each word to one set containing
		it. The matrix testing equality of assigned indices fits the power
		and has rank at most the number of sets. Taking $j$th roots proves the
		upper bound. This step uses the underlying cycle and makes no
		assumption about the scalar growth rate for general $M_m(D)$.
		
		Finally, for $m\ge2$, Theorem~\ref{thm:min} gives
		\[
		\operatorname{Sp}(A_m)\le 1+\sec(\pi/(2m+1))<2+1/m.
		\]
		The strict inequality follows from $\cos x\ge1-x^2/2$ and
		$\pi^2(m+1)<2(2m+1)^2$.
	\end{proof}
	
	\paragraph{The range at fixed odd girth.}
	We can now compare the information supplied by one shortest
	obstruction with the information supplied by \emph{all} shortest
	odd cycles. Write $\mathcal D_k$ for the good orientations of
	graphs of odd girth $2k+1$. For $D\in\mathcal D_k$ write $G$ for
	its underlying graph.
	
	\begin{corollary}\label{cor:range}
		Let $k\ge1$. If $g_{\mathrm{alt}}(D)=2k+1$, then
		\[
		\operatorname{Sp}(D)\ge\lambda_k,\qquad
		\min\bigl(\beta(D),r^{\mathrm{frac}}_{\mathbb F}(D),
		\widetilde r_{\mathbb F}(D)\bigr)\ge 2+1/k
		\]
		for every field $\mathbb F$. The cycle $A_k$ attains all four lower bounds simultaneously.
		
		For every $x\ge 2+1/k$ and $\varepsilon>0$ there is a connected
		graph $G$ with an orientation $D\in\mathcal D_k$ for which
		the four quantities below have a common value in $[x,x+\varepsilon)$
		simultaneously for all fields.
		\[
		r^{\mathrm{frac}}_{\mathbb F}(D),\qquad
		\widetilde r_{\mathbb F}(D),\qquad
		\xi_f(G),\qquad \chi_f(G).
		\]
	\end{corollary}
	\begin{proof}
		Restrict to a shortest alternating odd cycle. For broadcast codes
		fix the outside messages and reveal any additional side information
		available on the cycle. For fitting matrices take the corresponding
		principal blocks, also in each OR power. Symmetric cliques in the
		powers of the cycle remain symmetric cliques in the larger graph.
		The bounds now follow from $\lambda_k=\operatorname{Sp}(A_k)$
		and Corollary~\ref{thm:excycle}.
		
		Recall that $\chi_f(G)$ is the infimum of $t/a$ over positive
		integers $a,t$ for which every vertex can receive $a$ colors from
		a palette of $t$, with disjoint color sets at adjacent vertices.
		
		To see how the four quantities in the second assertion can stay
		equal, first note the comparisons
		\[
		\begin{aligned}
			r^{\mathrm{frac}}_{\mathbb F}(D)&\le
			\widetilde r_{\mathbb F}(D)\le\chi_f(G),\\
			r^{\mathrm{frac}}_{\mathbb C}(D)&\le\xi_f(G)\le\chi_f(G).
		\end{aligned}
		\]
		The first inequality is Lemma~\ref{lem:fprod}. For the second,
		assign $a$ colors out of $t$ to each vertex, with disjoint sets
		on edges. A uniformly random color gives an independent set
		covering each vertex with probability $a/t$. The random covering
		argument in Corollary~\ref{thm:excycle} now uses
		$\lceil(j\ln |V(G)|+1)(t/a)^j\rceil$ sets for the $j$th power.
		Take $j$th roots, pass to the limit and take the infimum over
		colorings. For the second line, orthonormal bases of the assigned
		subspaces give a block Gram matrix fitting $D$, and sets of colors
		give coordinate subspaces.
		
		At $D=A_k$ the rotated independent sets used above give a coloring
		of ratio $(2k+1)/k$, so equality holds throughout, over every field.
		Suppose equality holds at some stage with common value $u$.
		Theorem~\ref{thm:csonka} takes the left endpoints to $f_m(u)$.
		The underlying graph of the directed lift is $M_m(G)$.
		Tardif's formula~\cite{Tar} takes $\chi_f(G)$ to $f_m(u)$.
		For completeness, the upper bound needed here follows directly
		from our construction. If we start
		the upper construction of Corollary~\ref{cor:projective} with
		coordinate subspaces from a coloring assigning $a$ of $t$ colors per vertex, every space
		it constructs is again a coordinate subspace. Reading off its
		coordinates gives a coloring of ratio $f_m(t/a)$. Taking $t/a$
		to $u$ gives $\chi_f(M_m(G))\le f_m(u)$ by continuity. The two
		comparisons force equality throughout again.
		
		Choose an integer $m>k$ with $1/m<\varepsilon$ and iterate this
		same lift from $A_k$. All the orientations remain in $\mathcal D_k$
		by the argument following~\eqref{eq:shortlift}. Connectivity is
		preserved because each vertex above level zero has a neighbor one
		level below and the base has no isolated vertices. The common values
		are unbounded by Corollary~\ref{cor:iterated}. Since $u\ge2$,
		\[
		0<f_m(u)-u=\frac{1}{\sum_{j=0}^{m-1}(u-1)^j}\le\frac1m.
		\]
		Stop at the first value at least $x$, including the initial value
		if it suffices. This proves the assertion.
	\end{proof}
	
	The approximation assertion concerns the four displayed parameters.
	For Sperner capacity and nonlinear broadcast rate the first assertion
	gives sharp lower endpoints. In particular, among $N$-vertex
	digraphs of capacity greater than two, $N\ge3$, the minimum of
	each normalized rank and of the broadcast rate is
	$2+1/\lfloor(N-1)/2\rfloor$. Indeed, take the longest alternating
	odd cycle that fits and add an isolated vertex if necessary.
	Its message can be added to the first $b$ broadcast symbols using a
	cyclic group structure on the alphabet. The other receivers can
	subtract that message, and the isolated receiver can reproduce the
	original broadcast from its side information. For rank, duplicate a vertex
	of the cycle in a fitting matrix, doing the same coordinatewise in
	every power. The capacity minimum is Theorem~\ref{thm:min}.
	
	\paragraph{Optimizing the directions before lifting.}
	Suppose the directions of a base graph $G$ can be chosen, and then
	the same choices are used on every pair of consecutive levels.
	For any field, any $m\ge1$ and any graph $G$ with an edge, the
	optimal fractional fitting rank of the lift is
	\[
	\min\bigl(r^{\mathrm{frac}}_{\mathbb F}(M_m(D))\mid D\in\mathcal O(G)\bigr)
	=f_m\bigl(\min\bigl(r^{\mathrm{frac}}_{\mathbb F}(D)\mid D\in\mathcal O(G)\bigr)\bigr).
	\]
	This follows from Theorem~\ref{thm:csonka} and
	Corollary~\ref{cor:iterated}. Thus on the degree-five base graphs
	of Theorem~\ref{thm:five} it is NP-hard to distinguish an optimum
	of $f_m(2)$ from one at least $f_m(5/2)$. In the first case, the
	base orientations attaining the optimum are exactly the capacity-two
	orientations. The counting hardness of Theorem~\ref{thm:five}
	therefore applies to these optimal choices at every fixed level count
	and over every field.
	
	\section{What a Spectral Point Remembers about a Lift}\label{sec:spectrum}
	
	Theorem~\ref{thm:csonka} and Corollary~\ref{cor:projective} show
	that the same function governs several rank parameters.
	Corollary~\ref{cor:range} used that function to vary rank while
	preserving a local condition on every shortest odd cycle. The
	key to that argument was that the rank of the lift depends on
	the base only through its rank. We now examine what remains
	of this principle for a general spectral point.
	We work with simple graphs and the ordinary lift $M(G)=M_2(G)$.
	A spectral point in the convention of Csonka and
	Simonyi~\cite[\S4.3]{CS} is a nonnegative graph parameter normalized
	to one on $K_1$, monotone under homomorphisms, multiplicative under
	the OR product and additive under complete join. The complete join
	takes the disjoint union and inserts all edges between the two parts.
	For a spectral point $\phi$ write
	\[
	\Delta_\phi(G)=\phi(M(G))-\phi(G).
	\]
	The question of Csonka and Simonyi~\cite[\S5, Problem~5]{CS}
	is whether $\phi(G)$ determines $\Delta_\phi(G)$ for every
	spectral point. We will give pairs with the same initial value
	and very different increments.
	
	We use the complementary Lov\'asz number
	$h=\overline\vartheta(G)=\vartheta(\overline G)$ and the fractional
	chromatic number $r=\chi_f(G)$. They both admit lift formulas~\cite{CS}.
	For $0<a<1$ write $b=1-a$ (so $b$ is now a weight,
	independent of the block sizes in Section~\ref{sec:lift}) and let $\phi_a$ be their interpolation
	with weights $a,b$ in Vrana's probabilistic refinement~\cite{Vr}.
	We will give a concrete description shortly. The following estimate
	explains why the interpolation behaves differently from its endpoints.
	
	\begin{theorem}[The size of the increment]\label{thm:increment}
		Let $G$ have at least one edge and $0<a<1$. Then
		\[
		\Delta_{\phi_a}(G)\ge \frac{1}{2^{1+a}r h^a}.
		\]
		If $G$ is vertex-transitive, then
		\[
		\phi_a(G)=h^a r^{1-a},\qquad
		\Delta_{\phi_a}(G)=\Theta_a\!\left(\frac{1}{r h^a}\right).
		\]
		Along any sequence of vertex-transitive graphs with $h/r\to0$,
		for fixed $a$ we have $\Delta_{\phi_a}(G)\sim 1/(r h^a)$.
	\end{theorem}
	
	For $t=h^a r^{1-a}$ the identity
	\[
	\frac{t^{1+a}}{r h^a}=(h/r)^{a^2}
	\]
	makes the distinction precise. If $h=r=t$, the increment has
	order $t^{-1-a}$. If $h/r$ is small, another vertex-transitive
	graph at the same value $t$ can have a much smaller increment.
	
	\subsection{Estimating the increment by dual and primal certificates}
	
	We will need certificates in both directions. A pair of feasible
	vectors on the vertices gives an upper bound on $\phi_a$. A pair of
	dual weights gives a lower bound. The distinction matters because
	$M(G)$ need not be vertex-transitive even when $G$ is. In particular
	we cannot simply substitute the two lifted parameters in $h^a r^b$.
	
	For a graph $G$ on $V$, let $\mathcal S(G)$ be the set of vectors
	$y$ obtained by choosing a random independent set and recording the
	inclusion probability $y_i$ at each vertex $i$. Let $\mathcal T(G)$
	be the theta body of $G$. A vector $x$ lies in $\mathcal T(G)$ if
	there are real unit vectors $c,u_i$ such that
	\[
	x_i=\langle c,u_i\rangle^2,\qquad
	u_i\perp u_j\ \text{ on every edge }ij .
	\]
	The vector $c$ is the handle. A convex corner in $\mathbb R^V_{\ge0}$ is a compact convex set
	containing a strictly positive vector and closed under decreasing
	coordinates while keeping them nonnegative. For such a corner
	$\mathcal K$ write
	\[
	\mathcal K^*=\{v\ge0\mid \langle v,x\rangle\le1
	\text{ for every }x\in\mathcal K\}
	\]
	for its antiblocker. We use the standard theta body duality
	$\mathcal T(G)^*=\mathcal T(\overline G)$~\cite[Eq.~(1.4a)]{DC}.
	A nonnegative vector in $\mathcal S(G)^*$ assigns total weight
	at most one to every independent set. The largest constant vectors
	in $\mathcal T(G)$ and $\mathcal S(G)$ have entries $1/h$ and $1/r$,
	respectively. This is the orthogonal representation definition of
	$\overline\vartheta$ and the fractional coloring definition of
	$\chi_f$. In the second case one may thin the random independent
	set to equalize the probabilities. In particular $2\le h\le r$
	when there is an edge. The inclusion $\mathcal S(G)\subseteq\mathcal T(G)$
	also explains the inequality $h\le r$. For an independent set use
	the handle itself on the set and distinct orthonormal vectors
	perpendicular to the handle elsewhere. Then use convexity for
	random independent sets.
	
	\begin{lemma}[Primal and dual certificates]\label{lem:interp}
		The interpolation $\phi_a$ is a spectral point. On a
		vertex-transitive graph $\phi_a(G)=h^a r^b$. For every nonempty
		graph the following formulas hold.
		\begin{align}
			\frac{1}{\phi_a(G)}
			&=\max\Bigl(\min\bigl(x_i^a y_i^b\mid i\in V\bigr)
			\ \Bigm|\ x\in\mathcal T(G),\ y\in\mathcal S(G)\Bigr),\label{eq:mixprimal}\\
			\phi_a(G)
			&=\max\Bigl(\sum_{i\in V}\nu_i^a\mu_i^b
			\ \Bigm|\ \nu\in\mathcal T(G)^*,\ \mu\in\mathcal S(G)^*\Bigr).\label{eq:mixdual}
		\end{align}
	\end{lemma}
	In~\eqref{eq:mixprimal} a common lower bound $s>0$ on the
	coordinatewise geometric means certifies $\phi_a(G)\le1/s$.
	In~\eqref{eq:mixdual} the sum itself certifies a lower bound.
	The two certificates are consistent by H\"older's inequality,
	since for any such feasible choices
	\[
	s\sum_{i\in V}\nu_i^a\mu_i^b
	\le\sum_{i\in V}(x_i\nu_i)^a(y_i\mu_i)^b
	\le\langle x,\nu\rangle^a\langle y,\mu\rangle^b\le1.
	\]
	The issue is why each optimization reaches the same value after
	taking the reciprocal in the first formula.
	
	\begin{proof}
		Write $\mathcal P(V)$ for the probability vectors on $V$. For
		$P\in\mathcal P(V)$ put
		\[
		H_{\mathcal K}(P)=\min\Bigl(\sum_{i\in V}P_i\log_2(1/x_i)
		\ \Bigm|\ x\in\mathcal K\Bigr).
		\]
		Here and below we omit zero weights, take $\log 0=-\infty$
		and use base-two logarithms.
		In our OR convention we apply Vrana's results to the complement
		of the input graph. The logarithmic refinements of
		$\overline\vartheta$ and $\chi_f$ then become $H_{\mathcal T(G)}$
		and $H_{\mathcal S(G)}$~\cite[\S5]{Vr}. Their convex combination
		defines a spectral point by~\cite[Theorems~1.1 and~1.2]{Vr}, with
		\[
		\log\phi_a(G)=\max\bigl(a H_{\mathcal T(G)}(P)+
		b H_{\mathcal S(G)}(P)\mid P\in\mathcal P(V)\bigr).
		\]
		\emph{The dual formula.}
		Write $H(P)=-\sum_{i\in V}P_i\log P_i$ for Shannon entropy.
		The entropy identity for convex corners gives
		$H_{\mathcal K}(P)=H(P)-H_{\mathcal K^*}(P)$~\cite[\S5]{Vr}.
		Since $a+b=1$, substituting the identity gives
		\[
		\log\phi_a(G)=
		\max_{P,\nu,\mu}\left(H(P)+\sum_{i\in V}P_i\log(\nu_i^a\mu_i^b)\right),
		\]
		where $P\in\mathcal P(V)$ and the dual vectors range over the
		two antiblockers in~\eqref{eq:mixdual}. Set $w_i=\nu_i^a\mu_i^b$
		and $W=\sum_{i\in V}w_i$. For $W>0$ the expression equals
		$\log W-\sum_{i\in V,\,P_i>0}P_i\log(P_i/(w_i/W))$. The subtracted
		relative entropy is nonnegative and vanishes for $P_i=w_i/W$.
		Pairs with $W=0$ cannot maximize since positive feasible pairs
		exist. Maximizing over the two weights proves~\eqref{eq:mixdual}.
		
		\emph{The primal formula.}
		For~\eqref{eq:mixprimal}, let $s$ be the maximum on its right.
		Positive constant vectors give $s>0$. At a maximizing pair the
		inequality $-\log(x_i^a y_i^b)\le-\log s$ holds at every vertex.
		Averaging against any $P$ and minimizing in each corner gives
		$aH_{\mathcal T(G)}(P)+bH_{\mathcal S(G)}(P)\le-\log s$. Conversely,
		the set of vectors dominated coordinatewise by
		$a\log x+b\log y$ for positive feasible $x,y$ is convex by
		concavity of the logarithm. It is disjoint from the open orthant
		where all coordinates exceed $\log s$. A separating normal is
		nonnegative by downward closure, so we may normalize it to a
		probability vector $P$. Then
		$\sum_{i\in V}P_i\log(x_i^a y_i^b)\le\log s$ for all such $x,y$.
		Mixing with positive constant vectors and taking limits gives the
		same bound when some coordinates vanish. Negating the bound and minimizing over $x$ and $y$ independently
		gives $aH_{\mathcal T(G)}(P)+bH_{\mathcal S(G)}(P)\ge-\log s$
		for this separating $P$. This is the reverse inequality.
		
		\emph{Vertex transitivity.}
		Average $x,y$ under the same uniformly random automorphism.
		The averages $\bar x,\bar y$ are feasible constant vectors.
		For each vertex $i$, concavity of the weighted geometric mean
		gives
		\[
		\bar x_i^a\bar y_i^b\ge
		\frac{1}{|V|}\sum_{j\in V} x_j^a y_j^b
		\ge\min(x_j^a y_j^b\mid j\in V).
		\] Thus
		we may optimize over constant vectors, where the best entries are
		$1/h$ and $1/r$.
	\end{proof}
	
	\paragraph{Splitting the dual weights.}
	The advantage of~\eqref{eq:mixdual} is that we can preserve the
	entire contribution of $G$ while assigning positive weights to the
	apex. Split each old weight in the same proportions $1-\omega,\omega$
	between the base and its copy in the upper level. The two
	certificates allow different weights at the apex.
	
	In each triple below the first two entries are vectors indexed by
	$V(G)$, in level order, and the last is a scalar at the apex.
	We assume throughout the argument that $G$ has an edge.
	
	\begin{lemma}\label{lem:splitdual}
		Suppose $0<\omega\le1/r$ and $h\omega<1$. For any
		$\nu\in\mathcal T(G)^*$ and $\mu\in\mathcal S(G)^*$ we have
		\begin{align*}
			\bigl((1-\omega)\nu,\ \omega\nu,\ \omega(1-h\omega)/h\bigr)
			&\in\mathcal T(M(G))^*,\\
			\bigl((1-\omega)\mu,\ \omega\mu,\ \omega\bigr)
			&\in\mathcal S(M(G))^* .
		\end{align*}
	\end{lemma}
	\begin{proof}
		\emph{Independent sets.}
		Take an independent set in $M(G)$ with base vertices $S$
		and upper vertices $T$, viewed as subsets of $V(G)$. If the apex
		is present then $T$ is empty and the bound follows. Otherwise,
		let $I$ be a random independent set of $G$ with each inclusion
		probability $1/r$. The set $S\cup(I\cap(T\setminus S))$ is independent.
		Thus $\mu(S)+\mu(T\setminus S)/r\le1$, where $\mu(U)$ denotes the
		sum on $U$. Since $\omega\le1/r$,
		\[
		(1-\omega)\mu(S)+\omega\mu(T)
		=\mu(S)+\omega\bigl(\mu(T\setminus S)-\mu(S\setminus T)\bigr)
		\le \mu(S)+\mu(T\setminus S)/r\le1.
		\]
		
		\emph{The theta constraint.}
		Take unit vectors $u_i,v_i,z$ at the
		base, upper level and apex of $M(G)$, respectively, with handle
		$c$ and orthogonality on edges. Write
		\[
		A=\sum_{i\in V}\nu_i\langle c,u_i\rangle^2,\qquad
		B=\sum_{i\in V}\nu_i\langle c,v_i\rangle^2,\qquad
		Z=\langle c,z\rangle^2 .
		\]
		We must bound the unused weight $1-(1-\omega)A-\omega B$ from
		below in terms of $Z$. The quantity $A$ is at most one by dual feasibility on the
		base. There is no such bound on $B$ because the upper level has
		no internal edges. We will charge the part of $B$ that exceeds $A$
		against the slack $1-A$, retaining enough slack to pay for the apex.
		
		Represent $\nu$ by unit vectors $d_i$ orthogonal on distinct
		nonedges of $G$ and a handle $d$, with
		$\langle d,d_i\rangle^2=\nu_i$. Set
		$D=\sum_{i\in V} d_i d_i^{\mathsf T}$. For any unit vector $e$,
		the vector of squared overlaps with the $d_i$ is in
		$\mathcal T(G)^*$. Testing it against the constant vector $1/h$
		in $\mathcal T(G)$ gives $0\preceq D\preceq hI$.
		
		\emph{Separating the base and upper contributions.}
		Let $P_i$ project onto $u_i\otimes d_i$, let $Q_i$ project onto
		$v_i\otimes d_i$, and put $R_i=I\otimes d_i d_i^{\mathsf T}$.
		The base lines are mutually orthogonal, since each pair is
		orthogonal in at least one factor. Also $Q_iP_j=0$ for $i\ne j$
		by the cross edges of the lift or by the $d_i$ factor. Put
		\[
		W=c\otimes d,\qquad E=W-\sum_{i\in V}P_iW,\qquad
		\delta=\|E\|^2=1-A,\qquad X_i=P_iW+R_iE .
		\]
		Here $\sum_{i\in V}\|P_iW\|^2=A$ and
		$\sum_{i\in V}\|Q_iW\|^2=B$ by the tensor product inner product.
		The images of the $P_i$ are mutually orthogonal, whereas
		those of the $Q_i$ may overlap. The point of $X_i$
		is to discard the base components invisible to $Q_i$ while keeping
		the part of $E$ that $Q_i$ can see. Indeed $Q_iR_i=Q_i$ and
		$Q_iP_j=0$ for $i\ne j$, so
		\[
		Q_iX_i=Q_iP_iW+Q_iE=Q_iW.
		\]
		Moreover $R_iP_i=P_i$ and $E$ is orthogonal to every base line.
		Thus $\langle P_iW,R_iE\rangle=\langle P_iW,E\rangle=0$.
		Using $\sum_{i\in V}R_i=I\otimes D$ now gives
		\begin{align*}
			\sum_{i\in V}\|X_i\|^2
			&= A+\langle E,(I\otimes D)E\rangle\le A+h\delta,\\
			\sum_{i\in V}\|X_i-Q_iX_i\|^2
			&=\sum_{i\in V}\|X_i\|^2-B\le A+h\delta-B=:L .
		\end{align*}
		In particular $L\ge0$.
		
		\emph{Paying for the apex.}
		Write $Y_i=X_i-Q_iX_i$. The vectors $Y_i$ need not be mutually
		orthogonal, but $R_iY_i=Y_i$. For any unit vector $f$,
		\[
		\left|\left\langle f,\sum_{i\in V}Y_i\right\rangle\right|
		\le\left(\sum_{i\in V}\|R_i f\|^2\right)^{1/2}
		\left(\sum_{i\in V}\|Y_i\|^2\right)^{1/2}
		\le\sqrt{hL}.
		\]
		The first inequality is Cauchy--Schwarz applied to the pairs
		$(R_i f,Y_i)$, and the second uses $I\otimes D\preceq hI$.
		
		Now $\sum_{i\in V}X_i=W+(I\otimes(D-I))E$, while each $Q_iX_i$
		is orthogonal to $z\otimes d$. Taking the inner product with
		$z\otimes d$ eliminates all the $Q_iX_i$ terms. Since
		$|\langle W,z\otimes d\rangle|=\sqrt Z$ and the eigenvalues of
		$D-I$ lie in $[-1,h-1]$ with $h\ge2$, we obtain
		\[
		\sqrt Z\le(h-1)\sqrt\delta+\sqrt{hL}.
		\]
		On the other hand the unused weight is exactly
		$(1-h\omega)\delta+\omega L$. By Cauchy--Schwarz,
		\[
		Z\le\left(\frac{(h-1)^2}{1-h\omega}+\frac h\omega\right)
		\bigl((1-h\omega)\delta+\omega L\bigr)
		\le \frac{h}{\omega(1-h\omega)}
		\bigl(1-(1-\omega)A-\omega B\bigr).
		\]
		The last inequality follows after multiplication by
		$\omega(1-h\omega)>0$, since
		$\omega(h-1)^2+h(1-h\omega)=h-(2h-1)\omega\le h$.
		Rearranging leaves the desired weight $\omega(1-h\omega)/h$
		on $Z$.
	\end{proof}
	
	The dual construction supplies the lower bound. To see why its
	scale is sharp on vertex-transitive graphs, we will use the primal
	formula and let the two representations allocate different amounts
	of weight to the apex.
	\begin{proof}[Proof of Theorem~\ref{thm:increment}]
		Apply Lemma~\ref{lem:splitdual} to a maximizing pair
		in~\eqref{eq:mixdual}. The base and upper levels contribute
		$(1-\omega)\phi_a(G)$ and $\omega\phi_a(G)$. Hence
		\[
		\Delta_{\phi_a}(G)\ge \omega\bigl((1-h\omega)/h\bigr)^a.
		\]
		Taking $\omega=1/(2r)$ proves the general lower bound. If $h/r\to0$,
		taking $\omega=1/r$ eventually gives the lower bound
		$(1-o(1))/(r h^a)$.
		
		For the upper bound suppose $G$ is vertex-transitive and set
		$t=h^a r^b=\phi_a(G)$. We want the two apex entries in
		\eqref{eq:mixprimal} to have weighted geometric mean $1/t$.
		Let $z$ be the theta entry and $w$ the inclusion probability.
		We impose $z=hw$ so that the correction to an upper vector can
		be expressed in terms of $w$. Solving $z^a w^b=1/t$ gives
		\[
		w=\frac{1}{t h^a},\qquad z=hw,\qquad z^a w^b=\frac1t.
		\]
		Start with a representation of $G$ with handle $c$ and unit vectors
		$u_i$ with $\langle c,u_i\rangle=1/\sqrt h$, changing signs if
		necessary. Keep the base vectors and take a new unit vector $e$
		perpendicular to the old space. Use the apex and upper vectors
		\[
		\sqrt z\,c+\sqrt{1-z}\,e,\qquad
		\frac{u_i-\sqrt{w/(1-z)}\,e}{\sqrt{1+w/(1-z)}} .
		\]
		Before normalizing the second vector, their inner product is
		$\sqrt{z/h}-\sqrt{1-z}\sqrt{w/(1-z)}=\sqrt{z/h}-\sqrt w=0$. All cross
		edges keep their orthogonality. The upper entry of the theta
		certificate is now $1/(h(1+w/(1-z)))$.
		
		Take a random independent set $I$ of $G$ with every inclusion
		probability $1/r$. With probability $q$ take the entire upper level.
		With probability $w$ take the apex and the base copy of $I$.
		Otherwise take both copies of $I$. Each outcome is independent.
		A base vertex is included with probability $(1-q)/r$. An upper
		vertex is included unconditionally in the first outcome and with
		probability $1/r$ in the third, giving
		$q+(1-q-w)/r$. The entries are therefore
		\[
		\begin{array}{c|ccc}
			&\text{base}&\text{upper level}&\text{apex}\\ \hline
			\mathcal T &1/h&1/(h(1+w/(1-z)))& z\\
			\mathcal S &(1-q)/r&(1+(r-1)q-w)/r&w
		\end{array}
		\]
		To keep the upper geometric mean equal to $1/t$, the factor
		$1+(r-1)q-w$ in its inclusion probability must satisfy
		\[
		(1+(r-1)q-w)^b=(1+w/(1-z))^a .
		\]
		This determines the mixing probability
		\[
		q=\frac{w+(1+w/(1-z))^{a/b}-1}{r-1}.
		\]
		Indeed the upper and apex geometric means now equal $1/t$, while
		the base has $(1-q)^b/t$. Since $t\ge h\ge2$ we have $z\le2^{-a}$.
		Consequently $1-z$ is bounded away from zero for fixed $a$.
		The mean value theorem gives $(1+w/(1-z))^{a/b}-1=O_a(w)$,
		so $q=O_a(w/r)$. Also $w=h^{-2a}r^{-b}\to0$ as $r\to\infty$,
		giving $q+w\le1$ for all sufficiently large $r$.
		Equation~\eqref{eq:mixprimal} gives
		\[
		\Delta_{\phi_a}(G)\le t\bigl((1-q)^{-b}-1\bigr)
		=O_a(tw/r)=O_a(1/(r h^a)).
		\]
		For bounded $r$ we use $\phi_a(M(G))\le\chi_f(M(G))\le r+1$,
		by coloring the two copies together and giving the apex a new color.
		Finally if $h/r\to0$, then $z=h^{-a}(h/r)^b\to0$. In this regime
		\[
		(r-1)q=w+(a/b)w+o(w)=w/b+o(w),
		\qquad (1-q)^{-b}-1=bq+O_a(q^2).
		\]
		Thus the upper bound is asymptotic to $tbq\sim tw/r=1/(r h^a)$,
		matching the lower bound.
	\end{proof}
	
	\paragraph{Recovering both endpoint values.}
	The upper and lower estimates now agree up to a constant factor.
	Passing to powers eliminates that factor and turns the estimate
	into an exact identity. On a vertex-transitive graph $G$ with an edge,
	knowledge of
	$t=\phi_a(G)$ determines every $\phi_a(G^{\vee n})=t^n$.
	A lift after each power supplies a second measurement. Since
	the powers remain vertex-transitive, Theorem~\ref{thm:increment}
	and multiplicativity give
	\begin{equation}\label{eq:recoverparams}
		L=\lim_{n\to\infty}\Delta_{\phi_a}(G^{\vee n})^{-1/n}=r h^a,
		\qquad r=(L/t)^{1/a},\qquad h=(t/r^b)^{1/a}.
	\end{equation}
	Indeed the constants in the increment estimate disappear under
	$n$th roots, and $L/t=r^a$. Thus if the initial value determined
	the lift on all graphs, two vertex-transitive graphs agreeing at
	$t$ would have to agree at both endpoints. This observation gives
	a direct route to the separation for rational weights. For arbitrary
	real weights we will also need a way to match the initial values
	exactly.
	
	\subsection{Equal values and reversals of order}
	
	\begin{theorem}[Equal values and unbounded ratios of increments]\label{thm:spectralno}
		Fix any real $0<a<1$. There is a sequence of pairs of connected
		graphs $(G_n,F_n)$ such that, as $n\to\infty$,
		\[
		\phi_a(G_n)=\phi_a(F_n)\longrightarrow\infty,\qquad
		\frac{\Delta_{\phi_a}(F_n)}{\Delta_{\phi_a}(G_n)}
		\longrightarrow\infty .
		\]
		There are also connected vertex-transitive graphs $H,G$ with
		$\phi_a(H)<\phi_a(G)$ but $\phi_a(M(H))>\phi_a(M(G))$.
		For rational $a$, both graphs in the equal-value assertion can be
		taken vertex-transitive, one of them complete.
	\end{theorem}
	\begin{proof}
		We suppress the sequence index on the graphs. The pentagon has
		$\overline\vartheta(C_5)=\sqrt5$~\cite{Lov} and $\chi_f(C_5)=5/2$.
		Thus $G=C_5^{\vee n}$ is connected and vertex-transitive with
		$h/r=(2/\sqrt5)^n$. Write $t=\phi_a(G)$. Then
		\[
		\Delta_{\phi_a}(G)=o(t^{-1-a}).
		\]
		We will compare $G$ with a graph whose two endpoint parameters
		coincide at some $s$ close to $t$. Its increment is at least a
		constant times $s^{-1-a}$. Rational $a$ lets us arrange exact
		equality directly. For real $a$, we first make $t-s$ smaller
		than the difference of the increments, then attach the two graphs
		by one edge to obtain exact equality.
		
		\paragraph{Exact equality for rational weights.}
		If $a=u/v$ with $0<u<v$ integers, use instead the OR powers
		of $B=K_{2^{2(v-u)}}\vee C_5^{\vee 2v}$. The complete factor
		leaves the ratio $h/r$ unchanged relative to the pentagon power,
		and clears the denominator in
		\[
		\phi_a(B)=2^{2(v-u)}(\sqrt5)^{2u}(5/2)^{2(v-u)}
		=5^{2v-u}.
		\]
		Thus $G=B^{\vee n}$ has integer value $t$ and its increment is
		still $o(t^{-1-a})$. The graph $F=K_t$ has the same value and
		increment at least $2^{-1-a}t^{-1-a}$ by Theorem~\ref{thm:increment}.
		
		For an explicit finite pair, take $a=1/2$ and $n=24$. Then
		$h=100^{24}$, $r=(625/4)^{24}$ and $t=125^{24}$. In the primal
		construction $z=(10/125)^{24}<1/4$ and $r>5$, so
		$q=w(1+1/(1-z))/(r-1)<3w/r<1/2$. Using
		$(1-q)^{-1/2}\le1+q$ for $0\le q\le1/2$, we obtain
		\[
		\Delta_{\phi_{1/2}}(G)\le tq
		< \frac{3}{r\sqrt h}
		< \frac{1}{4t^{3/2}}
		\le \Delta_{\phi_{1/2}}(K_t),
		\]
		where the strict comparison in the middle is $12(4/5)^{12}<1$.
		
		\paragraph{A strict reversal for every real weight.}
		Return to $G=C_5^{\vee n}$. For large $n$ choose a rational
		$s=N/k>2$ with $0<t-s<t^{-3}$. Let $H$ be the Kneser graph
		on the $k$-subsets of $[N]$, with edges between disjoint sets.
		It is vertex-transitive and connected. Indeed two sets differing
		in one element have a common disjoint neighbor since $N>2k$.
		
		We recall why $\overline\vartheta(H)=\chi_f(H)=s$. A random star
		of sets through one element gives the upper bound. For the lower
		bound let $A$ be the adjacency matrix and
		$\lambda=\binom{N-k-1}{k-1}$. The matrix $I+A/\lambda$ is positive
		semidefinite. To see this, let $U_j$ be spanned by the functions
		$f_S(X)=\mathbf 1_{\{S\subseteq X\}}$ for $|S|=j$. The spaces are
		nested, by summing over one-element extensions of $S$, and $U_k$
		is the whole space. For $|S|=j$,
		\[
		A f_S=\binom{N-k-j}{k-j}
		\sum_{T\subseteq S}(-1)^{|T|} f_T .
		\]
		Indeed the left side counts $k$-sets disjoint from $X$
		that contain $S$. There are none if $X$ meets $S$, and otherwise
		the remaining $k-j$ elements are chosen outside $X\cup S$.
		Inclusion--exclusion gives the sum on the right. Modulo $U_{j-1}$
		only $T=S$ survives (put $U_{-1}=0$). Thus the action on successive
		quotients is by the signed binomial coefficients $(-1)^j\binom{N-k-j}{k-j}$, all at least $-\lambda$.
		Indeed, from $j=1$ on the unsigned coefficients decrease, with
		successive ratio $(k-j)/(N-k-j)$. A basis adapted to the nested
		spaces makes $A$ block triangular, so these quotients account
		for every eigenvalue. The Gram matrix $I+A/\lambda$ therefore
		gives unit vectors orthogonal on nonedges, with row sum
		\[
		1+\binom{N-k}{k}/\binom{N-k-1}{k-1}=N/k=s.
		\]
		If $p=|V(H)|$, their sum has squared norm $ps$ and inner product
		$s$ with each vector. Using its normalization as handle gives
		constant weight $s/p$ in $\mathcal T(H)^*$. Pairing with the
		constant vector $1/\overline\vartheta(H)$ yields
		$s\le\overline\vartheta(H)\le\chi_f(H)\le s$.
		
		Now $\phi_a(H)=s<t$, but its increment is at least
		$2^{-1-a}s^{-1-a}$. This dominates both $t-s$ and the increment
		of $G$, giving the strict reversal.
		
		\paragraph{Exact equality for every real weight.}
		Take disjoint copies of $G$ and $H$ and add just one edge
		between them to form $F$. This operation differs from the complete
		join used in the spectral axioms. We want to keep the larger of
		the two initial values while retaining the lifted copy of $H$. We show that $\phi_a(F)=t$. On each side use the constant
		theta and independent-set certificates from Lemma~\ref{lem:interp}.
		The two inclusion probabilities at the bridge ends sum to at most
		one, so we can couple the independent sets to avoid simultaneous
		inclusion. For instance, for a uniform $U$ in $[0,1]$ include the first
		endpoint if $U<1/r$ and the second if $U\ge1-1/s$. These events
		are disjoint. On each side sample the original random set
		conditional on that endpoint decision. This preserves every
		vertex marginal and never includes both bridge endpoints.
		
		The two theta representations can use the same handle $c$.
		Write the two endpoint vectors as $\sqrt{x_i}c+\sqrt{1-x_i}e_i$
		for $i=1,2$, with $e_i$ unit vectors perpendicular to $c$.
		Here $x_1+x_2=1/h+1/s\le1$. Hence we may choose
		\[
		\langle e_1,e_2\rangle
		=-\sqrt{x_1x_2/((1-x_1)(1-x_2))}
		\]
		to make the endpoints orthogonal. Extend these choices to isometric
		copies of the two representation spaces in a sufficiently large
		ambient space. There are no other constraints between the two sides.
		The resulting certificates give $\phi_a(F)\le t$ by
		\eqref{eq:mixprimal}, and $G\subseteq F$ gives equality.
		Since $M(H)\subseteq M(F)$,
		\[
		\Delta_{\phi_a}(F)\ge
		\Delta_{\phi_a}(H)-(t-s)\ge 2^{-1-a}s^{-1-a}-t^{-3}.
		\]
		The right side is of order $t^{-1-a}$, since $s/t\to1$ and
		$t^{-3}=o(t^{-1-a})$. The denominator $\Delta_{\phi_a}(G)$
		is positive and $o(t^{-1-a})$, which proves the ratio assertion.
	\end{proof}
	
	Write $\mathrm{AS}$ for the asymptotic spectrum of graphs and
	$\mathcal C_{\mathrm{Myc}}$ for the graph parameters whose value on
	$G$ determines their value on $M(G)$, as in~\cite[\S4.3]{CS}.
	Both endpoints of our interpolation lie in $\mathcal C_{\mathrm{Myc}}$.
	All interior points lie outside it, and they are distinct already
	on $C_5$. This proves Theorem~\ref{thm:introspectral} and gives
	$\mathrm{AS}\nsubseteq\mathcal C_{\mathrm{Myc}}$, answering
	Problem~5 of~\cite{CS}. The statement concerns individual spectral
	points and gives no separation for the minimum over the spectrum.
	
	The alternating pentagon $A_2$ illustrates what each result tells
	us. Its presence as a subgraph certifies capacity at least $\sqrt5$.
	Repeated ordinary lifts of $A_2$ keep the shortest obstruction at
	length five while increasing the fractional rank. Predicting
	the next rank takes just the current rank, by recovery of a base
	representation. For the interpolated points, the underlying
	pentagon has two distinct endpoint values. Their different roles
	in the increment are precisely what lets us recover both of them
	in~\eqref{eq:recoverparams}.
	
	\section*{AI Disclosure}
	The author first worked with OpenAI's GPT-6.3 Astra on the foundations of
	asymptotic spectral geometry and its connections with other areas
	of theoretical computer science. Finding useful definitions and
	understanding those connections took considerable effort. The author
	found the process exhausting and often had difficulty identifying
	a concrete problem of interest to the community that the resulting
	theory could settle directly.
	
	The author started \solvername{} to reverse the order of work.
	The project begins with questions already posed in the literature
	and selects those for which asymptotic spectra look promising.
	In a single conversation, GPT-6.3 Astra produced candidate solutions to
	several of these questions, including the capacity question studied
	here. The author came away with the impression that today's most
	advanced AI systems find it far easier to solve such
	open problems than to find the right definitions and discover
	connections between theories.
	
	The author designed the project, set its research priorities and
	directed the revisions. GPT-6.3 Astra searched the literature, developed the
	arguments, wrote and ran the verification programs, and drafted and
	revised the manuscript. The programs checked both nine-cycle
	constructions, including all $131{,}328$ forward comparisons in the
	length-nine list. They tested finite instances of the orientation
	and counting arguments, shortest cycles under lifts, broadcast
	schedules and simultaneous changes of basis. They also verified
	the rational inequalities in the spectral example at $a=1/2$.

	\appendix
	\setlength{\parskip}{2pt plus .4pt}
	\titlespacing*{\section}{0pt}{1.2\baselineskip}{.65\baselineskip}
	\titlespacing*{\paragraph}{0pt}{.65\baselineskip}{.65em}
	\section{Substitution Using Only Ordinary Words}\label{sec:plain}
	
	The shorter construction in Section~\ref{sec:path} uses free
	coordinates. Here we give a second certificate using only ordinary
	words. We then show why a single-letter replacement satisfying
	the same endpoint conditions needs at least three coordinates.
	For $m\ge3$ the construction gives an endpoint list of word length
	$e_m=3^{m-2}+3^{\max(m-5,0)}$.
	
	\paragraph{Replacing one coordinate.}
	One can read the substitution below as a small instance of the
	problem with no spare words. If a coordinate is replaced by three,
	a list of words of length $d$ becomes a list of words of length $d+2$. Its size
	must be multiplied by four. The two end letters impose an additional
	boundary condition on the two lists that replace them.
	
	\begin{lemma}\label{lem:substitution}
		For each letter $s\in\{1,\ldots,2m\}$ there is an ordered list $L_s$ of
		four triples on the path $P_{m+1}$ with the following properties.
		If $s\to t$ on the old path, every triple in $L_s$ sends an arc to
		every triple in $L_t$. Every triple in $L_1$ contains $1$, and every
		triple in $L_{2m}$ contains $2m+2$.
	\end{lemma}
	\begin{proof}
		Form $L_s$ by adding $s$ to each entry of the appropriate matrix
		and taking the rows in order. The offsets are
		\[
		U=\begin{pmatrix}
			2&0&0\\1&0&2\\2&1&0\\0&2&1
		\end{pmatrix}\quad(s\ {\rm odd}),\qquad
		V=\begin{pmatrix}
			1&2&0\\0&1&2\\2&0&1\\2&2&2
		\end{pmatrix}\quad(s\ {\rm even}).
		\]
		Every row of $U$ contains $0$ and every row of $V$ contains $2$,
		which proves both endpoint conditions.
		For row indices $i<j$, coordinate $j-1$ witnesses the forward arc
		in the odd case and coordinate $i$ witnesses it in the even case.
		
		For example, the single arc $1\to2$ on $P_1$ is replaced by the two
		consecutive groups
		\[
		\begin{aligned}
			L_1&=\bigl(\pat{3,1,1},\,\pat{2,1,3},\,\pat{3,2,1},\,\pat{1,3,2}\bigr),\\
			L_2&=\bigl(\pat{3,4,2},\,\pat{2,3,4},\,\pat{4,2,3},\,\pat{4,4,4}\bigr).
		\end{aligned}
		\]
		The first coordinate witnesses $\pat{3,1,1}\to\pat{2,3,4}$.
		For $\pat{2,1,3}\to\pat{3,4,2}$ only the third coordinate works. The following check
		handles this dependence on both descendants.
		
		For an old arc $s\to t$, the letter $s$ is odd and $t=s+\delta$
		with $\delta\in\{-1,1\}$. The following matrices give a witnessing
		coordinate for each of the sixteen choices of rows.
		\[
		W_{-1}=\begin{pmatrix}
			2&3&1&1\\2&3&2&2\\3&3&1&1\\2&1&1&1
		\end{pmatrix},\qquad
		W_{1}=\begin{pmatrix}
			3&1&1&1\\3&3&2&3\\3&1&1&1\\2&1&2&2
		\end{pmatrix}.
		\]
		Indeed, for $h=(W_\delta)_{i,j}$ the entry $U_{i,h}$ is even and
		$|U_{i,h}-V_{j,h}-\delta|=1$. Thus $s+U_{i,h}$ is an odd vertex
		adjacent to $t+V_{j,h}$, as required.
	\end{proof}
	
	\begin{corollary}\label{cor:expand}
		In an endpoint list, one may replace any single coordinate on $P_j$
		by three coordinates on $P_{j+1}$.
	\end{corollary}
	\begin{proof}
		Replace a word with letter $s$ in the chosen coordinate by a block
		of four words. Use the rows of $L_s$ in order in place of $s$ and
		keep all other letters fixed. Keep the blocks in the original order.
		Within a block the required arcs follow from the ordering of $L_s$.
		Between two blocks either an unchanged coordinate witnesses the old
		arc or Lemma~\ref{lem:substitution} supplies all the arcs between
		the two lists. Any endpoint in an unchanged coordinate persists and
		an endpoint in the replaced coordinate persists in each of its four
		replacements. Finally, the length increases by two and the size
		increases by a factor of four.
	\end{proof}
	
	To start the substitution we need a list on four paths. The
	unequal path lengths in the next lemma let us expand the first
	three coordinates independently of the fourth.
	\begin{lemma}\label{lem:seed}
		There is an endpoint list for $(m_1,m_2,m_3,m_4)=(3,3,3,5)$.
	\end{lemma}
	\begin{proof}
		Each row continues the previous one, as in Section~\ref{sec:path}.
		The fourth coordinate runs from $1$ to $10$.
		{\small
			\setlength{\tabcolsep}{4.5pt}
			\begin{center}
				\begin{tabular}{@{}rcccc@{}}
					\toprule
					Indices & \multicolumn{4}{c}{Words on $P_3,P_3,P_3,P_5$}\\
					\midrule
					1--4 & \pat{5,1,5,9} & \pat{6,3,5,9} & \pat{1,2,3,7} & \pat{1,5,3,8} \\
					5--8 & \pat{3,5,4,1} & \pat{3,6,3,8} & \pat{2,3,5,10} & \pat{1,5,4,2} \\
					9--12 & \pat{3,6,4,3} & \pat{2,3,6,3} & \pat{2,2,1,5} & \pat{2,5,6,4} \\
					13--16 & \pat{5,6,4,4} & \pat{4,4,1,6} & \pat{4,4,2,1} & \pat{6,4,2,2} \\
					\bottomrule
				\end{tabular}
			\end{center}
		}
		For instance the first two words have witness $1$, since the old
		letters $5$ and $6$ are consecutive and the first is odd. Each word contains a $1$, a $6$ in the first three positions, or
		a $10$ in the last position. To check the order, for each earlier
		word $x$ and later word $y$ take the first $i$ such that $x_i$ is
		odd and $|x_i-y_i|=1$. The counts for $i=1,2,3,4$ are
		$35,34,33,18$, respectively. Their sum is $\binom{16}{2}=120$.
	\end{proof}
	
	\begin{proof}[Construction of the ordinary list]
		For $m\ge 3$ start with Lemma~\ref{lem:seed}. A coordinate on $P_j$
		with $j\le m$ expands into $3^{m-j}$ coordinates on $P_m$ by repeated
		application of Corollary~\ref{cor:expand}. If $j>m$, use the map
		\[
		p_{j,m}(s)=
		\begin{cases}
			s & s\le 2m,\\
			2m-1 & s>2m\text{ and }s\text{ odd},\\
			2m & s>2m\text{ and }s\text{ even}.
		\end{cases}
		\]
		Consecutive letters have consecutive images of the same respective
		parities. Both endpoints map to the corresponding endpoints. We
		obtain an endpoint list on $3\cdot 3^{m-3}+3^{\max(m-5,0)}=e_m$
		copies of $P_m$. Put the word $a^{e_m}$ first and apply
		Lemma~\ref{lem:order}.
	\end{proof}
	
	\paragraph{Optimality for replacements of length at most three.}
	The construction has two local requirements. It preserves the full
	set of arcs between the lists replacing adjacent letters, and it
	preserves the left and right endpoints separately. We next show
	that these requirements explain both the number of new coordinates
	and the amount by which we can lengthen each path.
	
	In particular, one might try two coordinates in place of three, or
	try to gain two levels at each step. The next proposition rules out
	both improvements for replacements acting on a single letter.
	
	\begin{proposition}\label{prop:local}
		Let $m\ge 2$ and $k\in\{1,2,3\}$. Suppose that each $s\in[2m]$ is
		assigned an ordered list $L_s$ of $2^{k-1}$ words in
		$\bigvee_{i=1}^k P_{n_i}$. For each arc $s\to t$ suppose that all
		arcs from $L_s$ to $L_t$ are present. Suppose also that every word
		of $L_1$ has a coordinate equal to $1$, and every word $x$ of
		$L_{2m}$ has $x_i=2n_i$ for some $i$. If all $n_i>m$, then $k=3$
		and $n_1=n_2=n_3=m+1$.
	\end{proposition}
	\begin{proof}
		Record a word by the set of its odd coordinates. Each list uses
		distinct sets. For an arc $s\to t$ the two families together use
		all subsets of $[k]$, since a set $I$ on the source side and a set
		$J$ on the target side must satisfy $I\setminus J\ne\varnothing$.
		In particular, the families at adjacent letters are complementary.
		The path is connected, so all odd letters have the same family
		$\mathcal U$ and all even letters the complementary family
		$\mathcal V$. The condition on $I\setminus J$ makes $\mathcal U$
		upward closed.
		
		If $\mathcal U$ contains a singleton $\{i\}$, it consists of all
		sets containing $i$, by its size. Choose the row indexed by $\{i\}$
		at odd letters and the row indexed by $[k]\setminus\{i\}$ at even
		letters. Every path edge must be witnessed at $i$. The selected
		entries in this coordinate thus walk from $1$ to $2n_i$ in $2m-1$
		steps, impossible for $n_i>m$. This disposes of $k\le 2$. For $k=3$
		the only remaining family $\mathcal U$ consists of the sets of size
		at least two.
		
		We now have three possible coordinate positions and four rows
		per letter. We will track only the rows in which parity forces
		a unique possible witness between successive letters.
		
		Write $X_{i,j}(s)=X_{j,i}(s)$ for the row with odd coordinates
		$\{i,j\}$ at odd $s$, and $Y_j(t)$ for the row with odd coordinate
		set $\{j\}$ at even $t$. For each ordered pair $(i,j)$ with $i\ne j$
		the sequence
		\[
		X_{i,j}(1)_i,\quad Y_j(2)_i,\quad X_{i,j}(3)_i,\quad
		Y_j(4)_i,\quad\ldots,\quad Y_j(2m)_i
		\]
		is a walk in the underlying undirected path of $P_{n_i}$. The subscript
		outside the parentheses selects a coordinate of the specified row.
		Indeed $\{i,j\}\setminus\{j\}=\{i\}$ leaves only coordinate $i$
		as a witness, so consecutive selected entries differ by one. Since $2n_i-1>2m-1$, the walk cannot connect both endpoints.
		This gives six walks, indexed by the six ordered pairs of
		distinct coordinates. Equivalently, form a bipartite graph with
		three left vertices $\{i,j\}$ and three right vertices $j$,
		joining a pair to each of its members. Each edge represents one
		walk. Each of the three rows $X_{i,j}(1)$ requires a
		left endpoint on one of its two walks. Each of the three rows
		$Y_j(2m)$ requires a right endpoint on one of its two walks. Hence
		each walk supplies exactly one endpoint and each row has exactly
		one choice. Indeed, the six rows demand at least six endpoint
		occurrences, and the six walks supply at most six.
		
		Orient the pair $\{i,j\}$ toward $i$ when $X_{i,j}(1)_i=1$. For each
		$j$, exactly one of the two walks ending in $Y_j(2m)$ supplies a
		left endpoint. Thus exactly one pair points away from $j$ and the
		triangle is cyclic. Label its indices in cyclic order so that
		$X_{i,j}(1)_i=X_{j,k}(1)_j=X_{k,i}(1)_k=1$, using $i,j,k$ here for
		the three distinct indices. Then $Y_k(2m)_i=2n_i$ and
		$Y_i(2m)_j=2n_j$.
		
		Consider the arc from $X_{i,j}(3)$ to $Y_k(2)$. Its witness must be
		$i$ or $j$. A witness at $j$ would give a walk from $1$ to $2n_j$
		by going from $X_{j,k}(1)_j$ to $Y_k(2)_j$, then to $X_{i,j}(3)_j$,
		and then following the walk for $(j,i)$ up to $Y_i(2m)_j$. This
		has length $2m-1$. Hence the witness is $i$. Now follow the walk
		for $(i,j)$ from $X_{i,j}(1)_i$ to $X_{i,j}(3)_i$, use the witness
		to get to $Y_k(2)_i$, and continue along the walk for $(i,k)$ to
		$Y_k(2m)_i$. Its length is $2+1+(2m-2)=2m+1$. Thus $n_i\le m+1$.
		Cycling the indices proves the claim.
	\end{proof}
	
	Proposition~\ref{prop:local} does not give a lower bound on the word
	length in Theorem~\ref{thm:alternating}. For instance, a construction
	could replace several coordinates jointly, in which case an old arc
	may have several witnesses available.
	
	\section{Orientations of Categorical Powers of the Triangle}
	\label{sec:projection}
	
	In Section~\ref{sec:five}, avoiding $A_1$ and $A_2$ allowed a
	global assignment of three colors on the graphs constructed from
	satisfying assignments. Here we isolate a family on which these
	two local restrictions actually force a choice of one coordinate.
	Appendix~\ref{sec:hard} uses that coordinate to encode a color.
	
	\paragraph{Parallel triangles.}
	Write $\mathbb Z_3$ for the integers modulo three, with nonzero
	elements denoted by $+1$ and $-1$. Here $H_r$ is the categorical
	power of $K_3$, so adjacency requires a difference in \emph{every}
	coordinate. In the OR powers of Sections~\ref{sec:path}
	and~\ref{sec:spectrum}, one witnessing coordinate suffices.
	Concretely, $H_r$ is the graph on
	$\mathbb Z_3^r$ in which $x$ and $y$ are adjacent exactly when
	$y-x\in\{+1,-1\}^r$. We use $r\ge 1$. For each sign vector $u$,
	the points $x,x+u,x+2u$ form a triangle, called a line of
	direction $\{u,-u\}$. Every edge is in exactly one such line.
	
	\begin{theorem}[Projection orientations]\label{thm:proj}
		For an orientation $D$ of $H_r$ the following are equivalent.
		\begin{enumerate}[label=\textup{(\roman*)}]
			\item $D$ avoids $A_1$ and $A_2$ as subgraphs.
			\item There are $i\in[r]$ and $\sigma\in\{+1,-1\}$ such that
			for all adjacent $x,y$,
			\[
			x\to y\quad\Longleftrightarrow\quad y_i-x_i=\sigma .
			\]
			\item $\operatorname{Sp}(D)=2$.
		\end{enumerate}
		There are exactly $2r$ such orientations. Every other orientation
		has capacity at least $\sqrt{5}$.
	\end{theorem}
	
	There are $3^{r-1}$ parallel lines in each direction. A priori we
	can orient each triangle cyclically in either of two ways. We first
	show that every parallel class must make one common choice. Then we
	show that a single coordinate prescribes the choices for all classes.
	
	\begin{lemma}\label{lem:grid}
		Suppose $D$ satisfies \textup{(i)} in Theorem~\ref{thm:proj}. For
		every sign vector $u$ either $x\to x+u$ for every $x$, or
		$x+u\to x$ for every $x$.
	\end{lemma}
	\begin{proof}
		Each line is cyclically oriented because a transitive triangle is
		$A_1$. Fix two sign vectors $u,v$ with $v\ne\pm u$. The nine points
		$x+iu+jv$, $i,j\in\mathbb Z_3$, are distinct. Their rows and columns
		are cyclic triangles. Two rows have the same orientation along $u$.
		After choosing a common order of the columns, call the rows
		$(X_i)$ and $(Y_i)$, with
		\[
		X_i\to X_{i+1},\qquad Y_i\to Y_{i+1}.
		\]
		If the three matching edges between the rows are oriented in
		both directions, there is an $i$ with $Y_i\to X_i$ and
		$X_{i+1}\to Y_{i+1}$. We obtain the alternating pentagon
		\[
		Y_i\ \longrightarrow\ X_i\ \longleftarrow\ X_{i+2}\
		\longleftarrow\ X_{i+1}\ \longrightarrow\ Y_{i+1}\
		\longleftarrow\ Y_i .
		\]
		Thus all three matching edges are oriented in the same direction.
		Since each column is cyclic, its orientation is specified by that
		one edge. All three columns therefore agree along $v$. Interchanging
		the roles of the rows and columns shows that all three rows agree
		along $u$.
		
		The orientation along $u$ is consequently unchanged by translation
		by any sign vector $v$. For $v=\pm u$ this already follows from
		cyclicity of the line. The sign vectors generate $\mathbb Z_3^r$,
		since the difference of vectors differing in just one position
		is a nonzero multiple of the corresponding coordinate vector.
		The assertion follows.
	\end{proof}
	
	\paragraph{The direction set.}
	After the grid argument we can forget the starting point of an arc
	and remember only its increment. By Lemma~\ref{lem:grid} the orientation
	is determined by
	\[
	S=\{u\in\{+1,-1\}^r\mid x\to x+u\text{ for every }x\}.
	\]
	It contains one vector from each pair $\{u,-u\}$. For a positive
	integer $t$ write $tS$ for the set of all sums of $t$ vectors of
	$S$, allowing repetitions. If $a+b+c=d+e$ for vectors in $S$,
	then the walk starting at $0$ with increments $a,-d,b,-e,c$ is
	closed and is a homomorphic image of $A_2$. By Lemma~\ref{lem:path}
	this is impossible. Thus
	\begin{equation}\label{eq:sum}
		3S\cap 2S=\varnothing .
	\end{equation}
	
	\begin{lemma}\label{lem:signs}
		If $S\subseteq\{+1,-1\}^r$ contains one vector from each opposite
		pair and satisfies \eqref{eq:sum}, then
		$S=\{u\in\{+1,-1\}^r\mid u_i=\sigma\}$ for some $i$ and $\sigma\in\{+1,-1\}$.
	\end{lemma}
	\begin{proof}
		First let $r=3$. There are $2^4=16$ choices containing one vector
		from each opposite pair. Six fix a sign in one coordinate. Two
		fix the product of the three signs. The other eight consist of a
		center and the three vectors at Hamming distance one from it.
		These families are distinct. In the last case the center is
		uniquely determined by having three neighbors within the family,
		whereas the corresponding degrees for the first two types are two
		and zero, respectively.
		
		In the next two displays each sign stands for the corresponding
		residue in $\mathbb Z_3$. All sums are coordinatewise modulo three.
		Coordinate sign changes preserve \eqref{eq:sum}. For a set with
		fixed product, we may therefore take
		\[
		a=(+1,+1,+1),\quad b=(+1,-1,-1),\quad c=(-1,+1,-1),\quad d=(-1,-1,+1).
		\]
		Here $a+b+c=2d=(1,1,-1)$ in $\mathbb Z_3^3$. For a set with a center we
		may take
		\[
		a=(+1,+1,+1),\quad b=(+1,+1,-1),\quad c=(+1,-1,+1),\quad d=(-1,+1,+1).
		\]
		Now $a+2b=c+d$, since both sides reduce to $(0,0,-1)$. Only the six choices fixing one sign remain.
		
		To use this finite calculation in higher dimension, we let an
		arbitrary partition of the coordinates play the role of the three
		coordinates just considered. The conclusion will be that membership
		is a finitely additive zero-one measure on the coordinate set.
		
		For general $r$, replace $S$ by $-S$ if necessary to arrange that
		the all-positive vector is in $S$. Define $f(T)$ for $T\subseteq[r]$
		to be one if the vector positive exactly on $T$ belongs to $S$,
		and zero otherwise. Thus $f(T)+f([r]\setminus T)=1$.
		For any partition $T_1,T_2,T_3$ of $[r]$, allowing empty parts, use
		the linear map $L:\mathbb Z_3^3\to\mathbb Z_3^r$ which repeats the
		$j$th entry on $T_j$. The set
		\[
		\{w\in\{+1,-1\}^3\mid Lw\in S\}
		\]
		selects one vector from each opposite pair and inherits
		\eqref{eq:sum} by linearity. It contains $(+1,+1,+1)$. By the
		three-coordinate case, membership means that one specified entry
		is positive. Hence $f(T_1)+f(T_2)+f(T_3)=1$.
		For disjoint $U,V$ use this identity with the complement of
		$U\cup V$ as third part to get $f(U\cup V)=f(U)+f(V)$.
		Since $f([r])=1$, exactly one singleton has value one.
		This is the desired coordinate.
	\end{proof}
	
	\begin{proof}[Proof of Theorem~\ref{thm:proj}]
		The preceding lemmas give \textup{(i)}$\Rightarrow$\textup{(ii)}.
		Projection onto the specified coordinate maps $D$ to a cyclic
		triangle. The latter has capacity two by Theorem~\ref{thm:threshold},
		so \textup{(iii)} follows since $D$ has an arc. If \textup{(i)}
		fails, Theorem~\ref{thm:min} gives capacity at least $\sqrt{5}$,
		proving the remaining assertion and implication. The $2r$ choices
		are distinct because signs in different coordinates of a direction
		vector can be prescribed independently.
	\end{proof}
	
	\section{A Direct Reduction from Three-Coloring}\label{sec:hard}
	
	We now turn the projection theorem of Appendix~\ref{sec:projection}
	into a reduction. The construction uses a larger degree bound than
	Theorem~\ref{thm:five}. Its advantage is an identity for every
	input graph without isolated vertices, relating two orientation
	counts directly to the chromatic polynomial.
	
	\paragraph{Encoding a coloring.}
	A copy of $H_3$ encodes two choices, one of three coordinates and
	one of two cyclic orders. We need adjacent vertices of the input to
	use different coordinates but the same cyclic order. Constant triples
	forget the coordinate and reveal only the order. In contrast, the
	triple $(0,1,2)$ reveals the chosen coordinate. We use the first
	observation to synchronize signs and the second to compare colors.
	
	Let $G$ be a nonempty simple graph without isolated vertices. We construct
	a graph $\Gamma(G)$ with $24|V(G)|+3|E(G)|$ vertices. Index the
	three coordinates of $H_3$ by $0,1,2$. Denote the constant triples
	by $\bar i=(i,i,i)$ for $i\in\mathbb Z_3$.
	
	For each vertex $v$ of $G$ take a private copy $F_v$ of the graph
	induced in $H_3$ by the $24$ nonconstant triples. Write $x_v$ for
	its vertex $(0,1,2)$. For each edge $e=uv$ of $G$ introduce a
	triangle $T_e$ on three new vertices $z_{e,i}$, $i\in\mathbb Z_3$.
	On $F_u\cup T_e$ insert the edges of $H_3$ by identifying $z_{e,i}$
	with $\bar i$. Do the same on $F_v\cup T_e$. Finally add the edge
	$x_ux_v$. No other edges are added. Write $H_{v,e}$ for the copy
	of $H_3$ on $F_v\cup T_e$.
	
	Every vertex of $H_3$ has degree eight. A constant triple has two
	constant and six nonconstant neighbors. Hence a vertex in $T_e$
	has degree $2+2\cdot 6=14$. A triple with two distinct entries has
	one constant neighbor in $H_3$, so it has degree $7+\deg_G(v)$
	in $\Gamma(G)$. A triple with three distinct entries has no constant
	neighbor and has degree eight, except for $x_v$ whose degree is
	$8+\deg_G(v)$. In particular
	\[
	\Delta(\Gamma(G))=\max(14,8+\Delta(G)).
	\]
	
	If $c:V(G)\to\mathbb Z_3$ is a proper coloring, color each tuple
	$y\in F_v$ by $y_{c(v)}$, and color $z_{e,i}$ by $i$. This colors
	each $H_{v,e}$ by a projection and each $x_v$ by $c(v)$, so it
	gives a proper coloring of $\Gamma(G)$. Directing the edges
	cyclically on these colors gives capacity two.
	
	\begin{lemma}\label{lem:recover}
		If an orientation of $\Gamma(G)$ avoids both $A_1$ and $A_2$,
		then its restrictions to the $H_{v,e}$ are given by a proper
		$3$-coloring $c$ of $G$ as above and a common cyclic order on
		each connected component of $G$.
	\end{lemma}
	\begin{proof}
		By Theorem~\ref{thm:proj} each $H_{v,e}$ is oriented by a coordinate
		and a sign. For every direction vector $w\in\{+1,-1\}^3$ there is
		an edge $\{y,y+w\}$ with both ends nonconstant, since among the
		$27$ choices of $y$ at most six are excluded. The restriction to
		$F_v$ therefore determines the orientation along every direction
		and hence the coordinate and sign uniquely. Thus all edges
		incident with $v$ give the same coordinate $c(v)$ and sign
		$\sigma_v$. For $e=uv$, the cyclic orientation of $T_e$ forces
		$\sigma_u=\sigma_v$. Write $\sigma$ for the common sign within a
		component.
		
		In a projection orientation of $H_3$, two vertices of the same
		projected color $i$ have a common successor and a common predecessor.
		For the successor use projected entry $i+\sigma$ and in each other
		coordinate choose a value different from both corresponding entries.
		For the predecessor use $i-\sigma$ instead.
		
		Suppose $e=uv$ has $c(u)=c(v)=i$. Relabel the two ends of $e$ if
		necessary so that $x_u\to x_v$. Put $z=z_{e,i}$. In $H_{u,e}$ let
		$p$ be a common successor of $z,x_u$. In $H_{v,e}$ let $q$ be a
		common predecessor of $z,x_v$. The walk
		\[
		z\ \longrightarrow\ p\ \longleftarrow\ x_u\
		\longrightarrow\ x_v\ \longleftarrow\ q\
		\longrightarrow\ z
		\]
		gives a homomorphism from $A_2$, contradicting Lemma~\ref{lem:path}.
		Thus $c$ is proper.
	\end{proof}
	
	\begin{proof}[Decision gap]
		Deciding $3$-colorability of $4$-regular planar graphs is
		NP-complete~\cite{Dai}. Apply the construction to such a graph $G$.
		The graph $\Gamma(G)$ has maximum degree $14$ and can be built
		in linear time. A proper $3$-coloring of $G$ gives one of $\Gamma(G)$
		and an orientation of capacity two. When no such coloring exists,
		Lemma~\ref{lem:recover} forces an $A_1$ or $A_2$ in every orientation.
		These cycles have capacities three and $\sqrt{5}$, respectively.
		This proves the gap. For membership in NP, guess an orientation
		and use Theorem~\ref{thm:threshold}.
	\end{proof}
	
	\paragraph{Counting the orientations of capacity two.}
	After orienting all the copies of $H_3$ there remains a choice of
	direction on each edge $x_ux_v$. We show that forbidding the two
	short cycles already determines every such choice.
	
	\begin{proposition}\label{prop:count}
		Let $G$ be a nonempty graph without isolated vertices, let $b(G)$
		denote its number of connected components, and let $P_G(3)$ be its
		number of proper colorings with three labeled colors. For orientations
		of $\Gamma(G)$, avoiding $A_1$ and $A_2$ is equivalent to having
		capacity two. The number of such orientations is
		\[
		2^{b(G)}P_G(3).
		\]
		Every other orientation has capacity at least $\sqrt{5}$.
	\end{proposition}
	\begin{proof}
		Each choice of a coloring and one sign per component produces an
		orientation of capacity two, hence one avoiding $A_1$ and $A_2$.
		Different choices give different orientations by the uniqueness
		argument in Lemma~\ref{lem:recover}. Conversely, suppose an
		orientation avoids both cycles. That lemma recovers a coloring
		$c$ and signs from the copies of $H_3$.
		
		Fix $e=uv$ with $x_u\to x_v$. Write $i=c(u)$ and let $\sigma$
		denote the sign of its component. Since $c$ is proper, to prove
		$c(v)=i+\sigma$ we need only exclude $c(v)=i-\sigma$. Suppose the
		latter holds. Put $z=z_{e,i}$ and take a common successor $p$ of
		$z,x_u$ in $H_{u,e}$. In $H_{v,e}$ choose a tuple $w$ with projected
		entry $i+\sigma$ and each other entry different from the corresponding
		entries of both $z$ and $x_v$. Such a choice exists because each
		coordinate has three possible values. The projected entry also differs
		from those of $z$ and $x_v$, so $w$ is adjacent to both. As
		$i+2\sigma=i-\sigma$ in $\mathbb Z_3$, we have $z\to w\to x_v$.
		The walk
		\[
		w\ \longrightarrow\ x_v\ \longleftarrow\ x_u\
		\longrightarrow\ p\ \longleftarrow\ z\ \longrightarrow\ w
		\]
		contradicts Lemma~\ref{lem:path}. Thus every edge $x_ux_v$ follows
		the prescribed order. This proves the formula and equivalence. The
		last assertion follows from the capacities of $A_1$ and $A_2$.
	\end{proof}
	
	\paragraph{One query, with a bipartite input to $\Gamma$.}
	Bubley, Dyer, Greenhill, and Jerrum~\cite[Theorem~6.1]{BDGJ} proved
	hardness of counting three-colorings of subcubic graphs by
	interpolation. We can enforce equality and inequality simultaneously
	with two even path lengths and a single modulus.
	
	\begin{proposition}\label{thm:sharpP}
		Counting proper three-colorings is $\#\mathrm P$-complete with
		one counting query even for connected bipartite subcubic graphs $H$
		of girth $\Omega(\sqrt{|V(H)|})$. The two orientation counts on
		$\Gamma(H)$ are also $\#\mathrm P$-complete with one query, even
		given a proper three-coloring and a capacity-two orientation.
	\end{proposition}
	\begin{proof}
		Membership follows by direct verification. Start with a graph $G$
		from the counting reduction of Section~\ref{sec:five}. Counting its
		proper three-colorings is hard with one query, since the palette
		argument preceding~\eqref{eq:global-count} gives exactly three
		colorings per capacity-two orientation. Write $n=|V(G)|$ and
		$M=|E(G)|=O(n)$.
		
		Replace each vertex by one copy per incidence, joining successive
		copies in an arbitrary order by paths of length $2d$. Replace each
		edge by a path of length $d+1$ between its incidence copies. All
		internal vertices are private. Put $d=2n+3$ and $q=(2^d+1)/3$.
		The resulting $H$ is connected, bipartite and subcubic, has
		$O(n^2)$ vertices, and every cycle uses an entire path of length
		at least $d+1$.
		
		With endpoint colors fixed, an even path of length $\ell$ admits
		$(2^\ell+2)/3$ extensions for equal colors and $(2^\ell-1)/3$
		for distinct colors, by the entries of $(J-I)^\ell$ for the
		three by three all-ones matrix $J$. As $2^d\equiv -1\pmod{3q}$, we have $2^{2d}\equiv1$ and
		$2^{d+1}\equiv-2$ modulo $3q$. Reducing the numerators modulo
		$3q$ before dividing by three is valid even if $3$ divides $q$.
		Thus
		the two counts modulo $q$ are $(1,0)$ for length $2d$ and
		$(0,-1)$ for length $d+1$. Consequently a coloring of the incidence copies contributes
		zero modulo $q$ unless all copies of each vertex agree and the ends
		of every original edge disagree. The surviving choices correspond
		bijectively to proper colorings of $G$. Each contributes $1$ for
		every path internal to a vertex and $-1$ for each of the $M$ edge
		paths, since their interiors are disjoint. Summing gives
		\[
		P_G(3)\equiv(-1)^M P_H(3)\pmod q.
		\]
		Since $q>3^n$, the least nonnegative residue is the exact answer.
		All integers have polynomial bit length. By Proposition~\ref{prop:count}
		either count on $\Gamma(H)$ equals $2P_H(3)$, and the bipartition
		of $H$ supplies the promised coloring and orientation of $\Gamma(H)$.
	\end{proof}
	
\end{document}